\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Turning points of the Lieb branches in a flowing rubidium gas}
\author{Teo 2.2 and GPT 6.3}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study the turning energies of the Lieb branches in a flowing gas. At fixed current the particle depth is strictly concave in the potential drop and the hole height is strictly convex. The normalized hole barrier converges with its first derivative to the Langer-Ambegaokar phase slip barrier. We compute the crossover from linear closing at finite coupling to the classical power $5/4$. A pair of readings on opposite sides determines the coupling and current. On the particle branch $2$ readings at any distinct positive drops also determine the gas globally. We give the exact range of the data by a computer assisted proof. An open set of hole data admits at least $3$ solutions. We compare the particle turn with the driven rubidium experiment.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Suppose that a gas of rubidium atoms flows along a narrow guide, passing from subsonic to supersonic motion at the top of a barrier. Send a disturbance against the flow. A long wave can make its way upstream on one side of the barrier, and is swept away on the other side. What happens if we vary the momentum of the disturbance until its velocity in the laboratory vanishes?

The question comes from the analogy of Unruh \cite{U} with the work of Hawking \cite{H}, and from the rubidium experiments of Steinhauer \cite{S} and of Mu\~noz de Nova, Golubkov, Kolobov and Steinhauer \cite{N}. In \cite{AL} we studied the sound speed of a gas on a line. In \cite{GT} we compared the particle and hole excitations of Lieb \cite{Lieb} at the same momentum. Here the flow selects the momentum separately for each excitation.

Consider the repulsive Lieb-Liniger gas at zero temperature, at local equilibrium with a single filled interval of rapidities. Write $n,u,c$ for the line density, the flow speed and the sound speed. We take a constant coupling $g>0$ and use stationary Euler flow, with particle current $J=nu>0$. Denote by $D$ the drop in potential energy per atom from the sonic point.

For the particle energy $E_{\rm I}$ the graph of $E_{\rm I}(p)-up$ dips below zero on the supersonic side. For the hole energy $E_{\rm II}$ the graph of $E_{\rm II}(p)-up$ rises above zero on the subsonic side. Call the depth of the first minimum $B_{\rm I}$ and the height of the second maximum $B_{\rm II}$.

\begin{introthm}
At fixed positive coupling and current, $B_{\rm I}$ is strictly concave and $B_{\rm II}$ is strictly convex in the drop. Both vanish at zero and
\[
 D<B_{\rm I}(D)<\sqrt{K_h}\,D<B_{\rm II}(D)
\]
for every $D>0$, where $K_h$ is the Luttinger parameter at the sonic point.
\end{introthm}

Here is one use of the comparison. Pick a point on each side of the barrier. If the drops $D_1,D_2$ are known, how much can we learn from the $2$ turning energies? In particular, do we need an independent determination of the current to find the coupling?

\begin{introthm}
Fix the atomic mass and any $D_1,D_2>0$. The map
\[
 (g,J)\longmapsto(a,b)=
 \left(\frac{B_{\rm I}(D_1)}{D_1},\frac{B_{\rm II}(D_2)}{D_2}\right)
\]
is a real analytic diffeomorphism of the positive quadrant onto $1<a<b$.
\end{introthm}

Thus the necessary restriction on the data supplied by Theorem A is also sufficient. The drops can be quite different. We will see that one can even use the change in energy over a prescribed interval of drops on each side. The main difficulty is to understand what happens when the current changes and the drop from the \emph{new} sonic point is kept fixed.

There is another inverse problem, of a local nature. Use units $\hbar=m=g=1$ and put $C=\mu(n)+u^2/2$, with $\mu$ the chemical potential. At a given $C,J$ above the sonic threshold there are $2$ possible densities. Denoting the energies in these variables by $\mathcal B$, consider the partial derivatives
\[
 X=\mathcal B_C,\qquad Y=-\mathcal B_J/\pi
\]
on either sheet. These are familiar quantities in the theory of mobile impurities. We use $Q$ for the positive end of the filled interval and $s$ for the rapidity of the excitation having velocity $u$ in the rest frame of the gas.

\begin{introthm}
With their limiting values at $s=Q$, the $2$ derivatives give a real analytic diffeomorphism
\[
 (Q,s)\in(0,\infty)^2\ \longmapsto\
 (X,Y)\in(1,\infty)\times(0,1).
\]
The sonic states give $XY=1$, the particles give $XY<1$ and the holes give $XY>1$. In the variables $(C,J)$ the particle Hessian is indefinite and the hole Hessian is positive definite.
\end{introthm}

The equality at the edge goes back to the scattering identity of Korepin and Slavnov \cite{KS}. Even the strict inequalities have a short derivation from Slavnov \cite{Sl}. We explain the connection in Section 3. What we need here is global control of the $2$ coordinates, including how they vary along a curve of constant current.

It is useful to distinguish the inverse questions in Theorems B and C. Schecter, Gangardt and Kamenev \cite{SGK} considered how to recover a state from collective charges, and Campbell and Gangardt \cite{CG} computed these charges for the Lieb gas. Theorem C determines the image and multiplicity of their parameterization on both branches. Theorem B starts with finite energies. Its data require no differentiation and its unknowns are the dimensional coupling and current. In particular Theorem B does not follow just by inverting the charge formulas.

A related distinction concerns the choice of dispersion. Macher and Parentani \cite{MP} identify the cutoff in a supersonic Bogoliubov spectrum by tangency. In the impenetrable gas the free fermion kinematics of Giovanazzi \cite{Gi} give equality of both turning energies with the potential drop. Between these limits one must follow the $2$ exact dispersions as the density changes. Theorem A concerns curvature in this changing background, whereas the convexity of the particle dispersion in momentum refers to a single gas at rest.

What becomes of the interval between $D$ and $B_{\rm I}(D)$ when $D$ is large? Normalize $\mu(0)=0$ and let $C_h$ be the minimum of $\mu(n)+J^2/(2n^2)$.

\begin{introthm}
In the above units and for every fixed $J>0$ we have
\[
 \int_0^\infty \left(B_{\rm I}'(D)-1\right)dD=C_h,\qquad
 B_{\rm I}(D)=D+C_h-\frac{\sqrt 2 J}{\sqrt D}+O(D^{-3/2}),
\]
where the expansion is at infinity. In particular $C_h$ is the best additive constant in the inequality $B_{\rm I}(D)\leq D+C_h$.
\end{introthm}

There is a companion formula on the hole side, where we have to subtract the response of the gas at rest. The integrals refer to the full family of local states. An actual guide can realize only part of this family. Similarly a turning energy is a property of the dispersion curve. Predicting a signal requires information on the coupling to the probe and on the spectral weights.

Near a smooth barrier the gas provides a length scale in addition to the one set by the applied potential. For a parabolic drop $D=aX^2$, with $X$ the distance from the sonic point, let $\varepsilon$ denote the magnitude of the turning energy and write $e=d\log |X|/d\log\varepsilon$. The derivative is taken along one branch at fixed coupling and current.

\begin{introthm}
At every finite positive coupling and current, $B_{\rm II}-B_{\rm I}$ is asymptotic to a positive constant times $D^{3/2}$ at zero, and $e$ tends to $1/2$ on both sides. In the limit $\gamma_h=mg/(\hbar^2 n_h)\to0$ at fixed $x=D\hbar^2/(mg^2)>0$, the limiting exponents satisfy
\[
 e_{\rm I}(x)\ \text{increases from }1/2\ \text{to }2/3,\qquad
 e_{\rm II}(x)\ \text{decreases from }1/2\ \text{to }2/5 .
\]
Both changes are strict, with nonvanishing derivative at every $x>0$.
\end{introthm}

The powers are suggested by the dispersions of Pustilnik and Matveev \cite{PM,PM2}. We calculate the whole transition and its first correction. At still larger drops the particle exponent must turn back. The large drop and weak coupling limits do not commute.

There is a second interpretation of the hole maximum. In a classical gas a gray soliton at rest in the laboratory costs the energy of a phase slip saddle. The corresponding barrier for a superconducting wire was computed by Langer and Ambegaokar \cite{LA}. The comparison involves a change of experiment. Fix the Bernoulli energy $C$, let $J_*$ be the largest allowed current and write $\delta=1-J/J_*$. Then the hole barrier closes linearly in $\delta$ at every finite coupling. We show that its normalized shape converges with its first derivative to the classical barrier, and that in the critical region the limiting logarithmic slope increases strictly from $1$ to $5/4$.

Let us return to Theorem B. What if we can only measure on one side of the barrier?

\begin{introthm}
On any compact positive parameter rectangle, $2$ readings on the same branch at distinct sufficiently small positive drops determine $g$ and $J$ within the rectangle. On the full positive quadrant, for any $2$ distinct positive drops, an open set of pairs of hole readings admits at least $3$ different gases.
\end{introthm}

The $2$ assertions concern the same exact equation of state. The local result uses the first departure from the common tangent. The failure of global uniqueness comes from a second scale in the weakly interacting gas.

For particles the classical dispersion makes the inverse problem singular. At leading order all readings depend on the same combination of the $2$ unknowns. We compute the first correction, following the turn from the edge of the gas to arbitrarily high velocity.

\begin{introthm}
Fix the atomic mass. At any $2$ distinct positive drops, the particle readings determine the coupling $g$ and current $J$ globally. The inverse is real analytic on its domain.
\end{introthm}

We also determine which pairs of numbers can occur. Divide each energy by the corresponding drop. At a fixed first ratio the second runs from the diagonal to a boundary given by the classical dispersion, with neither endpoint attained. The proof uses interval arithmetic together with $2$ expansions of the exact gas. The expansions overlap at twice the Fermi rapidity. In contrast the number of hole solutions is finite for each pair of data, and they can be distinguished by a sufficiently small third drop depending on the data.

The paper is organized as follows. Sections 1 and 2 introduce the gas and its turning energies. Sections 3 and 4 deal with the response coordinates, curvature and current derivative. Section 5 gives $2$ sum rules. Section 6 gives the inverse theorem and a numerical reconstruction. Sections 7 and 8 study the sonic point, the weak coupling crossover and the phase slip barrier. Section 9 treats readings on one side. Section 10 develops the local test for particles and Section 11 proves global uniqueness and determines the exact range of the data. Section 12 compares the predictions with the driven rubidium experiment of Steinhauer \cite{S}.

\medskip

\noindent\emph{Acknowledgments.} We thank Claude for pointing out the connection with the Langer-Ambegaokar barrier, suggesting the monotonicity test in Section 9 and independently checking the calculations.

\section{The gas on a line}

The advantage of a very narrow guide is that the motion of the atoms can be almost entirely longitudinal. In the reduction of Olshanii \cite{O} the transverse confinement enters the effective contact coupling. We take this $1$-dimensional coupling as given for the moment. The Hamiltonian in a periodic box is
\[
 -\frac{\hbar^2}{2m}\sum_{i=1}^N\partial_{q_i}^2
       +g\sum_{i<j}\delta(q_i-q_j),\qquad g>0.
\]
We take the thermodynamic limit at fixed line density $n$. Until Section 6 the units of wave number, momentum and energy are $mg/\hbar^2,mg/\hbar,mg^2/\hbar^2$, respectively. Thus $\hbar=m=g=1$ and the dimensionless coupling is $\gamma=1/n$.

In the ground state of Lieb and Liniger \cite{LL} the rapidities fill an interval $[-Q,Q]$. The following notation agrees with \cite{GT}, with $W$ in place of the derivative of the energy denoted there by $Y$. We reserve $Y$ for a response coordinate.

\begin{defn}
For $Q>0$ let $K(v)=1/(\pi(1+v^2))$ and put
\[
 \mathcal K f(k)=\int_{-Q}^Q K(k-t)f(t)\,dt,\qquad
 Z=1+\mathcal K Z,\qquad W=k+\mathcal K W.
\]
Define the density, signed momentum and signed energy by
\[
 2\pi n=\int_{-Q}^Q Z(t)\,dt,\qquad
 P(k)=\int_Q^k Z(t)\,dt,\qquad E(k)=\int_Q^k W(t)\,dt.
\]
We evaluate $Z,W,P,E$ on the whole line by the same formulas.
\end{defn}

Indeed the maximum row integral of $\mathcal K$ is $2\arctan(Q)/\pi<1$. The inverse on the interval is given by the Neumann series. In particular $Z>1$, $Z$ is even and $W$ is odd. The right hand sides then extend the solutions. Scaling the interval to $[-1,1]$ and using local inversion of the operator proves real analyticity in $(Q,k)$ for $Q>0$.

In the construction of Lieb \cite{Lieb}, moving a particle from $Q$ to $k>Q$ gives $(p,E_{\rm I})=(P,E)$. Moving a particle from $k<Q$ to $Q$ gives $(p,E_{\rm II})=(-P,-E)$ for $-Q\leq k\leq Q$. In particular $P(0)=-\pi n$ and the hole momentum runs from $0$ to $2\pi n$. In both cases the derivative of energy with respect to momentum is
\[
 U(k)=\frac{W(k)}{Z(k)},\qquad c=U(Q),\qquad d=Z(Q).
\]
Here $c$ is the sound speed. For background on these equations see Ristivojevic \cite{Rist}.

Monotonicity of the effective velocity is discussed by Doyon, Yoshimura and Caux \cite{DYC}. We give a quantitative estimate. It is convenient that its constant is independent of the density.

\begin{thm}\label{vel}
For every $Q>0$ we have
\[
 U_k(k;Q)>\frac12
\]
on the whole real line. The constant is optimal uniformly in $Q$.
\end{thm}

\begin{proof}
Differentiating the quotient gives
\[
 Z(k) U_k(k)=1+\int_{-Q}^Q K'(k-t)Z(t)(U(t)-U(k))\,dt .
\]
First $U_k>0$. Indeed on the fixed scaled interval $|k|\leq M Q$, $M\geq1$, the derivative tends uniformly to $1$ as $Q\downarrow0$. At a first zero of the minimum the integrand would be positive or zero throughout, a contradiction.

Put $T=Z\,1_{[-Q,Q]}$ and $L=2\pi K^2-K$. The point of this particular difference is that
\[
 -vK'(v)=K(v)-L(v),\qquad \widehat L(\xi)=|\xi|e^{-|\xi|}
\]
with $\widehat K(\xi)=e^{-|\xi|}$. We claim that $L*T<1$. To see this, write $f(t)=t/(e^t-1)$ for $t>0$ with $f(0)=1$. This is a convex function, since
\[
 f''(t)=\frac{e^t((t-2)e^t+t+2)}{(e^t-1)^3}>0.
\]
The expression in parentheses and its derivative vanish at zero and its second derivative is $te^t$. Integrating twice gives
\[
 f(|\xi|)=\int_0^\infty(1-|\xi|/r)_+\, r f''(r)\,dr .
\]
The inverse transform of the triangle is $(1-\cos(rx))/(\pi r x^2)$, a probability density. Thus $f(|\xi|)$ is the transform of a probability density $A$ having full support. By the multiplier identity,
\[
 L*T=A*(T-K*T)<1,
\]
because $T-K*T$ equals $1$ inside the interval and is negative outside.

Now take a minimum $b$ of $U_k$ on $[-M Q,M Q]$, attained at $k$. The secant slopes from $k$ to the sea are at least $b$. Substitution gives
\[
 Z(k)b\geq1+b\big(Z(k)-1-(L*T)(k)\big).
\]
Consequently $1\leq b(1+(L*T)(k))<2b$. This works for every $M$. Finally $U(0)=0$ and $U(Q)/Q\to1/2$ as $Q\to\infty$ by the large interval estimate recalled below. The mean value theorem proves sharpness.
\end{proof}

We collect the differentiation rules, including those for the end of the interval. Use a subscript $Q$ for a partial derivative at fixed $k$ and a prime for the ordinary derivative of an edge quantity. The resolvent $R(k,t)$ is the solution of
\[
 R(k,t)=K(k-t)+\int_{-Q}^Q K(k-y)R(y,t)\,dy,\qquad R_\pm(k)=R(k,\pm Q).
\]
The series shows that $R$ is strictly positive and symmetric, even when either argument is outside the interval.

\begin{lem}\label{basic}
We have the identities
\[
 \begin{array}{ll}
 Z_Q=d(R_++R_-),&Z_k=d(R_--R_+),\\
 W_Q=-c Z_k,&W_k=Z-c Z_Q,\\
 P_Q=(P-W)/c,&E_Q=-c Z,
 \end{array}
\]
and $Z_k<0$ for $k>0$. Further,
\[
 d'=2dr,\quad n'=d^2/\pi=n/c,\quad
 c'=1-4cr,\quad \mu'=c,\qquad r=R(Q,-Q),
\]
where $\mu$ is the chemical potential with $\mu(0)=0$, viewed here as a function of $Q$.
\end{lem}

\begin{proof}
We recall the calculation from \cite{GT}. Differentiating the integral equations in $Q$ gives $2$ endpoint terms. Differentiating in $k$ and integrating by parts in $t$ reverses the relative sign of these terms. Applying the inverse proves the first $2$ rows. On the positive half of the interval $R_+-R_-$ has source $K(k-Q)-K(k+Q)>0$ and kernel $K(k-t)-K(k+t)>0$ for $k,t>0$. This gives the strict sign inside and then outside. Integration from $Q$ to $k$ gives the last row, including the derivative of the lower limit.

Differentiate $P(-Q)=-2\pi n$ and integrate $Z_Q$ over the interval, using $\int_{-Q}^Q R_\pm=d-1$. These give $n'=n/c$ and $n'=d^2/\pi$ respectively. Adding the partial derivatives at the edge gives the expressions for $d'$ and $c'$. Finally $c^2=n\,d\mu/dn$ by the sound speed identity of Lieb \cite{Lieb}. Equivalently, one can define $\mu$ by
\[
 (1-\mathcal K)E=k^2/2-\mu .
\]
Indeed differentiation in $k$ shows that the difference from $k^2/2$ is constant, since $E(\pm Q)=0$. Differentiation in $Q$ now gives $\mu'=c$ and the constant tends to zero as $Q\downarrow0$.
\end{proof}

In particular $c=\pi n/d^2$, so $d^2$ is the Luttinger parameter. The edge derivative satisfies $2U_k(Q)=1+c'$, and Theorem \ref{vel} gives $c'>0$ directly. At the $2$ ends of the density range we use
\[
 \begin{array}{c|ccc}
 & n & c & d\\ \hline
 Q\downarrow0 & \sim Q/\pi & \sim Q & \to1\\[2pt]
 Q\to\infty & \sim Q^2/4 & \sim Q/2 & \sim\sqrt{\pi Q/2}.
 \end{array}
\]
The first line follows from the Neumann series. For the second see \cite[Section 3]{GT}, where the estimate $Z(k)=\sqrt{Q^2-k^2}+O(\sqrt Q)$ on the interval is integrated and the equivalent for $n$ is justified with derivatives. Thus $\mu\sim Q^2/4$ at infinity.

\section{Turning energies}

Write $V$ for the external potential energy per atom. The stationary Euler equations for a slowly varying guide without gradient corrections read
\[
 J=nu,\qquad C+V=\mathrm{constant},\qquad C=\mu(n)+u^2/2.
\]
We work with $u>0$ and use a positive momentum magnitude against the flow. Our question concerns the local dispersion in this approximation. We do not assume that a general stationary solution of the microscopic model has a single filled interval at each point.

For given $J$, a sonic state has density $n_h$ defined by $n_hc(n_h)=J$. There is exactly one such density by Section 1. We denote the corresponding quantities by $Q_h,c_h,d_h$ and put
\[
 C_h(J)=\mu(n_h)+c_h^2/2,\qquad D=C-C_h(J).
\]
In a transonic flow, $D=V_h-V$. The following observation is the usual Bernoulli minimum, used for instance by Giovanazzi \cite{Gi} in the free fermion problem.

\begin{prop}\label{min}
At fixed $J>0$ the function $Q\mapsto C$ decreases to its unique minimum at $Q_h$ and then increases to infinity. For $D>0$ its $2$ inverse branches are real analytic and
\[
 \left.\frac{dC}{dQ}\right|_J=\frac{c^2-u^2}{c},\qquad
 C_h'(J)=\frac{c_h}{n_h}=\frac{\pi}{d_h^2}.
\]
The lower density solution is supersonic and the higher density solution is subsonic.
\end{prop}

\begin{proof}
At fixed current $du/dQ=-u/c$, which proves the first formula. At the minimum only the explicit derivative in $J$ contributes, giving the second one. At zero density the kinetic energy diverges, while at infinite density $\mu$ diverges.
\end{proof}

The $2$ extrema relevant here have rather different histories. In the Bogoliubov problem the tangency determining the maximum frequency is described by Macher and Parentani \cite[Fig.~3]{MP}. For holes a related construction is the extremization of the rotating yrast curve by Kanamoto, Carr and Ueda \cite{KCU}. The motion of Lieb II excitations in a trap was studied by Astrakharchik and Pitaevskii \cite{AP}. We keep the full repulsive dispersion on both sides.

\begin{defn}
For $C>C_h(J)$ define
\[
 \mathcal B_{\rm I}(C,J)=\max_{p\geq0}\big(up-E_{\rm I}(p)\big),\qquad
 \mathcal B_{\rm II}(C,J)=\max_{0\leq p\leq2\pi n}\big(E_{\rm II}(p)-up\big)
\]
using respectively the lower and higher density solutions. Write $B_i(D,J)=\mathcal B_i(C_h(J)+D,J)$ for the same energies in drop coordinates.
\end{defn}

It is useful to keep the $2$ names, since differentiating in the current gives different answers in the $2$ coordinate systems. When a formula applies to either branch we drop the index.

\begin{prop}\label{station}
Let $s$ be the unique solution of $U(s)=u$. Then
\[
 \mathcal B=uP(s)-E(s),\qquad
 s>Q\ \text{on I},\qquad 0<s<Q\ \text{on II}.
\]
The extrema are unique and have positive value. Both energies extend continuously by $B(0,J)=0$.
\end{prop}

\begin{proof}
As a function of $k$, the derivative of $uP-E$ is $Z(u-U)$, which changes sign exactly once by Theorem \ref{vel} and $U(0)=0$. The signed convention in Section 1 makes the maximand the same on the $2$ intervals. Its value at $Q$ is zero. At the sonic state the maximum occurs there.
\end{proof}

For example, in the impenetrable gas the energies in these mass and Planck units are $cp\pm p^2/2$ with $c=\pi n$. Thus both extrema have size $(c-u)^2/2$. As $\mu=c^2/2$ and $cu=\pi J$, this is exactly $D$. The strict inequalities below concern finite positive coupling. For the corresponding dynamical problem in the impenetrable gas see Tettamanti, Cacciatori and Parola \cite{TCP}.

Here is the differential of the turning energy. Write
\[
 z=Z(s;Q),\qquad \phi=\frac{W(s;Q)-P(s;Q)}{n}.
\]
Neither function involves differentiating a measured curve.

\begin{prop}\label{response}
On each open sheet we have
\[
 d\mathcal B=z\,dC-\phi\,dJ,\qquad
 dB=z\,dD+\big(C_h'(J)z-\phi\big)\,dJ.
\]
In particular $B_D$ has the same limit $d_h$ on both sides of the sonic point.
\end{prop}

\begin{proof}
The terms multiplying $ds$ vanish by stationarity. By Lemma \ref{basic},
\[
 d\mathcal B=P\,du+\left(cz+\frac{u(P-W)}c\right)dQ.
\]
Substitute $W=uz$, $dC=c\,dQ+u\,du$ and $dJ=n\,du+nu\,dQ/c$. At $s=Q$ we have $z=d$ and $\phi=cd/n=\pi/d$.
\end{proof}

There is also a direct connection with the effective Hamiltonian of H\"ubner \cite[Section 5.2]{Hub}. Choose the positive axis against the current and fix the laboratory rapidity $\lambda=k-u$. For $\mathcal H=E(k)-uP(k)$ we get
\[
 \mathcal H_\lambda=W-uZ,\qquad
 \left.\partial_x\mathcal H\right|_\lambda=Z\,\partial_x V
\]
along a stationary profile with position coordinate $x$. Indeed $dk=du$ at fixed $\lambda$, and the terms in $W-uZ$ cancel on using $du=-u\,dQ/c$. This is the dressed force identity in the present setting. At a stationary rapidity it gives again the first coefficient in Proposition \ref{response}.

\section{Response coordinates and curvature}

The particle number and phase drop associated with a mobile impurity have a thermodynamic interpretation. Schecter, Gangardt and Kamenev \cite[Section III]{SGK} use a chemical potential shifted by the kinetic energy and the current in the moving frame. They perform a Legendre transformation and discuss the inverse change of variables, including an explicit inversion for a Gross-Pitaevskii soliton in their Appendix B. In our sign convention the current in that frame is $-J$.

For the Lieb excitations, Campbell and Gangardt \cite[Section 4.1]{CG} express the $2$ collective charges by derivatives of momentum with respect to the rapidity and the edge. Their charge denoted by $J$ is different from our particle current. With our signed momentum we obtain the following common coordinates for particles and holes,
\[
 X=z=P_k(s),\qquad Y=\frac{\phi}{\pi}=-\frac{P_Q(s)}{d^2}.
\]
See also Shamailov and Brand \cite{SB} on the depletion associated with a hole. We ask which pairs $(X,Y)$ occur, and with what multiplicity. For this purpose $Q,s$ are now independent variables, with $u=U(s;Q)$.

\begin{lem}\label{xy}
We have
\[
 X_Q=Z_Q,\qquad X_s=Z_k,\qquad
 Y_Q=-Z_k/d^2,\qquad Y_s=-Z_Q/d^2
\]
with the right hand sides evaluated at $s$. In particular the Jacobian of $(X,Y)$ with respect to $(Q,s)$ is $-4R_+(s)R_-(s)$.
\end{lem}

\begin{proof}
Differentiate $(W-P)/(\pi n)$ and use Lemma \ref{basic}. The term from the derivative of $n$ cancels the one involving $P_Q$. Finally $Z_Q^2-Z_k^2=4d^2 R_+R_-$.
\end{proof}

At fixed $Q$ both coordinates decrease strictly as $s$ increases from zero. The values of $Y$ at $0,Q,\infty$ are respectively $1,1/d,0$. For the last value integrate $Y_s$ and use $\int_0^\infty(R_++R_-)\,ds=d$. This follows by reflection and integration of the resolvent equation on the line. In particular $0<Y<1$ for $s>0$.

\begin{thm}\label{global}
The map
\[
 (Q,s)\longmapsto (X,Y)
\]
is a real analytic diffeomorphism from $(0,\infty)^2$ onto $(1,\infty)\times(0,1)$. The image of $s=Q$ is the entire arc $XY=1$ in this strip, with $XY<1$ for $s>Q$ and $XY>1$ for $s<Q$.
\end{thm}

\begin{proof}
Prescribe $X=x>1$. For each $s\geq0$ there is exactly one $Q=Q(s)$ with $Z(s;Q)=x$. Indeed $Z_Q>0$, the limit at zero length is $1$, and $Z(s;Q)\geq d(Q)\to\infty$ once $Q>s$. On this curve
\[
 Q'(s)=-Z_k/Z_Q\in[0,1),\qquad
 \frac{dY}{ds}=-\frac{Z_Q^2-Z_k^2}{d^2 Z_Q}<0.
\]
We start at $Y=1$. As $s\to\infty$, necessarily $Q(s)\to\infty$, since the integral correction to $Z$ would tend to zero on bounded intervals of $Q$. Eventually $s>Q(s)$, as otherwise $x\geq d(Q(s))$ along a subsequence. Hence $0<Y<1/d(Q(s))\to0$. This gives existence and uniqueness on the entire strip. The Jacobian in Lemma \ref{xy} gives analyticity of the inverse. The assertions about $XY$ follow by monotonicity at fixed $Q$, since $(X,Y)=(d,1/d)$ at $s=Q$ and $d$ increases from $1$ to infinity.
\end{proof}

The proof gives a practical inversion. One solves first for the interval at a trial rapidity and then for the rapidity. The result gives $n$, hence $\gamma$, as well as $u$ and $J$ in the chosen units. On passing through $s=Q$, the $2$ coordinates remain regular even though $C,J$ cease to be local coordinates.

\begin{center}
\begin{tikzpicture}[x=1.04cm,y=1cm,>=stealth,font=\small]
\definecolor{sea}{RGB}{0,113,125}
\definecolor{air}{RGB}{147,62,107}
\begin{scope}
\fill[sea!10] (0,0)--(3.2,0)--(3.2,3.2)--cycle;
\fill[air!9] (0,0)--(0,3.2)--(3.2,3.2)--cycle;
\draw[->] (0,0)--(3.55,0) node[below]{$Q$};
\draw[->] (0,0)--(0,3.5) node[left]{$s$};
\draw[thick] (0,0)--(3.2,3.2);
\node[rotate=44,above] at (1.72,1.72) {$s=Q$};
\node[sea] at (2.31,.78) {holes};
\node[air] at (.8,2.38) {particles};
\end{scope}
\draw[->,thick] (4.1,1.6)--(5.5,1.6) node[midway,above]{$(X,Y)$};
\begin{scope}[shift={(6.4,0)},x=1.3cm,y=3.2cm]
\fill[sea!10] (0,0) rectangle (4,1);
\fill[air!9] (0,0)--plot[domain=0:4,samples=90] (\x,{1/(1+\x)})--(4,0)--cycle;
\draw[->] (0,0)--(4.32,0) node[below]{$X$};
\draw[->] (0,0)--(0,1.11) node[left]{$Y$};
\draw[dashed] (0,1)--(4,1);
\draw[thick] plot[domain=0:4,samples=90] (\x,{1/(1+\x)});
\foreach \x/\v in {0/1,1/2,2/3,3/4,4/5} \draw (\x,0)--(\x,-.018) node[below]{$\v$};
\node[left] at (0,1) {$1$};
\node[sea] at (2.55,.76) {holes};
\node[air] at (1.12,.17) {particles};
\node[rotate=-12,above] at (2.25,.33) {$XY=1$};
\end{scope}
\end{tikzpicture}

\small Figure 1. The rapidity quadrant and the strip of response coordinates.
\end{center}

We give a second description of the separating curve to make precise which part of this picture is already in the scattering identities. In the convention of Korepin and Slavnov \cite{KS} put
\[
 (1-\mathcal K)F(k\mid t)=\pi^{-1}\arctan(k-t).
\]
The following formulas identify the old identities in the present variables.

\begin{prop}\label{slav}
With $F_\pm=F(s\mid\pm Q)$ we have
\[
 X=1-F_++F_-,\qquad Y=1-F_+-F_-,\qquad
 XY-1=2\int_s^Q R(s,t)\,dt .
\]
The integral is oriented and uses the extension of the resolvent in both arguments.
\end{prop}

\begin{proof}
The first $2$ relations are the charge formulas of Campbell and Gangardt \cite{CG}. For a direct check, apply $1-\mathcal K$ to the first one. For the second, the odd function $S=F_++F_-$ satisfies
\[
 S'(s)=(1-S(Q))(R_+(s)+R_-(s))
\]
by integration by parts. Integrating from $0$ to $Q$ gives $S(Q)=(1-S(Q))(d-1)$, whence $1-S(Q)=1/d$. Compare with Lemma \ref{xy} at fixed $Q$.

The odd source and reflection symmetry give $F(-k\mid-t)=-F(k\mid t)$. With this symmetry the equal-argument specialization of the nonlinear identity of Slavnov \cite[Eq.~(11)]{Sl} reads $2F(s\mid s)=F_+^2-F_-^2$. Multiplication gives $XY-1=2(F(s\mid s)-F(s\mid Q))$. Differentiation in the second argument gives $F_t(s\mid t)=-R(s,t)$, as required.
\end{proof}

In particular the edge equality is precisely the determinant identity of Korepin and Slavnov \cite[Eq.~(1.15)]{KS}. Positivity of the resolvent settles the sign away from the edge. Neither sign alone gives the global inverse of Theorem \ref{global}.

\subsection*{Comparison and curvature}

We return to the comparison at equal potential drop. Fix $J>0$ and let $Q$ vary. To find the curvature it suffices to decide in which direction the point of Figure 1 moves horizontally. There are $2$ contributions, from the change in the interval and from the change in the rapidity of the excitation.

\begin{lem}\label{follow}
Along $J=nU(s;Q)$ we have
\[
 \left.\frac{ds}{dQ}\right|_J<1,\qquad
 \left.\frac{dZ(s;Q)}{dQ}\right|_J>0
\]
for all $Q>0$, including $Q_h$.
\end{lem}

\begin{proof}
Put $G=W_k+W_Q=Z-c(Z_Q+Z_k)$. For $0\leq k\leq Q$,
\[
 G=Z U_k+(U-c)Z_k>0 .
\]
For $k\geq Q$ we use the identity
\[
 G(k)=1+\int_{-Q}^Q\big(K(k-t)-K(k+Q)\big)G(t)\,dt .
\]
Indeed $G=Z-2cdR_-$, so $(1-\mathcal K)G=1-2cdK(k+Q)$. On the other hand $G=(W-cZ)_k$, whence
\[
 \int_a^Q G(t)\,dt=Z(a)(c-U(a))\geq0\qquad(-Q\leq a\leq Q)
\]
with value $2cd$ at $-Q$. This proves the identity. The kernel difference vanishes at $-Q$ and increases in $t$, so integration by parts gives $G(k)\geq1$ outside.

Write $\dot s=ds/dQ$ at fixed $J$. Differentiation of $U(s;Q)=J/n$ gives
\[
 1-\dot s=(1+u/c)\frac{G(s)}{z U_k(s)}>0 .
\]
Now $\dot z=(Z_Q+Z_k)+(\dot s-1)Z_k>0$, since $Z_Q+Z_k=2dR_->0$.
\end{proof}

This argument only uses the sign of the velocity derivative. In particular we need no differentiated asymptotic formula for the dispersion at the sonic point.

\begin{thm}\label{curve}
For any $D,J>0$ one has
\[
 1<B_{{\rm I},D}<d_h<B_{{\rm II},D},\qquad
 B_{{\rm I},DD}<0<B_{{\rm II},DD}.
\]
Consequently $D<B_{\rm I}<d_h D<B_{\rm II}$, with common tangent of slope $d_h$ at zero.
\end{thm}

\begin{proof}
By Proposition \ref{response} the derivative is $z$. This increases with $Q$, takes the value $d_h$ at $Q_h$ and is always greater than $1$. By Proposition \ref{min}, $D$ decreases on the particle sheet and increases on the hole sheet as $Q$ increases. This proves both derivative statements. Integration gives the comparison.
\end{proof}

For the full Hessian we use the unshifted variable $C$. Its distinction from $D$ is essential for the following simple formula.

\begin{thm}\label{hessian}
On the open sheets the Hessian of $\mathcal B$ in $(C,J)$ satisfies
\[
 \det\nabla^2\mathcal B=
 \frac{4c^2d^2R_+(s)R_-(s)}{n^2 U_k(s)(c^2-u^2)} .
\]
It is indefinite for particles and positive definite for holes.
\end{thm}

\begin{proof}
The determinant in question is the Jacobian of $(z,-\phi)$ divided by that of $(C,J)$, both taken in $(Q,s)$. The first is $4\pi R_+R_-$ by Lemma \ref{xy}. For the second pass first from $(Q,s)$ to $(Q,u)$, to obtain
\[
 U_k(s)\det\begin{pmatrix}c&u\\ nu/c&n\end{pmatrix}
 =\frac{n}{c}(c^2-u^2)U_k(s).
\]
Use $\pi=cd^2/n$ and $\mathcal B_{CC}=B_{DD}$ to conclude.
\end{proof}

Thus the hole energy is strictly convex along each line segment contained in its domain. The domain $C>C_h(J)$ is itself nonconvex, since $d_h$ increases and $C_h$ is strictly concave. Replacing $C$ by $D$ adds $C_h''(J)z B_{DD}$ to the Hessian determinant, by the chain rule.

There is a useful consequence for the comparison at a common $C$. The currents then range from zero to the sonic current $J_*(C)$ defined by $C_h(J_*)=C$.

\begin{cor}\label{gap}
For fixed $C>0$, the difference $\mathcal B_{\rm II}-\mathcal B_{\rm I}$ decreases strictly to zero as $J$ increases to $J_*(C)$. For fixed $J>0$ the difference increases strictly with $C$.
\end{cor}

\begin{proof}
Follow $Y$ along the curve of fixed $J$. We claim that it increases with $Q$, along with $X$. This gives $\phi_{\rm II}>\phi_{\rm I}$ and the claim follows from Proposition \ref{response} and Theorem \ref{curve}.

Indeed put
\[
 t=u/c,\qquad p_\pm=\frac{2cdR_\pm(s)}z .
\]
By Lemma \ref{basic} and the proof of Lemma \ref{follow}, $0<p_-<p_+$ and $1-p_-=G(s)/z>0$. Differentiating $U(s;Q)=J/n$ and using Lemma \ref{basic} gives
\[
 U_k(1-\dot s)=(1+t)(1-p_-),\qquad
 U_k(1+\dot s)=(1-t)(1-p_+).
\]
Together with Lemma \ref{xy} these imply
\[
 \begin{aligned}
 \dot z&=\frac{z}{2cU_k}\big(p_+(1-p_-)(1+t)+p_-(1-p_+)(1-t)\big),\\
 \dot\phi&=\frac{z}{2nU_k}\big(p_+(1-p_-)(1+t)-p_-(1-p_+)(1-t)\big).
 \end{aligned}
\]
If $p_+\leq1$, the first term in parentheses dominates in absolute value since $p_+>p_-$. If $p_+>1$ and $t<1$ the second term in the expression for $\dot\phi$ contributes positively. In the remaining case $t\geq1$ Lemma \ref{ratio} below gives $p_-\leq2cr$. Here $2cr=(1-c')/2<1/2$ by Theorem \ref{vel} and Lemma \ref{basic}. Hence $p_-(p_+-1)<p_+(1-p_-)$, again giving $\dot\phi>0$.
\end{proof}

The inverse in Section 3 gives one way to continue the thermodynamic change of variables of Schecter, Gangardt and Kamenev \cite{SGK} through the sonic state. The determinant in Theorem \ref{hessian} diverges there. Write $C,J$ as functions of $X,Y$ via Theorem \ref{global}. Define on the whole open strip
\[
 \mathcal L(X,Y)=X C-\pi Y J-\big(uP(s)-E(s)\big).
\]
Here the expression in parentheses is evaluated directly at the inverse pair $Q,s$. In particular no choice of sheet is required on the separating curve.

\begin{thm}\label{dual}
The function $\mathcal L$ is real analytic on the strip, with
\[
 \mathcal L_X=C,\qquad \mathcal L_Y=-\pi J.
\]
Its Hessian is positive definite for $XY>1$, indefinite for $XY<1$ and of rank $1$ for $XY=1$. At $(d,1/d)$ the kernel is the line of slope $1/d^2$, transverse to the sonic curve.
\end{thm}

\begin{proof}
Analyticity follows directly from the inverse. Differentiating and applying Proposition \ref{response} gives the gradient off the sonic curve and then everywhere by continuity. Away from the curve the Hessian is the inverse of the Hessian in Theorem \ref{hessian} conjugated on both sides by the diagonal matrix with entries $1,-\pi$.

At $s=Q$ the Jacobian of $(C,J)$ in $(Q,s)$ has determinant zero, but $J_s=nU_k>0$. The rank is therefore $1$ and the kernel before changing coordinates is the tangent to the curve of constant current. At this point $\dot s=-1$ by the proof of Corollary \ref{gap}, so
\[
 \dot X=Z_Q-Z_k>0,\qquad \dot Y=(Z_Q-Z_k)/d^2.
\]
This gives the stated direction. The tangent to $XY=1$ has the opposite slope.
\end{proof}

Thus one can work with a single analytic potential at the cost of allowing its curvature to change sign. This is a stationary Legendre transformation. In particular the parameterization stays regular at the sonic point, where a description as a function of $C,J$ requires separate branches.

\section{Varying the current}

\subsection*{Two endpoint estimates}

We now prepare the change of current. At a given $Q$ write
\[
 h=nc,\qquad p=2cr,\qquad r=R(Q,-Q),\qquad \alpha=c'=1-2p.
\]
Throughout this section we use $p$ for the endpoint quantity $2cr$. The variable $h$ is the current which would make this particular interval sonic. Since $n'=n/c$, the number $\alpha$ is the logarithmic derivative of the sound speed with respect to the density. We use the following consequence of \cite[Theorem A]{AL},
\[
 0<p<1/4,\qquad dp/dQ>0 .
\]
Indeed $\alpha$ has strictly negative derivative and its endpoint limits are $1$ and $1/2$. This input uses the finite interval certificate in \cite{AL}. We indicate exactly where we use it. The first estimate below is independent of this input.

For clarity we record the dependence of the main results on earlier work. We use the finite interval certificate for Theorem B, through Lemmas \ref{weights}, \ref{ells} and Proposition \ref{slope}. We also use it in Proposition \ref{constant}, for the monotonicity and range of $\kappa_h$ in Theorem \ref{join} and in Proposition \ref{fourspeeds}. The independent large current argument in Section 10 uses $\alpha>1/2$ and the differentiated expansion in \cite[Section 6]{AL}. This expansion also enters Proposition \ref{second}.

Theorem G uses the same certificate through \cite[Theorem A]{AL}. Indeed the bound between successive densities in Proposition \ref{effectivefar} uses the decrease of $2\alpha-1$. We also use the opposite endpoint representation of \cite{AL} and the monotonicity of $2Qr$ from \cite{GT}. We use Section 3 there for the semicircle and the growth of the thermodynamic functions, Sections 5-7 for the edge profile, and the proof of Proposition 12.2 for the interior estimate in Section 5 below. The exterior limits used in Proposition \ref{diagonalinverse} come from \cite[Section 11]{GT}.

Translate the filled interval to $[0,L]$, with $L=2Q$, and denote the translated functions by $Z_L,R_L$. Write $x=Q+s$ and put
\[
 f(x,L)=\frac{R_L(x,0)}{Z_L(x)},\qquad f_0(L)=f(L,L)=\frac{r}{d}.
\]
It is important that the denominator is evaluated at the moving point.

\begin{lem}\label{ratio}
The function $f_0$ has strictly negative derivative on $(0,\infty)$. Moreover
\[
 f(x,L)>f_0(L)\quad(0\leq x<L),\qquad
 f(x,L)<f_0(L)\quad(x>L).
\]
In particular $p_-(s)<p$ for $s>Q$, and $p/\sqrt h$ decreases strictly with $h$.
\end{lem}

\begin{proof}
Differentiation at fixed $x$ adds just one endpoint. We have
\[
 \partial_L Z_L(x)=d R_L(x,L),\qquad
 \partial_L R_L(x,0)=r R_L(x,L),
\]
and consequently
\[
 f_L(x,L)=k(x,L)(f_0(L)-f(x,L)),\qquad
 k(x,L)=\frac{d R_L(x,L)}{Z_L(x)}>0 ,
\]
where $f_L$ denotes a partial derivative. In particular $f_0'(L)=f_x(L,L)$. Differentiating the quotient in the other variable at the edge gives
\[
 d f_0'(L)=K'(L)+\int_0^L K'(L-y)Z_L(y)\big(f(y,L)-f_0(L)\big)\,dy.
\]
This is $-2L/\pi+O(L^2)$ at small $L$, by boundedness of the functions and $K'(v)=O(v)$.

Suppose $L_0$ is the first zero of $f_0'$. For any $x<L_0$ with $x\geq0$, start at $L=x$ with $f(x,L)-f_0(L)=0$ and solve
\[
 \partial_L(f-f_0)=-k(f-f_0)-f_0'.
\]
The solution at $L_0$ is strictly positive. For $x=0$ we use the continuous extension to zero length. Substitution back in the edge integral gives $d f_0'(L_0)<0$, a contradiction. Solving the same equation forward and backward from $L=x$ now gives both comparisons. Finally $p_-=2cd f(x,L)$ and $p/\sqrt h=2\sqrt\pi f_0(L)$.
\end{proof}

Inside the interval the last bound on $p_-$ goes in the wrong direction for our purpose. There is a remedy. One has to attach a velocity to each endpoint, with a different sign at the $2$ ends. In the next result $s$ can have either sign.

\begin{lem}\label{weights}
For $-Q<s<Q$ write $u=U(s;Q)$ and $z=Z(s;Q)$. Then
\[
 A=\frac{dR_-(s)}{z}(c+u)<p,\qquad
 B=\frac{dR_+(s)}{z}(c-u)<p .
\]
The first bound is attained at the right edge and the second one at the left edge.
\end{lem}

\begin{proof}
Use $x,L$ as above. Write $w=c+u$, $H=2c$, so $A=dfw$, $B=k(H-w)$ and $p=Hr$. Reflection gives $B(x,L)=A(L-x,L)$. In the proof a prime denotes differentiation in $L$ at fixed $x$. We have
\[
 d'=rd,\qquad c'=1/2-p,\qquad u'=(U_Q-U_k)/2=B-1/2.
\]
Thus $w'=B-p$ and, by Lemma \ref{ratio},
\[
 A'=rA+k(pw/H-A)+df(B-p).
\]
At an interior contact $A=p$ this reduces to
\[
 A'=p(B-p)\left(\frac1w-\frac1H\right).
\]
In particular $A'\leq0$ if $B\leq p$. On the diagonal $x=L$ we have $A=p$, $w=H$, $B=0$ and the same partial derivative is zero.

We justify the first contact argument since a diagonal equality is present for every $L$. As $L\downarrow0$, $A,B,p=O(L)$ uniformly for $0\leq x\leq L$, and $r,k,df$ are bounded. Hence $A'=O(L)$, whereas $p'\to1/\pi$. Integration from $L=x$ proves $A<p$ for $x<L$ on small intervals. At any positive length the partial derivative of $A-p$ on the diagonal is $-p'<0$, by \cite{AL}. This excludes first contacts tending to the diagonal, by continuity and integration at fixed $x$. The opposite endpoint has $A=0$.

If the inequality fails, compactness therefore gives a first interior contact. At that length $B\leq p$ by reflection. The contact formula gives $(A-p)'<0$, impossible at a first contact from below.
\end{proof}

In particular with $0<s<Q$ and $t=u/c$ we have
\[
 p_-(1+t)<2p,\qquad p_+(1-t)<2p .
\]
Observe also that $U_k=1-A-B$ in the interior. Thus the last lemma gives the sharper density dependent bound $U_k>1-2p$ there, whereas the Fourier argument of Section 1 applies on the whole line without the curvature theorem for $c$.

\subsection*{The current derivative}

There is a simple sign reversal in the problem. At fixed $C$, Proposition \ref{response} gives $\mathcal B_J=-\phi<0$ on both branches. We will prove that at fixed $D$ both energies increase with the current. In fact their slopes already have this property.

Put $\ell(J)=C_h'(J)=c_h/n_h$. Regard the same $p$ as a function of $h=nc$ and write $\sigma=p/(1-p)$ at the current $h$. Then
\[
 \ell(h)=c/n,\qquad
 \frac{d\log\ell}{d\log h}=-\frac{p}{1-p}.
\]
This follows by dividing the logarithmic derivatives of $c/n$ and $nc$. Notice $0<\sigma<1/3$. The following asymmetric estimates reflect the different information available at the $2$ endpoints.

\begin{lem}\label{ells}
With $t=J/h$ we have
\[
 \frac{\ell(J)}{\ell(h)}\leq t^{-\sigma}\quad(t>1),\qquad
 \frac{\ell(J)}{\ell(h)}
 \geq\left(\frac{1-p\sqrt t}{1-p}\right)^2>1+\sigma(1-t)\quad(0<t<1).
\]
Here $h$ is arbitrary and $p=p(h)$.
\end{lem}

\begin{proof}
For $t>1$ integrate the logarithmic derivative using the increase of $p$ from \cite{AL}. For $t<1$ Lemma \ref{ratio} gives $p(hv)\geq p(h)\sqrt v$ on $[t,1]$. Thus
\[
 \log\frac{\ell(J)}{\ell(h)}
 \geq\int_t^1\frac{p\sqrt v}{1-p\sqrt v}\,\frac{dv}{v}
 =2\log\frac{1-p\sqrt t}{1-p}.
\]
For the last inequality square $1+\sigma(1-\sqrt t)$ and use $2(1-\sqrt t)>1-t$.
\end{proof}

We compare this ratio to the slope of a curve of fixed current in the coordinates of Section 3. To avoid a possible ambiguity, $\phi_z$ below is the derivative along that curve. Thus $\phi_z=\dot\phi/\dot z$ with a dot denoting differentiation in $Q$ at fixed $J$.

\begin{prop}\label{slope}
For $s>Q$ we have $\phi_z>\ell(J)$, and for $0<s<Q$ we have $\phi_z<\ell(J)$. At $s=Q$ the slope is $\ell(J)$.
\end{prop}

\begin{proof}
The $2$ derivative formulas in the proof of Corollary \ref{gap} give
\[
 \frac{\phi_z}{\ell(h)}=\frac{1-a v}{1+a v},
 \qquad a=\frac{p_-}{1-p_-}\left(1-\frac1{p_+}\right),\qquad
 v=\frac{t-1}{t+1}.
\]
Here $-1<a<1$, since $p_-<p_+$ and $p_-<1/2$ by the endpoint estimates. At $t=1$ the result follows.

For particles $t>1$ and Lemma \ref{ratio} gives $p_-<p$, hence $a<\sigma$. By convexity of the inverse hyperbolic tangent on $(0,1)$ we have
\[
 \frac{1-av}{1+av}>
 \frac{1-\sigma v}{1+\sigma v}\geq
 \left(\frac{1-v}{1+v}\right)^\sigma=t^{-\sigma}.
\]
Together with Lemma \ref{ells} this gives the first assertion.

For holes put $\delta=1-t\in(0,1)$. Now $v=-\delta/(2-\delta)$. If $p_+\leq1$, the ratio in question is at most $1$, so suppose $p_+>1$. Lemma \ref{weights} gives
\[
 p_-<\frac{2p}{2-\delta},\qquad 1<p_+<\frac{2p}{\delta},\qquad
 a<\frac{2p-\delta}{2-\delta-2p}.
\]
It remains to show that $(1-av)/(1+av)<1+\sigma\delta$. This is equivalent to
\[
 a<\frac{p(2-\delta)}{2-2p+p\delta}.
\]
The right hand side exceeds our bound on $a$, since cross multiplication gives the positive difference $2\delta(1-3p+p\delta)$. Apply Lemma \ref{ells} again.
\end{proof}

We can now differentiate at fixed drop. The derivative in the next theorem is taken at fixed coupling, so the units of the gas remain unchanged as the current varies.

\begin{thm}\label{current}
On both branches and for all $D,J>0$ we have
\[
 B_{DJ}>0,\qquad B_J>0 .
\]
Thus increasing the current increases the energy gained over any fixed interval of drops.
\end{thm}

\begin{proof}
Differentiate the coefficient $B_J=\ell(J)z-\phi$ in Proposition \ref{response} with respect to $D$ at fixed current. This gives
\[
 B_{DJ}=z_D\big(\ell(J)-\phi_z\big)>0
\]
by Theorem \ref{curve} and Proposition \ref{slope}. Finally $B_J$ tends to $\ell(J)d_h-\pi/d_h=0$ at the sonic point. This proves the second assertion and covers intervals starting at zero.
\end{proof}

In particular the current derivative changes sign when the reference for the potential is changed. The term $\ell(J)z$ comes entirely from moving this reference. Dropping it would reverse the monotonicity needed in the inverse problem.

\section{Two sum rules}

The comparison in Theorem \ref{curve} gives a sharp multiplicative bound close to the sonic point. On the particle side one can ask for the best additive bound over the whole half-line. The constant turns out to be exactly the sonic Bernoulli energy. We use $J$ for a fixed positive current throughout, unless a limit in $J$ is specified.

\begin{thm}\label{parttail}
On the supersonic side we have
\[
 0<B_{\rm I}(D,J)-D<C_h(J),\qquad
 \int_0^\infty \big(Z(s;Q)-1\big)\,dD=C_h(J),
\]
where $s,Q$ follow the particle branch. More precisely,
\[
 B_{\rm I}(D,J)=D+C_h(J)-\frac{\sqrt2 J}{\sqrt{D+C_h(J)}}+O_J(D^{-3/2})
\]
as $D\to\infty$.
\end{thm}

\begin{proof}
Set $T(v)=1/2-\arctan(v)/\pi$. Integration of the momentum equation and integration by parts in the energy equation give
\[
 \begin{aligned}
 P(k)&=k-\int_{-Q}^Q T(k-t)Z(t)\,dt,\\
 E(k)&=k^2/2-\mu-\int_{-Q}^Q T(k-t)W(t)\,dt .
 \end{aligned}
\]
For the first identity fix the constant at $k=0$ using evenness and $P(0)=-\pi n$. For the second use $E(\pm Q)=0$ in Lemma \ref{basic}. In particular there is no constant shift of the momentum at positive infinity.

Write $w(t)=uZ(t)-W(t)$. Since $u>c$, this is positive on the interval, of integral $2\pi J$. We obtain the exact formulas
\[
 \begin{aligned}
 C-B_{\rm I}&=\frac{(s-u)^2}{2}+\int_{-Q}^Q T(s-t)w(t)\,dt,\\
 s-u&=\int_{-Q}^Q K(s-t)w(t)\,dt .
 \end{aligned}
\]
The second one is the stationary equation $W(s)=uZ(s)$. The first proves the strict upper bound. The lower bound is Theorem \ref{curve}.

As $D\to\infty$ along this branch, $n=J/u\to0$, $Q=O_J(u^{-1})$ and $\mu=O_J(u^{-2})$. Since $s\geq u$, the second identity yields $s-u=O_J(u^{-2})$. Uniformly for $|t|\leq Q$,
\[
 T(s-t)=\frac{1}{\pi u}+O_J(u^{-3}).
\]
Thus $C-B_{\rm I}=2J/u+O_J(u^{-3})$. Using $C=D+C_h$ gives the expansion. Integrate $B_{{\rm I},D}-1$ from zero to a finite drop and let the upper limit tend to infinity to obtain the sum rule.
\end{proof}

The sharp constant itself can be recovered from the tangents at the sonic point, by varying the current.

\begin{prop}\label{constant}
The constant satisfies
\[
 C_h(J)=\pi\int_0^J\frac{dj}{d_h(j)^2},\qquad
 c_h^2<C_h(J)<\min\{\pi J,3c_h^2/2\}.
\]
Moreover $C_h(J)/c_h^2$ increases strictly from $1$ to $3/2$.
\end{prop}

\begin{proof}
The first identity is Proposition \ref{min}, since $C_h(0)=0$ by continuity. The bound by $\pi J$ follows at once. Since $J\ell(J)=c_h^2$,
\[
 \frac{C_h(J)}{c_h^2}=\int_0^1\frac{\ell(Jv)}{\ell(J)}\,dv.
\]
For $0<v<1$ the integrand increases strictly in $J$ by the strictly decreasing logarithmic derivative of $\ell$ in Section 4. It is between $1$ and $v^{-1/3}$ and tends to these values at the respective ends of the current range. Integration proves the result.
\end{proof}

A small current illustrates a point about the impenetrable approximation. With the present dimensionless variables we have the following estimate, uniform even for arbitrarily large drops.

\begin{prop}\label{smallj}
As $J\downarrow0$ we have
\[
 B_{\rm I}(D,J)-D=2J\arctan\sqrt{2D}+O(J^{3/2})
\]
uniformly on $D\geq0$.
\end{prop}

\begin{proof}
On this branch $Q\leq Q_h=O(\sqrt J)$ and $0\leq s-u\leq2J$ by the exact formulas above. Since $0\leq\mu\leq C_h$ we also have $0\leq u-\sqrt{2D}\leq\sqrt{2C_h}$. The function $T$ is Lipschitz. Thus
\[
 C-B_{\rm I}=2\pi J T(\sqrt{2D})+O(J^{3/2}).
\]
Subtract the same identity at $D=0$, where $B_{\rm I}=0$.
\end{proof}

For the hole branch the natural reference is the maximum hole energy at zero current and the same $C$. Define $Q_0(C)$ by $\mu(Q_0)=C$ and set
\[
 H(C)=-E(0;Q_0(C)),\qquad Z_0(C)=Z(0;Q_0(C)).
\]
By Lemma \ref{basic}, $H'(C)=Z_0(C)$. In particular $H(C)\sim4 C^{3/2}/3$ at infinity, since $Z_0(C)\sim2\sqrt C$ by Section 1.

\begin{thm}\label{holetail}
On the subsonic sheet $C=C_h+D$ we have
\[
 H(C)-\pi J<B_{\rm II}(D,J)<H(C)-H(C_h).
\]
The positive difference $B_{\rm II}-H(C)+\pi J$ decreases to zero as $D\to\infty$. In particular
\[
 \int_0^\infty \big(Z_0(C_h+D)-Z(s;Q)\big)\,dD=\pi J-H(C_h)
\]
along the hole branch.
\end{thm}

\begin{proof}
At fixed $C$, integrate $\mathcal B_{{\rm II},J}=-\phi$ from $0$ to $J$. At $0$ the turning rapidity is zero. Hence the difference in the statement is
\[
 L(C,J)=\int_0^J(\pi-\phi(C,j))\,dj>0.
\]
On the other hand $L_C=Z(s;Q)-Z_0(C)<0$, because $s>0$ and $Q<Q_0(C)$. At $C=C_h$ we have $L=\pi J-H(C_h)$ and this gives the upper bound.

To see why the limit is zero, write $P(s)=-\pi n+\int_0^s Z(k)\,dk$. Then
\[
 0<\pi-\phi=\frac{\int_0^s Z(k)\,dk-W(s)}n
       \leq\frac{s Z(0;Q)}{n}\leq\frac{2jZ(0;Q)}{n^2}
\]
for $j>0$, using Theorem \ref{vel}. Uniformly for $0\leq j\leq J$ the subsonic density tends to infinity, since $C\leq\mu+c^2/2$. Consequently $u=j/n=o(1)$ and $n\sim C$, $Q\sim2\sqrt C$. We obtain $L(C,J)=O_J(C^{-3/2})$. Integrating $-L_C$ proves the sum rule.
\end{proof}

One can also find the first term of the remainder without a higher order expansion of $H$.

\begin{prop}
At fixed $J>0$ we have
\[
 \mathcal B_{\rm II}(C,J)=H(C)-\pi J+J^2 C^{-3/2}+o(C^{-3/2})
\]
as $C\to\infty$.
\end{prop}
\begin{proof}
For $k/Q\to0$ we have $dR_\pm(k)\to1/2$ by the interior estimate in the proof of \cite[Proposition 12.2]{GT}. Thus $Z_Q\to1$, $Z_k\to0$. On $0\leq k\leq s$ the identities of Lemma \ref{basic} give $U_k\to1/2$, since $c/Z\to1/2$ and $U(k)\leq j/n$. All these estimates are uniform for $0\leq j\leq J$. Consequently $s=(2+o(1))j/n$ and
\[
 \pi-\phi=\frac c n\int_0^s Z_Q(k)\,dk=(2+o(1))j C^{-3/2}.
\]
Integrate in $j$ as above.
\end{proof}

One can use the second variable in the Hessian theorem to supplement the bounds of Theorem \ref{holetail}. This gives a comparison which is useful when the current is near its maximum at fixed $C$.

\begin{cor}
Set $J_*=J_*(C)$ and $d_*=d_h(J_*)$. Then
\[
 \max\left\{H(C)-\pi J,\frac{\pi}{d_*}(J_*-J)\right\}
 <\mathcal B_{\rm II}(C,J)<H(C)\left(1-\frac{J}{J_*}\right)
\]
for $0<J<J_*$. In particular $\pi/d_*<H(C)/J_*<\pi$.
\end{cor}

\begin{proof}
At fixed $C$ the graph is strictly convex by Theorem \ref{hessian}. Its endpoints are $(0,H(C))$ and $(J_*,0)$, and the limiting derivatives there are $-\pi$ and $-\pi/d_*$ by Proposition \ref{response}. Compare with the endpoint tangents and the chord. The slope of the chord lies strictly between the $2$ derivatives.
\end{proof}

\section{Recovering the coupling and current}

We return to physical units, with known mass $m$. Let $J$ now be the physical particle current, in particles per unit time, and put
\[
 S=\frac{mg^2}{\hbar^2},\qquad j=\frac{\hbar J}{S}.
\]
Thus $S$ is an energy and $j$ is the dimensionless current. The transformation of parameters is invertible, with
\[
 g=\hbar\sqrt{S/m},\qquad J=Sj/\hbar.
\]
We write $B_i$ for the functions computed in Sections 1-5. For a physical drop $D$ the physical turning energy is
\[
 b_i(D;S,j)=S B_i(D/S,j),\qquad i={\rm I},{\rm II}.
\]
For example, the small current result of Proposition \ref{smallj} shows that at fixed physical $J$, as $g\to\infty$,
\[
 \frac{b_{\rm I}(D;S,j)-D}{\hbar J}
   =2\arctan\sqrt{2D/S}+O(\sqrt j)
\]
uniformly on the half-line. At any fixed drop this tends to zero, in agreement with the impenetrable gas. Taking $D\to\infty$ first gives $C_h(j)/j$, which tends to $\pi$ as $j\to0$. This explains why the additive constant is lost if one starts with impenetrable bosons.

We now fix $2$ positive drops in physical units. Define
\[
 a(S,j)=\frac{b_{\rm I}(D_1;S,j)}{D_1},\qquad
 b(S,j)=\frac{b_{\rm II}(D_2;S,j)}{D_2}.
\]
It is convenient to denote by $d_h(j)$ the common dimensionless tangent at the current $j$. It increases strictly from $1$ to infinity with strictly positive derivative. Thus for each $x>1$ there is exactly one $j_x$ with $d_h(j_x)=x$.

\begin{thm}\label{inverse}
For any $D_1,D_2>0$ the map
\[
 (S,j)\longmapsto(a,b)
\]
is a real analytic diffeomorphism of the positive quadrant onto $1<a<b$. The current in the reconstruction satisfies $j_a<j<j_b$.
\end{thm}

\begin{proof}
Put $F_i(x,j)=B_i(x,j)/x$. By strict curvature and vanishing at zero,
\[
 F_{{\rm I},x}<0<F_{{\rm II},x}.
\]
Indeed $x F_{i,x}=B_{i,D}(x,j)-F_i(x,j)$ compares the final slope with its average. Since $x=D_i/S$ and $B_{i,J}>0$ by Theorem \ref{current}, we get
\[
 a_S>0,\quad b_S<0,\qquad a_j>0,\quad b_j>0 .
\]
In particular the Jacobian $a_S b_j-a_j b_S$ is strictly positive. Also
\[
 1<a<d_h(j)<b
\]
by Theorem \ref{curve}, even for unequal drops. This proves necessity and the bounds on $j$.

Conversely, prescribe $1<a_0<b_0$. For fixed $j$, the first ratio increases from $1$ to $d_h(j)$ as $S$ runs from zero to infinity. The first limit uses Theorem \ref{parttail} and the second one is the common tangent. Thus for every $j>j_{a_0}$ the equation $a(S,j)=a_0$ has exactly one solution $S(j)$, with $S'(j)=-a_j/a_S<0$.

As $j$ decreases to $j_{a_0}$ this solution tends to infinity. A finite limit would give $a_0<d_h(j_{a_0})=a_0$. Hence
\[
 \lim_{j\downarrow j_{a_0}} b(S(j),j)=a_0 .
\]
For clarity, $F_i(x,j)\to d_h(j_0)$ jointly as $(x,j)\to(0,j_0)$ for $j_0>0$. The inverse states tend to $Q_h(j_0)$ by the strict minimum in Proposition \ref{min}, and one can average the continuous limiting slope in Proposition \ref{response}.

The function $b(S(j),j)$ increases strictly, since $b_S<0$, $S'<0$ and $b_j>0$. At $j=j_{b_0}$ its value is strictly above $b_0$. It therefore takes the value $b_0$ precisely once. The analytic inverse function theorem finishes the proof.
\end{proof}

This proof is at the same time an algorithm. The outer search is on a finite interval obtained just from the sound speed. The inner search can use $D_1/S$ instead of $S$. An especially simple alternative is available when the tangent at the sonic point is accessible.

\begin{cor}
The common tangent $d_h$ and one turning energy at a known positive drop, on either specified branch, determine $g$ and $J$ uniquely. On the particle side every ratio in $(1,d_h)$ occurs, and on the hole side every ratio in $(d_h,\infty)$ occurs.
\end{cor}

\begin{proof}
The tangent fixes $j$. At this $j$ either ratio is strictly monotone in $S$. For the unbounded end of the hole range use Theorem \ref{holetail} and $H(C)\sim4 C^{3/2}/3$.
\end{proof}

There is a way of using only energy differences. For an interval $I=[L,R]$ of physical drops, where $0\leq L<R$, write
\[
 M_i(I)=\frac{b_i(R;S,j)-b_i(L;S,j)}{R-L}.
\]
An unknown additive offset of the energy on either branch disappears from this expression.

\begin{thm}\label{secant}
For any $2$ fixed intervals $I_1,I_2$ as above the map
\[
 (S,j)\longmapsto \big(M_{\rm I}(I_1),M_{\rm II}(I_2)\big)
\]
is again a real analytic diffeomorphism onto $1<a<b$. The intervals can overlap or coincide.
\end{thm}

\begin{proof}
For $L>0$ the ratio is an average of $B_{i,D}(D/S,j)$ over $L\leq D\leq R$. The derivative signs in $S$ follow from Theorem \ref{curve}, and those in $j$ from Theorem \ref{current}. Analyticity follows from the endpoint formula. At $L=0$ we already have these assertions. The averages straddle $d_h(j)$ strictly and converge to it as $S\to\infty$. As $S\downarrow0$ the particle average tends to $1$, by the bounded difference in Theorem \ref{parttail} applied at both endpoints. These are precisely the ingredients in the proof of Theorem \ref{inverse}.
\end{proof}

We give one consequence for errors in the data. Use $a,b$ for either pair of observations. If $\Delta=a_S b_j-a_j b_S$, then
\[
 \begin{pmatrix}dS\\ dj\end{pmatrix}
 =\frac1\Delta
 \begin{pmatrix} b_j&-a_j\\-b_S&a_S\end{pmatrix}
 \begin{pmatrix}da\\ db\end{pmatrix}.
\]
Thus $S$ increases with $a$ and decreases with $b$, while $j$ increases with both. This also gives exact bounds for finite errors.

\begin{cor}\label{errors}
Suppose the data vary independently in $[a_-,a_+]\times[b_-,b_+]$ with $1<a_-\leq a_+<b_-\leq b_+$. The extrema of $S$ occur at $(a_-,b_+)$ and $(a_+,b_-)$. Those of $j$ occur at $(a_-,b_-)$ and $(a_+,b_+)$, in increasing order in both cases.
\end{cor}
\begin{proof}
Integrate the signs of the inverse derivatives along the horizontal and vertical segments of the rectangle.
\end{proof}

The same corners as for $S$ give the extrema of $g$. Bounds for the physical current follow by multiplying bounds on $S$ and $j$ and dividing by $\hbar$, though these product bounds need not be sharp. On compact subsets of $1<a<b$ the inverse is locally Lipschitz with bounded derivative. A uniform estimate up to the diagonal is impossible, since $S$ can tend to infinity there with $j$ fixed.

\subsection*{A numerical reconstruction}

For a numerical example we take $^{87}$Rb with $m=1.44316\cdot10^{-25}$ kg. We generate the observations from a chosen gas and then recover its parameters from the observations alone. The values are illustrative. The data for this reconstruction are synthetic.

Choose the sonic rapidity $Q_h=2$ in the units of Section 1. Solving the integral equations at this single value gives
\[
 j=2.087965,\qquad C_h=2.071574,\qquad d_h=2.092471
\]
to the precision shown. Given a dimensionless drop $x>0$, solve the Bernoulli equation once on each side of $Q_h$, followed by $U(s)=j/n$. Table 1 gives the energies and the coordinates of Section 3.

\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$x$ & $B_{\rm I}$ & $B_{\rm II}$ & $X_{\rm I}$ & $Y_{\rm I}$ & $X_{\rm II}$ & $Y_{\rm II}$\\
\midrule
$0.125$ & $0.22193$ & $0.31462$ & $1.64724$ & $0.37133$ & $2.74132$ & $0.61859$\\
$0.25$ & $0.41953$ & $0.67562$ & $1.52612$ & $0.33953$ & $3.01703$ & $0.67286$\\
$0.5$ & $0.78321$ & $1.47922$ & $1.39781$ & $0.30307$ & $3.38669$ & $0.73814$\\
$1$ & $1.44728$ & $3.30361$ & $1.27456$ & $0.26314$ & $3.87851$ & $0.80879$\\
$2$ & $2.66125$ & $7.53929$ & $1.16942$ & $0.22120$ & $4.55367$ & $0.87598$\\
$4$ & $4.90868$ & $17.67002$ & $1.09188$ & $0.17909$ & $5.52815$ & $0.93006$\\
$8$ & $9.15974$ & $42.82552$ & $1.04368$ & $0.13934$ & $6.98033$ & $0.96574$\\
\bottomrule
\end{tabular}

\smallskip
Table 1. Dimensionless turning energies and responses at $Q_h=2$.
\end{center}

A common tangent can be difficult to see on a graph of the energies themselves. In Figure 2 we divide by the drop, so that the tangent appears as the common starting value. The $2$ marked points give the input for the reconstruction below.

\begin{center}
\begin{tikzpicture}[x=2.78cm,y=1.05cm,font=\small,>=stealth]
\definecolor{sea}{RGB}{0,113,125}
\definecolor{air}{RGB}{147,62,107}
\foreach \y in {1,2,3,4} {
 \draw[black!12] (0,\y)--(4,\y);
 \node[left] at (0,\y) {$\y$};}
\draw[->] (0,.76)--(4.28,.76) node[right]{$x$};
\draw[->] (0,.76)--(0,4.87) node[above]{$B_i/x$};
\foreach \x in {0,1,2,3,4} \draw (\x,.76)--(\x,.69) node[below]{$\x$};
\draw[black!55,dashed] (0,2.09247)--(4,2.09247) node[right]{$d_h$};
\draw[sea,very thick] plot[smooth] coordinates {(0,2.092471) (0.0025,2.147416) (0.01,2.204582) (0.0225,2.263693) (0.04,2.324413) (0.0625,2.386368) (0.09,2.449178) (0.1225,2.512481) (0.16,2.575960) (0.2025,2.639355) (0.25,2.702465) (0.3025,2.765143) (0.36,2.827294) (0.4225,2.888861) (0.49,2.949820) (0.5625,3.010168) (0.64,3.069920) (0.7225,3.129104) (0.81,3.187754) (0.9025,3.245909) (1,3.303611) (1.1025,3.360903) (1.21,3.417828) (1.3225,3.474428) (1.44,3.530742) (1.5625,3.586810) (1.69,3.642666) (1.8225,3.698345) (1.96,3.753879) (2.1025,3.809297) (2.25,3.864625) (2.4025,3.919889) (2.56,3.975111) (2.7225,4.030312) (2.89,4.085511) (3.0625,4.140725) (3.24,4.195969) (3.4225,4.251257) (3.61,4.306602) (3.8025,4.362015) (4,4.417505)};
\draw[air,very thick] plot[smooth] coordinates {(0,2.092471) (0.0025,2.039944) (0.01,1.989959) (0.0225,1.942562) (0.04,1.897744) (0.0625,1.855447) (0.09,1.815583) (0.1225,1.778041) (0.16,1.742699) (0.2025,1.709428) (0.25,1.678102) (0.3025,1.648595) (0.36,1.620787) (0.4225,1.594565) (0.49,1.569820) (0.5625,1.546455) (0.64,1.524374) (0.7225,1.503493) (0.81,1.483731) (0.9025,1.465015) (1,1.447276) (1.1025,1.430452) (1.21,1.414483) (1.3225,1.399316) (1.44,1.384901) (1.5625,1.371192) (1.69,1.358147) (1.8225,1.345724) (1.96,1.333888) (2.1025,1.322604) (2.25,1.311841) (2.4025,1.301567) (2.56,1.291757) (2.7225,1.282384) (2.89,1.273424) (3.0625,1.264854) (3.24,1.256654) (3.4225,1.248803) (3.61,1.241284) (3.8025,1.234078) (4,1.227170)};
\node[sea,above] at (3.4,4.32) {Lieb II};
\node[air,above] at (3.4,1.28) {Lieb I};
\draw[densely dotted,air] (1,.76)--(1,1.447276);
\fill[air] (1,1.447276) circle(2.4pt);
\draw[densely dotted,sea] (2,.76)--(2,3.769644);
\fill[sea] (2,3.769644) circle(2.4pt);
\fill (0,2.09247) circle(1.7pt);
\end{tikzpicture}

\small Figure 2. Ratios of turning energy to drop on opposite sides of the barrier.
\end{center}

We now use $h=2\pi\hbar$ for Planck's constant. Set $S/h=4$ Hz, and take $D_1/h=4$ Hz and $D_2/h=8$ Hz. The particle energy in the fourth row and the hole energy in the fifth row give
\[
 b_{\rm I}/h\simeq5.789105\ {\rm Hz},\qquad
 b_{\rm II}/h\simeq30.157148\ {\rm Hz}.
\]
Suppose we know just these frequencies, the $2$ drops and the mass. Starting with $a\simeq1.447276$ and $b\simeq3.769644$, we bracket the sonic rapidity between the roots of $d(Q)=a$ and $d(Q)=b$. For each trial rapidity the particle datum fixes $D_1/S$. We then compare the computed hole ratio at $D_2/S$ to $b$. With unrounded data the solution gives $Q_h=2$ and $S/h=4$ Hz, hence
\[
 \frac gh=\frac1{2\pi}\sqrt{\frac S m}\simeq21.56855\ {\rm Hz}\,\mu{\rm m},
 \qquad J=\frac{Sj}{\hbar}\simeq52.47628\ {\rm s}^{-1}.
\]
All frequencies here are ordinary frequencies.

What happens with less precise data? Table 2 repeats the inversion after rounding, or changing either input by $1\%$ with the other one fixed. The changes are applied before rounding the displayed numbers.

\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Input & $Q_h$ & $S/h$ (Hz) & $g/h$ (Hz $\mu$m) & $J$ ($\mathrm{s}^{-1}$)\\
\midrule
Original & $2.00000$ & $4.00000$ & $21.56855$ & $52.47628$\\
$a=1.4473$, $b=3.7696$ & $2.00004$ & $4.00035$ & $21.56949$ & $52.48332$\\
$1.01a,b$ & $2.03804$ & $4.13361$ & $21.92580$ & $56.85531$\\
$a,1.01b$ & $2.02195$ & $3.88573$ & $21.25823$ & $52.39229$\\
\bottomrule
\end{tabular}

\smallskip
Table 2. Sensitivity to the $2$ turning energies at fixed drops.
\end{center}

In this example raising the particle energy by $1\%$ changes the inferred current by about $8.3\%$. Raising the hole energy by the same proportion changes it by less than $0.2\%$. The signs for $g$ and $Q_h$ have the simple explanation given by Corollary \ref{errors}. The change in $J$ involves the product $Sj$.

For a second test, suppose the zero of frequency has been shifted independently on the $2$ branches. Use the same gas, take intervals $[0.5,1]$ and $[1,2]$ in $D/h$ measured in Hz, and shift the particle frequencies by $3$ Hz and the hole frequencies by $-2$ Hz. The readings in Hz at the left and right ends are now
\[
 \begin{array}{c|cc}
     &\text{left}&\text{right}\\ \hline
 {\rm I}&3.887729&4.678102\\
 {\rm II}&0.702465&3.916868
 \end{array}
\]
to $6$ decimal places. The first difference is divided by $0.5$ and the second by $1$. Thus the $2$ dimensionless inputs are now $1.580746$ and $3.214404$ to this precision. Inverting with Theorem \ref{secant} gives the same $Q_h$ and $S$ with the unrounded values, without using either offset.

This second test requires knowledge of the drops at both ends of each interval. An additive error in the \emph{potential} reference is a different matter. It moves the endpoints of the integrals in Theorem \ref{secant}. The cancellation only concerns additive errors in the ordinates of the dispersion measurements.

The calculations use Gauss-Legendre quadrature on the full rapidity interval, with the linear systems reduced by parity. We solve for the dressed functions with sources $1,k,k^2/2$, determine $\mu$ by $E(Q)=0$ and use the arctangent primitive for $P,E$. Orders $224$ and $320$ give the same displayed entries. The program checks the derivatives at $18$ states. It compares the Hessian determinant with a separate evaluation of the resolvent and integrates both sum rules up to a finite drop. These are numerical checks only.

There is a distinction between the data used here and those of Bragg spectroscopy. Fabbri and collaborators \cite{F} measured the response of one-dimensional rubidium gases, and Meinert and collaborators \cite{Mein} varied the interaction strength in cesium. De Nardis and collaborators \cite[Eq.~(32)]{DN} considered the recovery of a rapidity distribution from density fluctuations after a quench. Our inverse problem presupposes that the locations of the dispersion extrema can be extracted. The maximum intensity of a broadened line need not occur at either extremum.

\section{At the sonic point}

We now ask how the $2$ energies leave their common tangent. The answer involves the resolvent at \emph{equal} endpoints. In contrast, the logarithmic derivative $\alpha=c'$ of the sound speed in Section 4 involves the resolvent at \emph{opposite} endpoints.

We resume dimensionless units, writing $j$ for the current. Put $q=Q_h$, so that $j=n(q)c(q)$. The sign convention in the next result follows increasing density.

\begin{thm}\label{join}
The variable $y=\mathrm{sgn}(Q-q)\sqrt D$ parameterizes $0<Q<\infty$ analytically with analytic inverse on the whole line. The turning energies are the restrictions of one real analytic function
\[
 \mathcal T(y)=d_h\big(y^2+\kappa_h y^3+O(y^4)\big),\qquad
 \kappa_h=\frac{4R(q,q)}{3\sqrt{1+\alpha_h}} .
\]
In particular $B_{\rm II}-B_{\rm I}=2d_h\kappa_h D^{3/2}+O(D^{5/2})$ at equal drops. The coefficient $\kappa_h$ increases strictly from $4/(3\pi\sqrt2)$ to $(2\pi/9)\sqrt{2/3}$ as $j$ increases.
\end{thm}

\begin{proof}
Proposition \ref{min} gives $D''(q)=2(1+\alpha_h)>0$ at fixed current. Factoring out $(Q-q)^2$ gives the assertion about $y$, including analytic dependence on $j$. By Theorem \ref{vel}, the equation for $s$ has an analytic solution across $s=Q$, and $uP(s)-E(s)$ gives the same formula on both sides. By Section 3,
\[
 \mathcal T'(y)=2y z,\qquad z=Z(s;Q).
\]
At $Q=q$ we have $\dot s=-1$ by the proof of Corollary \ref{gap}. Thus
\[
 \left.\frac{dz}{dQ}\right|_{q}=Z_Q-Z_k=2d_h R(q,q).
\]
Since $dy/dQ=\sqrt{1+\alpha_h}$ there, integration gives the claimed coefficients. The even part cancels in the difference.

For completeness let us compute the full range of the diagonal entry. Translate and reflect the interval to $[0,2q]$ with the observation point fixed at zero. Differentiating the integral equation with respect to the upper endpoint and applying the inverse gives
\[
 \frac{d}{dq} R(q,q)=2R(q,-q)^2.
\]
At $q=0$ the limit is $K(0)=1/\pi$. At infinity use monotone convergence term by term in the Neumann series. A chain of $l$ kernels from zero to zero on the half-line contributes
\[
 \frac{1}{l}K^{*l}(0)=\frac{1}{\pi l^2}.
\]
Indeed, in the full convolution integral write the $l$ increments with sum zero and integrate in the first $l-1$. Their cyclic permutations preserve the product and volume element. Except for ties on a null set there is a unique minimum among the partial sums up to step $l-1$, including the initial zero. Just one cyclic shift, starting at that minimum, has all partial sums $\geq0$. The last equality follows from $\widehat K(\xi)=e^{-|\xi|}$. Summing gives $\pi/6$.

Together with the strict decrease of $\alpha$ in Section 4 this proves the range and the monotonicity.
\end{proof}

There is an alternative way of recognizing the constant. By Lemma \ref{basic},
\[
 -Z_k(q;q)/d_h=R(q,q)-R(q,-q).
\]
The second entry tends to zero, so the first entry tends to the negative logarithmic slope of the limiting rapidity profile. See Panfil and Ristivojevic \cite{Pan} for the local data, and \cite[Sections 5-7]{GT} for the profile.

The function $\mathrm{sgn}(y)\sqrt{\mathcal T(y)}$ is itself an analytic coordinate on the line. Indeed its derivative is positive by the formula for $\mathcal T'$, including the limiting value $\sqrt{d_h}$ at zero, and both energies go to infinity. Thus we can do the experiment the other way round, specifying an energy magnitude $\varepsilon$ and looking for the drops. With $B_i(D_i)=\varepsilon$ we find
\[
 D_{\rm I}-D_{\rm II}
 =2\kappa_h(\varepsilon/d_h)^{3/2}+O(\varepsilon^{5/2}).
\]
To see this, invert $y+\kappa_h y^2/2+O(y^3)$ at $\pm\sqrt{\varepsilon/d_h}$ and subtract the squares. Only odd powers survive. The ordering $D_{\rm I}>D_{\rm II}$ holds at all energies by Section 3.

\subsection*{Where are the turns?}

Here we use physical units. Let $X$ now denote oriented distance from the sonic point, positive on the subsonic side. Take a smooth potential with a nondegenerate maximum, and write its drop as
\[
 D(X)=aX^2+bX^3+O(X^4),\qquad a>0.
\]
For the transonic solution the slope of the velocity difference has magnitude
\[
 |(u-c)'(0)|=\sqrt{a(1+\alpha_h)/m}.
\]
Indeed in dimensionless units $u-c=-(1+\alpha_h)(Q-q)+O((Q-q)^2)$, and the velocity unit is $\sqrt{S/m}$. Thus the linear velocity gradient and the curvature of the potential are related even outside the mean field limit.

\begin{cor}\label{places}
For physical energy $\varepsilon>0$ small the positions defined by $b_i(D(X_i);S,j)=\varepsilon$ satisfy
\[
 X_i=\sigma_i\sqrt{\frac{\varepsilon}{a d_h}}
  -\frac{b+\kappa_h a^{3/2}/\sqrt S}{2a^2d_h}\,\varepsilon
  +O(\varepsilon^{3/2}),
 \qquad \sigma_{\rm I}=-1,\quad \sigma_{\rm II}=1.
\]
The first correction moves both positions by the same amount.
\end{cor}

\begin{proof}
The signed coordinate $y=X\sqrt{D(X)/(S X^2)}$ is smooth at zero. Substitution in $S\mathcal T(y)$ gives
\[
 d_h\big[aX^2+(b+\kappa_h a^{3/2}/\sqrt S)X^3+O(X^4)\big].
\]
Inverting its signed square root gives the result.
\end{proof}

Thus the width has no term of order $\varepsilon$. The midpoint does, even for an exactly parabolic drop. Conversely an asymmetric barrier can hide the effect completely to this order. For an even barrier the shift is towards the supersonic side.

We compare the laboratory levels $-\varepsilon$ on I and $+\varepsilon$ on II, using positive rest frame energies and momenta against the flow. Their magnitudes agree. A connection between waves across the sonic point would require a dynamical calculation, including a choice of modes. In particular these positions are local stationary points of a dispersion relation. The expansion as the momentum goes to zero gives no estimate of the validity of geometrical acoustics there.

\subsection*{Between the $2$ turns}

There is one calculation we can make between the turns without a wave equation. Assume now that the barrier is real analytic. Keep the physical momentum $p$ signed as in Section 1, so $p$ is negative on the hole side. Write $\mathcal E(X,p)$ for the signed rest energy minus $up$, with the physical units restored. Thus both turns lie on the \emph{same} analytic level $\mathcal E=-\varepsilon$. Locally
\[
 \mathcal E(X,p)=v(X)p+\beta(X)p^2+O(p^3),\quad
 v=c-u,\qquad \beta=\frac{1+\alpha}{4md}.
\]
Indeed $P_k=Z>0$ permits analytic inversion, and $2U_k(Q)=1+\alpha$. The background is analytic by Theorem \ref{join}. Put $G=v'(0)=\sqrt{a(1+\alpha_h)/m}>0$. The Hessian at $(0,0)$ has determinant $-G^2$, independently of the curvature in momentum.

Complex contours are used in dispersive wave theory by Leonhardt and Robertson \cite{LR} and Moreno-Ruiz and Bermudez \cite{MB}. Here we compute a local integral of the exact signed Lieb dispersion, allowing the curvature itself to vary with position.

\begin{prop}\label{action}
Between $X_{\rm I}$ and $X_{\rm II}$ the $2$ small roots of $\mathcal E(X,p)=-\varepsilon$ are conjugate for small $\varepsilon>0$. Denote the one with positive imaginary part by $p_+$. Then
\[
 \int_{X_{\rm I}}^{X_{\rm II}} Im\,p_+(X)\,dX
 =\frac{\pi\varepsilon}{G}
  +\pi\varepsilon^2\mathop{Res}_{X=0}\frac{\beta(X)}{v(X)^3}
  +O(\varepsilon^3).
\]
The integral extends real analytically to $\varepsilon=0$.
\end{prop}

\begin{proof}
Since $\beta(0)>0$, Weierstrass preparation in $p$ gives a monic quadratic times an analytic unit. At $\varepsilon=0$ the $2$ roots are $0$ and $-v/\beta+O(v^2)$, so its discriminant has a double zero in $X$ at zero. In a sufficiently small fixed disc the only zeros for small positive $\varepsilon$ are therefore the $2$ simple zeros found in Corollary \ref{places}. At $X=0$ the roots are nonreal, proving the first assertion.

On the boundary circle take the root that vanishes for $\varepsilon=0$. Uniformly there it is
\[
 p=-\varepsilon/v-\varepsilon^2\beta/v^3+O(\varepsilon^3).
\]
It continues through the disc cut along the segment joining the $2$ zeros. To the right of the segment it is the larger real root, so its upper boundary value on the cut is $p_+$, by continuation of the positive square root. Shrinking the positively oriented circle onto the cut gives $-2i$ times the integral in the statement. Termwise integration on the fixed circle gives the expansion and analyticity, since the residue of $1/v$ is $1/G$.
\end{proof}

For the impenetrable gas and a parabolic drop, $v=GX$ and $\beta=1/(2m)$, and the leading term is exact by integration of a semicircle. In general the first correction uses only the sound and flow speeds and the effective mass $1/(2\beta)$ near the crossing. The integral is a property of the analytic curve. Converting it to a probability would require additional information about the evolution and quantization of disturbances.

As a numerical check take $D(X)=X^2+0.3X^3$ in dimensionless units. We solve the full dispersion equation for complex rapidity and integrate the imaginary part of $P$ between the turns, with a sine substitution at the endpoints. Denote the integral by $A$. At $\varepsilon=0.02,0.01,0.005$ the values of $(A/\pi-\varepsilon/G)/\varepsilon^2$ are
\[
 \begin{array}{c|ccc|c}
 q&0.02&0.01&0.005&\text{residue}\\ \hline
 1&0.023351&0.023308&0.023287&0.023266\\
 2&0.016869&0.016839&0.016823&0.016808
 \end{array}
\]
where the last column uses a separate real calculation of the quadratic coefficient of $\beta(X)(X/v(X))^3$ at zero.

\section{The weak coupling crossover}

For a cubic correction to the sound line near a linear sonic crossing, the turning distance scales as frequency to the power $2/3$. See for instance Coutant and Parentani \cite[Eq.~(5)]{CP}. Corollary \ref{places} gives $1/2$. Which power should one expect for a weakly interacting gas?

The dispersion of the gas at rest supplies a clue. Pustilnik and Matveev \cite{PM,PM2} describe the passage from a quadratic correction to the sound line to corrections of orders $3$ and $5/3$ on the respective branches. A correction of order $p^\beta$ balances $|u-c|p$ at $p$ of order $|u-c|^{1/(\beta-1)}$. If $|u-c|$ vanishes linearly in distance, one thus expects the distance exponent $(\beta-1)/\beta$. To follow the transition we have to do the extremization while changing the state of the gas.

We take $q=Q_h\to\infty$, so $\gamma_h\sim4/q^2$ and $j\sim q^3/8$. Use the signed variable
\[
 \nu=-\sqrt{8/3}\,y,\qquad D=3\nu^2/8 .
\]
This sign puts the particle on the positive half-line, in agreement with the rapidity displacement $w=s-Q$. The transition occurs for $D$ of order one in the units of Section 1. This means a physical drop of order $S$, which can be very small.

\subsection*{The profile and its primitives}

Write
\[
 f(Q,w)=Z(Q+w;Q)/d,\quad
 T_f(Q,w)=\int_0^w f(Q,t)\,dt,\quad
 I_f(Q,w)=\int_0^w T_f(Q,t)\,dt .
\]
Derivatives in $Q$ of these functions hold $w$ fixed. The following facts about the edge of a large interval will be used. We give their precise form to distinguish the estimates on a growing interval from those needed for the first correction.

There is a simple reason for keeping track of this derivative. At fixed $w$ the observation point and the right endpoint move together. In the limit only the left endpoint recedes. In integral form the equation reads
\[
 f(Q,w)=\frac1d+\int_0^{2Q}K(w+t)f(Q,-t)\,dt .
\]
Thus the same values inside the interval determine the profile on both sides of the edge.

\begin{lem}\label{inputs}
There is a positive smooth decreasing function $H$ such that $f(Q,\cdot)\to H$ smoothly on compact intervals. It satisfies
\[
 H(w)=\int_0^\infty K(w+t)H(-t)\,dt,\qquad H(0)=1,\qquad H'(0)=-\pi/6 .
\]
Write $T,I,I_3$ for its first $3$ successive primitives vanishing at zero. As $v\to\infty$,
\[
 H(v)\sim\frac1{\sqrt{\pi v}},\qquad H(-v)\sim 2\sqrt{v/\pi}.
\]
For $|w|=o(Q)$ we have
\[
 f/H=1+O(|w|/Q),\qquad |\partial_Q f|\lesssim |w| f/Q^2 .
\]
On compact intervals $Q^2\partial_Q f\to-3T/8$ in $C^1$ and $Q\partial_Q(Q^2\partial_Q f)\to0$ uniformly.
\end{lem}

\begin{proof}
These are the edge estimates of \cite[Sections 5-7]{GT}. In particular the relative error follows by integrating the bound on $\partial_Q\log f$ from $Q$ to infinity. The value of $H'(0)$ also follows from the computation in Section 7.
\end{proof}

Define the rapidity parameter of the limiting turn by
\[
 \Psi(w)=T(w)/H(w),\qquad w_0=\Psi^{-1}(\nu).
\]
To justify inversion, put $A=(1+c')/2$ and $V=U(Q+w;Q)-c$. We have the exact identities
\[
 V f=A T_f-c\,\partial_Q T_f,\qquad
 \frac{E(Q+w)-cP(Q+w)}{d}=A I_f-c\,\partial_Q I_f .
\]
Indeed differentiate $P(Q+w)=dT_f$ in $Q$, using $P_Q=(P-W)/c$, $P_k=Z$ and $1-cd'/d=A$. This gives the first identity. Integration in $w$ gives the second. Consequently at a turn
\[
 V=u-c,\qquad B/d=(u-c)T_f-A I_f+c\,\partial_Q I_f .
\]
In particular $V\to3\Psi/4$ locally with its $w$ derivative. By Theorem \ref{vel}, $\Psi'\geq2/3$, so $\Psi$ is a diffeomorphism of the line. At infinity the equivalents in Lemma \ref{inputs} give $\Psi(w)\sim2w$ on the right and $\Psi(w)\sim2w/3$ on the left.

\begin{thm}\label{profile}
Put
\[
 \mathcal F(\nu)=\frac34\big(\nu T(w_0)-I(w_0)\big)
             =\frac34\max_{w\in\mathbb R}\big(\nu T(w)-I(w)\big).
\]
For every choice $0<D=o(q^2)$, as $q\to\infty$, we have
\[
 Q-q\sim-\nu/2,\qquad s-Q\sim w_0,\qquad P(s)/d_h\sim T(w_0),
\]
\[
 z/d_h\sim H(w_0),\qquad B/d_h\sim\mathcal F(\nu).
\]
Moreover $z/d_h$ converges in $C^1$ on compact intervals of $\nu$, including zero.
\end{thm}

\begin{proof}
The derivative in the maximum is $H(w)(\nu-\Psi(w))$, giving the unique maximizer and strict positivity of the maximum away from zero. We first localize the background. At $Q=rq$ for fixed $r>0$, Section 1 and $\mu'=c$ give
\[
 D/q^2\longrightarrow L(r)=r^2/4+r^{-4}/8-3/8.
\]
This is positive for $r\ne1$, hence $Q/q\to1$ by Proposition \ref{min}. Uniformly between $q$ and $Q$ one has $u/c\to1$, so $(u-c)'=-u/c-c'\to-3/2$. Integration, followed by integration of $D'=-(1+u/c)(u-c)$, gives
\[
 u-c\sim-3(Q-q)/2,\qquad D\sim3(Q-q)^2/2.
\]
These equivalents remain valid if $Q-q$ tends to zero. This proves the first assertion and gives $u-c\sim3\nu/4$.

By Theorem \ref{vel}, $|w|\leq2|u-c|=o(Q)$. Between zero and $w$ the relative estimate of Lemma \ref{inputs} can be integrated, so $T_f\sim T$, $I_f\sim I$ and
\[
 c|\partial_Q T_f|\lesssim (|w|/Q)|T_f|,\qquad
 c|\partial_Q I_f|\lesssim (|w|/Q) I_f .
\]
The velocity identity now gives $\Psi(w)\sim\nu$. Inversion gives $w\sim w_0$ by the linear behavior at zero and both infinities, and continuity elsewhere. The same replacements in $T,H,I$ preserve relative equivalents, by their power laws at the ends. As $d/d_h\to1$ this proves the assertions concerning $P$ and $z$.

In the last identity for $B/d$ there is no loss through subtraction. In fact $I H/T^2$ is strictly less than $1$ off zero by positivity of the maximum at $\nu=\Psi(w)$, and tends to $1/2$ at zero, $1/3$ at $+\infty$ and $3/5$ at $-\infty$. This proves the energy equivalent.

Finally on bounded $\nu$ intervals we have $dQ/d\nu\to-1/2$ uniformly, by dividing $3\nu/4$ by $D'$ and using the continuous value at zero. Thus $u-c\to3\nu/4$ also in $C^1$. In the velocity identity $\partial_Q V\to0$ locally uniformly at fixed $w$, by Lemma \ref{inputs} and $c''\to0$ by \cite[Lemma 3.3]{GT}, applied to $c=n/n'$. Since $V_w>1/2$, implicit differentiation gives $C^1$ convergence of $w$ to $w_0$. Apply this to $z/d_h=(d/d_h)f(Q,w)$ using $d'/d=2r(Q)\to0$, with $r(Q)=R(Q,-Q)$.
\end{proof}

Differentiating at the maximum and then expanding at the sonic point gives
\[
 \mathcal F'(\nu)=\tfrac34 T(w_0),\qquad
 \frac{d\mathcal F}{dD}=H(w_0),\qquad
 \mathcal F(\nu)=\tfrac38\nu^2-\tfrac{\pi}{24}\nu^3+O(\nu^4).
\]
The cubic coefficient agrees with the upper limit in Theorem \ref{join}. At the other end we find the following overlap with the classical laws.

\begin{cor}\label{overlap}
For $1\ll D\ll q^2$, meaning $D\to\infty$ and $D/q^2\to0$, we have
\[
 \begin{array}{c|cc}
     &s-Q & B/d_h\\ \hline
 {\rm I} &\sim\sqrt{2D/3}&\sim C_1D^{3/4}\\[2pt]
 {\rm II}&\sim-\sqrt{6D}&\sim C_2D^{5/4}
 \end{array}
 \qquad C_1=\frac{2(2/3)^{3/4}}{\sqrt\pi},\quad
 C_2=\frac{4\cdot6^{5/4}}{15\sqrt\pi}.
\]
In particular $B_{\rm II}/B_{\rm I}\sim(6\sqrt2/5)\sqrt D$ at equal drops.
\end{cor}

\begin{proof}
Use the $2$ linear equivalents of $\Psi$ in Theorem \ref{profile}. For $w_0=v\to\infty$, the equivalent of $(3/4)(T^2/H-I)$ is $2v^{3/2}/\sqrt\pi$. For $w_0=-v\to-\infty$ it is $4v^{5/2}/(15\sqrt\pi)$, giving the constants.
\end{proof}

For the physical drop $aX^2$ put $\xi=|X|\sqrt{a/S}$ and $\eta=\varepsilon/(S d_h)$. Then $\xi=\sqrt D$ in dimensionless notation. When $\eta\ll1$ the result is $\xi\sim\sqrt\eta$ on both sides. In the overlap one gets
\[
 \xi_{\rm I}\sim(\eta/C_1)^{2/3}\quad (1\ll\eta\ll q^{3/2}),\qquad
 \xi_{\rm II}\sim(\eta/C_2)^{2/5}\quad (1\ll\eta\ll q^{5/2}).
\]
The particle power $3/4$ in energy is the classical Bogoliubov cutoff law, as follows from the tangency of Macher and Parentani \cite{MP}. The hole power $5/4$ is the classical phase slip law of Langer and Ambegaokar \cite{LA}. We give the precise comparison at fixed $C$ below.

These inversions follow by monotonicity, bracketing the proposed drops by fixed relative changes. The windows are different because the same drop gives very different energies. For a general barrier one needs the quadratic approximation to hold throughout the part being used.

\subsection*{The first correction}

There are $2$ effects of comparable size. The shape of the edge changes, and the density at the turn differs from the sonic density. We keep the exact factor $d_h$ outside the expansion.

\begin{prop}\label{second}
Uniformly on compact signed $\nu$ intervals we have
\[
 \frac{B}{d_h}=\mathcal F(\nu)+\frac{\mathcal M(\nu)}q+o(q^{-1}),\qquad
 \mathcal M(\nu)=\frac{\nu T-2I}{16\pi}-\frac{\nu^2 T}8+
                      \frac{15}{32}(\nu I-I_3),
\]
where the primitives on the right are evaluated at $w_0$.
\end{prop}

\begin{proof}
Write $t=Q-q$. For bounded $t$, the expansion in \cite[Section 6]{AL}, in the form used in \cite[Section 9]{GT}, gives
\[
 c'=\frac12+\frac1{4\pi q}+o(q^{-1}),\qquad 1/c=2/q+o(q^{-1}).
\]
To see the factor in $c'$, recall that $c'=d\log c/d\log n$ and
$c^2=n(1-1/(2\pi\sqrt n)+o(n^{-1/2}))$ with a remainder of the same order after logarithmic differentiation. Integrate $(u-c)'=-1-c'-(u-c)/c$ and then $D'=-2(u-c)-(u-c)^2/c$. This gives
\[
 \begin{aligned}
 u-c&=-\tfrac32t+q^{-1}(-t/(4\pi)+3t^2/2)+o(|t|/q),\\
 D&=\tfrac32t^2+q^{-1}(t^2/(4\pi)-5t^3/2)+o(t^2/q).
 \end{aligned}
\]
Taking the signed square root and substituting back gives
\[
 \begin{aligned}
 t&=-\nu/2+q^{-1}(\nu/(24\pi)+5\nu^2/24)+o(q^{-1}),\\
 u-c&=3\nu/4+q^{-1}(\nu/(16\pi)+\nu^2/16)+o(q^{-1}),\\
 d/d_h&=1-\nu/(4q)+o(q^{-1}).
 \end{aligned}
\]
In the last line use $d'/d=(1-c')/(2c)$.

Integrating the derivative limit of Lemma \ref{inputs} to infinity gives $f=H+3T/(8q)+o(q^{-1})$. Thus, to the same accuracy,
\[
 T_f=T+\frac{3I}{8q},\qquad I_f=I+\frac{3I_3}{8q},\qquad
 c\,\partial_Q I_f=-\frac{3I_3}{16q}.
\]
The velocity identity and $\Psi'\geq2/3$ give $w=w_0+O(q^{-1})$. The leading term of the energy is stationary in $w$ at $w_0$, so replacing $w$ by $w_0$ costs only $O(q^{-2})$ in that term. Inserting the expansions in $(d/d_h)((u-c)T_f-A I_f+c\,\partial_Q I_f)$ gives the formula.
\end{proof}

A check using the original integral equations is given in Table 3. Here we fix $w_0$ and use $D=3\Psi(w_0)^2/8$ at every $q$. The actual rapidity displacement in the finite gas must be recomputed at each step.

\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$w_0$ & $D$ & $\mathcal F$ & $q=20$ & $q=40$ & $q=80$ & $\mathcal M$\\
\midrule
$1$ & $0.618586$ & $0.433804$ & $0.029329$ & $0.028631$ & $0.028287$ & $0.027993$\\
$-1$ & $0.262321$ & $0.350338$ & $-0.031619$ & $-0.032769$ & $-0.033411$ & $-0.034165$\\
\bottomrule
\end{tabular}

\smallskip
Table 3. The columns headed by $q$ give $q(B/d_h-\mathcal F)$.
\end{center}

For the finite gas we used $22q$ quadrature nodes and solved for the background first. For the limiting values we computed the edge integrals by Laplace inversion as explained below. At $q=80$ including the correction reduces the absolute error in $B/d_h$ from $0.000354$ to about $0.000004$ on I and from $0.000418$ to about $0.000009$ on II.

\subsection*{Does the exponent overshoot?}

For a quadratic drop the logarithmic derivative of distance with respect to the turning energy is
\[
 e_q(\nu)=\frac{d\log\sqrt D}{d\log B}
         =\frac{B}{2Dz}
         =\int_0^1 t\,\frac{z(t\nu)}{z(\nu)}\,dt .
\]
Here $z$ is evaluated at fixed $q$ and the integral defines the value at zero. By Theorem \ref{profile} the convergence to $e=\mathcal F/(2D H(w_0))$ is locally $C^1$. The endpoints in Corollary \ref{overlap} give the limiting powers, but do not by themselves decide what happens in between.

\begin{thm}\label{mono}
The limiting exponent $e$ has strictly positive derivative on the entire signed $\nu$ axis. Its values satisfy
\[
 e(-\infty)=2/5,\qquad e(0)=1/2,\qquad e(+\infty)=2/3.
\]
Thus as the drop increases the exponent rises strictly on I and falls strictly on II.
\end{thm}

\begin{proof}
Put $v=|w_0|$ and take $\delta=1$ on II, $\delta=-1$ on I. For this proof only, use the following functions of $v>0$,
\[
 F(v)=H(-\delta v),\qquad P(v)=\int_0^v F(t)\,dt,\qquad
 I(v)=\int_0^v P(t)\,dt,\qquad R=P/F,\qquad L=I/F .
\]
Then $R=|\nu|$, $R'\geq2/3$, and
\[
 e=1-\rho,\qquad \rho=L/R^2=IF/P^2 .
\]
In particular $0<\rho<1$ since $I=\int_0^v RF<R(v)P(v)$. The limits follow from the equivalents in Lemma \ref{inputs}. We will rule out a stationary value of $\rho$ by proving strict convexity of $L$ as a function of $R$.

The Laplace transform from \cite[Section 6]{GT} is
\[
 \widehat F(s)=s^{-1}\exp\left(\delta\int_0^\infty e^{-sv}\frac{\chi(v)}v\,dv\right),
 \qquad \chi(v)=\tfrac12\left(\coth(\pi v)-\frac1{\pi v}\right).
\]
Here $k=\chi'$ is positive and decreasing, and $\chi(0)=0$, $\chi(\infty)=1/2$. To prove that $k$ decreases we need $\sinh^3 x>x^3\cosh x$ for $x>0$. Indeed the derivative of $3\log(\sinh x/x)-\log\cosh x$, multiplied by $x\sinh x\cosh x$, is $x(2\cosh^2 x+1)-3\sinh x\cosh x$. This vanishes at zero and has derivative $4\sinh x(x\cosh x-\sinh x)>0$.

Logarithmic differentiation of the transform, with $\widehat k=s\widehat\chi$, now gives the convolution equations on the positive half-line
\[
 vF'=\delta k*F,\qquad vP'=P+\delta k*P,\qquad
 vI'=2I+\delta k*I .
\]
In particular $F'$ has strict sign $\delta$. To test convexity put $b=PF'/F^2$, $a=FF''/(F')^2$. Direct expansion gives
\[
 R'L''-L'R''=\frac{1}{F^3}
 \begin{vmatrix}F&P&I\\ F'&F&P\\ F''&F'&F\end{vmatrix}
 =1-2b+b^2\big(\rho+(1-\rho)a\big).
\]
On I, $b<0$ and $a>0$. Indeed differentiating the integral equation for $H$ and integrating by parts gives
\[
 -H'(v)=K(v)+\int_0^\infty K(v+t)\frac{d}{dt}H(-t)\,dt .
\]
Differentiating again gives $H''(v)>0$, by the sign of $K'$ on the positive axis. These operations are justified by the growth bound in Lemma \ref{inputs} and monotonicity.

On II we have $\rho>1/2$, by writing $I=\int_0^v PP'/F$ and replacing $F(t)$ by $F(v)$. Put
\[
 g=\frac{vF'}F,\qquad g_1=\frac{k*P}{P}.
\]
Since $F$ increases, $0<g\leq\chi(v)<1/2$. Also $vF'=k*F$ increases, so $a\geq-1/g$. We have $R(t)\geq2t/3$. With the increasing weight $k(v-t)F(t)$ on $[0,v]$ the average of $t$ is at least $v/2$, by pairing $t$ and $v-t$. Consequently
\[
 \frac{g_1}{1+g_1}=\frac{(k*P)(v)}{vF(v)}
  =\frac{\int_0^v k(v-t)F(t)R(t)\,dt}{vF(v)}
  \geq\frac{g}{3}.
\]
This yields $b=g/(1+g_1)\leq g(1-g/3)\leq5/12$. The determinant divided by $F^3$ is therefore bounded below by
\[
 1-2b-\tfrac12 b^2(1/g-1)\ \geq\ 1-10/12-1/8>0 ,
\]
using $b\leq g$ and $g(1-g)\leq1/4$. This proves the claimed convexity on both sides.

Finally the $3$ convolution equations give
\[
 \frac{v\rho'}{\rho}
 =\delta\int_0^v k(v-t)\frac{F(t)}{F(v)}
 \left(1-2\frac{R(t)}{R(v)}+\frac{L(t)}{L(v)}\right)dt .
\]
If $\rho'(v)=0$, the slope $dL/dR$ at $v$ is $2L(v)/R(v)$. Strict convexity places every earlier point strictly above this tangent. This says precisely that the expression in parentheses is positive for $t<v$, a contradiction. The limits thus fix the signs everywhere off zero. At zero the expansion following Theorem \ref{profile} gives $e'(0)=\pi/36$.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1.36cm,y=13cm,font=\small]
\definecolor{sea}{RGB}{0,113,125}
\definecolor{air}{RGB}{147,62,107}
\foreach \x in {-4,-2,0,2,4}{
 \draw[black!12] (\x,.37)--(\x,.69);
 \node[below] at (\x,.37) {$10^{\x}$};}
\foreach \y/\z in {.6666667/{2/3},.5/{1/2},.4/{2/5}}{
 \draw[black!35,dashed] (-4,\y)--(4,\y);
 \node[left] at (-4,\y) {$\z$};}
\draw[black!55] (-4,.69)--(-4,.37)--(4,.37);
\begin{scope}
\clip (-4,.37) rectangle (4,.69);
\draw[sea,very thick] plot[smooth] coordinates {(-5.625397,0.5002193) (-5.425249,0.5002761) (-5.225063,0.5003477) (-5.024828,0.5004378) (-4.824532,0.5005513) (-4.624159,0.5006942) (-4.423690,0.5008743) (-4.223098,0.5011013) (-4.022353,0.5013873) (-3.821412,0.5017478) (-3.620226,0.5022023) (-3.418730,0.5027757) (-3.216841,0.5034993) (-3.014455,0.5044127) (-2.811440,0.5055663) (-2.607625,0.5070239) (-2.402798,0.5088657) (-2.196685,0.5111930) (-1.988945,0.5141313) (-1.779151,0.5178335) (-1.566787,0.5224797) (-1.351247,0.5282687) (-1.131882,0.5353953) (-0.908085,0.5440044) (-0.679465,0.5541189) (-0.446070,0.5655591) (-0.208600,0.5778974) (0.031571,0.5905036) (0.272620,0.6026888) (0.512692,0.6138768) (0.750280,0.6237126) (0.984409,0.6320707) (1.214627,0.6389982) (1.440883,0.6446404) (1.663382,0.6491823) (1.882467,0.6528108) (2.098535,0.6556957) (2.311989,0.6579830) (2.523206,0.6597936) (2.732529,0.6612258) (2.940257,0.6623584) (3.146649,0.6632542) (3.351927,0.6639629) (3.556278,0.6645237) (3.759861,0.6649677) (3.962807,0.6653193) (4.165227,0.6655979) (4.367213,0.6658188) (4.568841,0.6659938) (4.770175,0.6661327) (4.971267,0.6662428) (5.172159,0.6663302) (5.372889,0.6663995) (5.573484,0.6664545) (5.773970,0.6664982) (5.974367,0.6665329) (6.174690,0.6665604)};
\draw[air,very thick] plot[smooth] coordinates {(-5.626540,0.4997809) (-5.426687,0.4997242) (-5.226873,0.4996529) (-5.027107,0.4995631) (-4.827402,0.4994501) (-4.627772,0.4993079) (-4.428238,0.4991291) (-4.228823,0.4989042) (-4.029560,0.4986213) (-3.830486,0.4982659) (-3.631648,0.4978193) (-3.433108,0.4972585) (-3.234939,0.4965550) (-3.037233,0.4956732) (-2.840104,0.4945697) (-2.643689,0.4931914) (-2.448154,0.4914746) (-2.253695,0.4893442) (-2.060539,0.4867147) (-1.868933,0.4834940) (-1.679131,0.4795917) (-1.491357,0.4749360) (-1.305754,0.4694997) (-1.122304,0.4633357) (-0.940762,0.4566087) (-0.760618,0.4496008) (-0.581166,0.4426662) (-0.401652,0.4361398) (-0.221440,0.4302514) (-0.040093,0.4250999) (0.142643,0.4206849) (0.326888,0.4169535) (0.512676,0.4138316) (0.699985,0.4112406) (0.888750,0.4091043) (1.078882,0.4073526) (1.270276,0.4059231) (1.462817,0.4047612) (1.656391,0.4038202) (1.850882,0.4030602) (2.046183,0.4024481) (2.242190,0.4019562) (2.438812,0.4015616) (2.635963,0.4012456) (2.833569,0.4009928) (3.031563,0.4007909) (3.229886,0.4006297) (3.428488,0.4005012) (3.627324,0.4003987) (3.826359,0.4003171) (4.025559,0.4002522) (4.224897,0.4002005) (4.424350,0.4001594) (4.623900,0.4001267) (4.823528,0.4001007) (5.023223,0.4000800) (5.222972,0.4000636)};
\end{scope}
\node[sea,right] at (4,.662) {I};
\node[air,right] at (4,.406) {II};
\node[right] at (4.22,.365) {$D$};
\end{tikzpicture}

\smallskip
Figure 3. Limiting distance exponents against the dimensionless drop.
\end{center}

For the graph and Table 3 we invert the Laplace transform in the proof, dividing by further powers of $s$ for the primitives. With $x=s/(2\pi)$ the integral in the exponential equals $\log\Gamma(x)-(x-1/2)\log x+x-\log(2\pi)/2$. The computation uses the analytic branch of $\log\Gamma$ real on the positive axis.

On any fixed compact $\nu$ interval the strict direction of change persists for sufficiently large $q$, by $C^1$ convergence. The restriction matters. At each fixed $q$, $B_{\rm I}\sim D$ and $B_{\rm II}\sim4D^{3/2}/3$ at infinity by Section 5. By monotonicity of the derivatives, bounding them by secants at $(1\pm\varepsilon)D$ and letting $\varepsilon\downarrow0$ gives the respective limits $1/2$ and $1/3$ for $e_q$. In particular the particle exponent must eventually turn back.

\subsection*{The phase slip barrier}

There is another way of observing the hole crossover. Keep the Bernoulli energy $C$ fixed and increase the current towards $J_*(C)$. The hole maximum is then the height of the tilted Lieb II curve above its value at zero momentum. We call this the \emph{spectral barrier}. In the classical limit its normalized shape has a familiar interpretation.

For a narrow superconducting channel Langer and Ambegaokar \cite{LA} computed the saddle energy for a phase slip. McCumber \cite{MC} treated a current source. In the normalization of Golubev and Zaikin \cite[Eq.~(23)]{GZ}, write $\tau$ for the current divided by its critical value. Use the smaller root $k\geq0$ in
\[
 \tau=\frac{3\sqrt3}{2}k(1-k^2),\qquad 0\leq k\leq1/\sqrt3 .
\]
Then the barrier divided by its zero current value is
\[
 \Lambda(\tau)=\sqrt{1-3k^2}-\sqrt{2/3}\,\tau\theta,\qquad
 \theta=\arctan\frac{\sqrt{1-3k^2}}{\sqrt2\,k}.
\]
The endpoint values are taken by continuity. In the notation of Langer and Ambegaokar \cite[Eqs.~(3.13), (3.15)]{LA} the parameter $\Delta$ is $1-3k^2$ and the excess phase is $2\theta$. In the notation of Golubev and Zaikin \cite{GZ} one sets $\cos\alpha=1-3k^2/2$. In particular the factor $\sqrt2$ in the arctangent comes from the phase, and the term proportional to $\tau$ includes the work of the current source.

For the gas, put $q_*=Q_h(J_*)$, and use stars in the same way for $d,c$ and $\kappa$. Consider the dimensionless function
\[
 L_C(\tau)=\mathcal B_{\rm II}(C,\tau J_*)/H(C),\qquad 0\leq\tau\leq1 .
\]
The denominator is the exact zero current value in Section 5. We use one-sided derivatives at the endpoints.

\begin{thm}\label{LAshape}
As $C\to\infty$ the normalized spectral barrier satisfies
\[
 L_C\longrightarrow\Lambda\quad\text{in }C^1[0,1],\qquad
 -\Lambda'(\tau)=\sqrt{2/3}\,\theta .
\]
At every finite $C>0$, writing $\delta=1-\tau$, we have
\[
 H(C)L_C(1-\delta)=d_*c_*^2\delta+d_*\kappa_*c_*^3\delta^{3/2}
                  +O_C(\delta^2).
\]
Thus the barrier closes linearly at finite coupling, whereas $\Lambda(1-\delta)\sim (4\cdot6^{3/4}/15)\delta^{5/4}$.
\end{thm}

\begin{proof}
For fixed $0<\tau<1$ let $t=u/c$ in the subsonic background. Since $C\leq\mu+c^2/2$, the density tends to infinity. We have $n\sim c^2$, $\mu\sim c^2$, $c_*^2\sim2C/3$ and $J_*\sim c_*^3$. Consequently
\[
 \tau=\frac{3\sqrt3\,t}{(2+t^2)^{3/2}}+o(1).
\]
The main term increases strictly from zero to one on $[0,1]$. Thus $t\to\cos\theta$ and $u/\sqrt{2C}\to k$, since $k=\cos\theta/\sqrt{2+\cos^2\theta}$.

The semicircle estimates of \cite[Section 3]{GT} give $s/Q\to\cos\theta$ by monotonicity of $U$. Integrating $Z$ and $W$ from the edge and using $Q\sim2c$ gives
\[
 \frac{-P(s)}n\longrightarrow2(\theta-\sin\theta\cos\theta),\qquad
 \frac{-E(s)}{nc}\longrightarrow\frac43\sin^3\theta .
\]
These are the momentum and energy of a gray soliton in the units of the gas. See, for instance, the phase slip calculation of Fil and Shevchenko \cite{FS}. Since $H(C)\sim4 C^{3/2}/3$ and $c^2/C\to1-k^2$, we get
\[
 L_C(\tau)\longrightarrow
 (1-k^2)^{3/2}\Big(\sin^3\theta-\tfrac32\cos\theta
                 (\theta-\sin\theta\cos\theta)\Big)=\Lambda(\tau).
\]
The equality follows on substituting $\cos\theta=\sqrt2\,k/\sqrt{1-k^2}$. The momentum term in the moving gas is essential for this identification.

We have $uz/n\to2\cos\theta\sin\theta$, again by the semicircle estimate. Hence $\phi\to2\theta$, and Proposition \ref{response} gives
\[
 -L_C'(\tau)=J_*\phi/H(C)\longrightarrow\sqrt{2/3}\,\theta .
\]
This holds also at $0,1$ since $J_*/H(C)\to1/\sqrt6$ and the endpoint values of $\phi$ are $\pi,\pi/d_*$. The derivatives are monotone in $\tau$ by Theorem \ref{hessian}. Pointwise convergence of monotone functions to a continuous limit on a compact interval is uniform, as is seen by bracketing on a finite mesh. Integration gives the asserted convergence.

At fixed $C$ we have $D=C_h(J_*)-C_h(J)=c_*^2\delta+O_C(\delta^2)$. Apply Theorem \ref{join}, using analyticity of the coefficients at $J_*$. This recovers the critical slope $\pi/d_*$ in Section 5 in absolute current units. Finally $\delta\sim\theta^4/6$ in the limiting formula. Integrate the derivative of $\Lambda$ to obtain the classical coefficient, in agreement with Golubev and Zaikin \cite[Eq.~(36)]{GZ}.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=10.4cm,y=3.35cm,font=\small]
\definecolor{sea}{RGB}{0,113,125}
\definecolor{air}{RGB}{147,62,107}
\definecolor{och}{RGB}{179,100,10}
\foreach \x in {0,0.25,0.5,0.75,1}{
 \draw[black!12] (\x,0)--(\x,1.35);
 \node[below] at (\x,0) {$\x$};}
\foreach \y in {0,0.4,0.8,1.2}{
 \draw[black!12] (0,\y)--(1,\y);
 \node[left] at (0,\y) {$\y$};}
\draw[black!55] (0,1.35)--(0,0)--(1,0);
\draw[sea,thick] plot coordinates {(0.0000000,1.1682293) (0.2810739,1.0851686) (0.3905968,1.0509610) (0.4701278,1.0248785) (0.5335517,1.0030533) (0.5863721,0.9839900) (0.6314769,0.9669235) (0.6706212,0.9514005) (0.7049746,0.9371266) (0.7353683,0.9238977) (0.7624210,0.9115652) (0.7866099,0.9000170) (0.8083140,0.8891658) (0.8278405,0.8789417) (0.8454437,0.8692875) (0.8613372,0.8601558) (0.8757027,0.8515063) (0.8886964,0.8433043) (0.9004542,0.8355198) (0.9110951,0.8281261) (0.9207240,0.8210998) (0.9294341,0.8144196) (0.9373086,0.8080665) (0.9444221,0.8020231) (0.9508420,0.7962736) (0.9566290,0.7908033) (0.9618383,0.7855988) (0.9665204,0.7806478) (0.9707209,0.7759387) (0.9744820,0.7714609) (0.9778421,0.7672043) (0.9808366,0.7631598) (0.9834979,0.7593187) (0.9858562,0.7556729) (0.9879389,0.7522148) (0.9897717,0.7489374) (0.9913781,0.7458342) (0.9927798,0.7428989) (0.9939971,0.7401258) (0.9950486,0.7375095) (0.9959514,0.7350451) (0.9967214,0.7327279) (0.9973734,0.7305534) (0.9979210,0.7285177) (0.9983765,0.7266170) (0.9987515,0.7248479) (0.9990566,0.7232071) (0.9993013,0.7216916) (0.9994946,0.7202988) (0.9996443,0.7190263) (0.9997578,0.7178716) (0.9998415,0.7168329) (0.9999013,0.7159083) (0.9999423,0.7150962) (0.9999689,0.7143951) (0.9999850,0.7138040) (0.9999939,0.7133217) (0.9999981,0.7129474) (0.9999996,0.7126806) (1.0000000,0.7125206) (1.0000000,0.7124673)};
\draw[och,thick] plot coordinates {(0.0000000,1.2508907) (0.2819978,1.1348889) (0.3918088,1.0862736) (0.4715031,1.0485878) (0.5350212,1.0165011) (0.5878905,0.9879582) (0.6330121,0.9619098) (0.6721494,0.9377362) (0.7064782,0.9150359) (0.7368339,0.8935323) (0.7638386,0.8730257) (0.7879720,0.8533668) (0.8096151,0.8344414) (0.8290769,0.8161600) (0.8466130,0.7984515) (0.8624382,0.7812590) (0.8767349,0.7645362) (0.8896603,0.7482460) (0.9013508,0.7323581) (0.9119259,0.7168486) (0.9214909,0.7016985) (0.9301394,0.6868938) (0.9379548,0.6724245) (0.9450119,0.6582846) (0.9513782,0.6444716) (0.9571146,0.6309868) (0.9622763,0.6178345) (0.9669137,0.6050221) (0.9710726,0.5925599) (0.9747951,0.5804600) (0.9781194,0.5687368) (0.9810810,0.5574052) (0.9837122,0.5464807) (0.9860430,0.5359782) (0.9881009,0.5259115) (0.9899112,0.5162921) (0.9914974,0.5071292) (0.9928811,0.4984290) (0.9940824,0.4901945) (0.9951198,0.4824259) (0.9960103,0.4751200) (0.9967697,0.4682711) (0.9974125,0.4618715) (0.9979522,0.4559112) (0.9984011,0.4503791) (0.9987706,0.4452630) (0.9990711,0.4405503) (0.9993122,0.4362280) (0.9995024,0.4322834) (0.9996499,0.4287041) (0.9997616,0.4254781) (0.9998440,0.4225944) (0.9999029,0.4200427) (0.9999432,0.4178136) (0.9999694,0.4158987) (0.9999853,0.4142909) (0.9999940,0.4129839) (0.9999981,0.4119726) (0.9999996,0.4112531) (1.0000000,0.4108225) (1.0000000,0.4106792)};
\draw[air,thick] plot coordinates {(0.0000000,1.2766421) (0.2822228,1.1506488) (0.3921037,1.0976893) (0.4718374,1.0565228) (0.5353781,1.0213722) (0.5882590,0.9900105) (0.6333843,0.9613005) (0.6725197,0.9345695) (0.7068423,0.9093815) (0.7371886,0.8854349) (0.7641813,0.8625111) (0.7883011,0.8404461) (0.8099292,0.8191132) (0.8293752,0.7984121) (0.8468949,0.7782621) (0.8627034,0.7585972) (0.8769834,0.7393627) (0.8898922,0.7205128) (0.9015664,0.7020087) (0.9121255,0.6838174) (0.9216751,0.6659106) (0.9303086,0.6482641) (0.9381097,0.6308567) (0.9451533,0.6136703) (0.9515066,0.5966891) (0.9572308,0.5798996) (0.9623811,0.5632902) (0.9670077,0.5468510) (0.9711567,0.5305737) (0.9748698,0.5144514) (0.9781856,0.4984790) (0.9811393,0.4826525) (0.9837634,0.4669695) (0.9860876,0.4514288) (0.9881395,0.4360312) (0.9899444,0.4207789) (0.9915258,0.4056762) (0.9929052,0.3907295) (0.9941027,0.3759477) (0.9951367,0.3613433) (0.9960243,0.3469324) (0.9967811,0.3327364) (0.9974218,0.3187837) (0.9979596,0.3051119) (0.9984069,0.2917714) (0.9987751,0.2788292) (0.9990745,0.2663722) (0.9993147,0.2545069) (0.9995043,0.2433536) (0.9996512,0.2330330) (0.9997625,0.2236482) (0.9998446,0.2152696) (0.9999032,0.2079272) (0.9999434,0.2016138) (0.9999695,0.1962943) (0.9999853,0.1919181) (0.9999940,0.1884298) (0.9999981,0.1857769) (0.9999996,0.1839152) (1.0000000,0.1828117) (1.0000000,0.1824462)};
\draw[black,densely dashed,thick] plot coordinates {(0.0000000,1.2825498) (0.0360590,1.2665180) (0.0720416,1.2504861) (0.1078721,1.2344542) (0.1434756,1.2184223) (0.1787792,1.2023905) (0.2137118,1.1863586) (0.2482050,1.1703267) (0.2821933,1.1542948) (0.3156148,1.1382630) (0.3484112,1.1222311) (0.3805283,1.1061992) (0.4119163,1.0901674) (0.4425298,1.0741355) (0.4723282,1.0581036) (0.5012756,1.0420717) (0.5293408,1.0260399) (0.5564977,1.0100080) (0.5827248,0.9939761) (0.6080051,0.9779442) (0.6323265,0.9619124) (0.6556812,0.9458805) (0.6780653,0.9298486) (0.6994794,0.9138168) (0.7199274,0.8977849) (0.7394169,0.8817530) (0.7579588,0.8657211) (0.7755669,0.8496893) (0.7922577,0.8336574) (0.8080500,0.8176255) (0.8229650,0.8015936) (0.8370255,0.7855618) (0.8502561,0.7695299) (0.8626827,0.7534980) (0.8743324,0.7374662) (0.8852330,0.7214343) (0.8954133,0.7054024) (0.9049022,0.6893705) (0.9137293,0.6733387) (0.9219240,0.6573068) (0.9295160,0.6412749) (0.9365346,0.6252430) (0.9430089,0.6092112) (0.9489676,0.5931793) (0.9544389,0.5771474) (0.9594505,0.5611156) (0.9640294,0.5450837) (0.9682019,0.5290518) (0.9719935,0.5130199) (0.9754288,0.4969881) (0.9785319,0.4809562) (0.9813257,0.4649243) (0.9838323,0.4488924) (0.9860731,0.4328606) (0.9880682,0.4168287) (0.9898371,0.4007968) (0.9913984,0.3847649) (0.9927696,0.3687331) (0.9939675,0.3527012) (0.9950079,0.3366693) (0.9959057,0.3206375) (0.9966752,0.3046056) (0.9973295,0.2885737) (0.9978811,0.2725418) (0.9983417,0.2565100) (0.9987222,0.2404781) (0.9990326,0.2244462) (0.9992824,0.2084143) (0.9994801,0.1923825) (0.9996336,0.1763506) (0.9997502,0.1603187) (0.9998363,0.1442869) (0.9998980,0.1282550) (0.9999403,0.1122231) (0.9999678,0.0961912) (0.9999845,0.0801594) (0.9999936,0.0641275) (0.9999980,0.0480956) (0.9999996,0.0320637) (1.0000000,0.0160319) (1.0000000,0.0000000)};
\node[right,sea] at (1,.715) {$q_*=1$};
\node[right,och] at (1,.412) {$5$};
\node[right,air] at (1,.193) {$30$};
\node[right] at (1,0) {$\infty$};
\node at (.5,-.24) {$\tau=J/J_*$};
\end{tikzpicture}

\smallskip
Figure 4. The magnitude of the slope of the normalized spectral barrier.
\end{center}

In Figure 4 we use $Q$ as parameter from $Q_0(C)$ down to $q_*$ and take $u=\sqrt{2(C-\mu(Q))}$. The last ordinate drops from about $0.712$ at $q_*=1$ to $0.182$ at $q_*=30$. The convergence of the slopes still leaves open a relative question. At what distance from the critical current does the linear behavior give way to the power $5/4$?

\begin{thm}\label{slipwindow}
Let $q_*\to\infty$, $\delta=1-J/J_*\to0^+$ and $x=c_*^2\delta$. With $\nu_x=-\sqrt{8x/3}$ we have
\[
 \frac{\mathcal B_{\rm II}(C,J)}{d_*}\sim\mathcal F(\nu_x),\qquad
 \left.\frac{d\log\mathcal B_{\rm II}}{d\log\delta}\right|_C
       =\frac{1}{2e(\nu_x)}+o(1).
\]
The limiting logarithmic slope increases strictly from $1$ to $5/4$ as $x$ runs from zero to infinity.
\end{thm}

\begin{proof}
Since $J/J_*\to1$ and $J\sim q^3/8$, $q/q_*\to1$. Integrate $C_h'=\ell$ between $J$ and $J_*$. Throughout this interval $\ell\sim\ell(J_*)$, so $D\sim x=o(q^2)$ and $d_h\sim d_*$. Apply Theorem \ref{profile}. Replacing $D$ by $x$ in the equivalents is legitimate by continuity at positive arguments and the power laws at both ends.

At fixed $C$ the logarithmic derivative is $(J_*-J)\phi/B$. In the present range $Q\sim q$ and $u\sim c_*$. Also $P/z\sim T(w_0)/H(w_0)=\nu=o(q)$, whence
\[
 \frac{\phi}{z}=\frac{u-P/z}{n}\sim\frac{c_*}{n_*}=\ell(J_*).
\]
Thus the derivative is asymptotic to $Dz/B$, giving the formula. Its strict limiting behavior follows from Theorem \ref{mono}.
\end{proof}

For instance take the hole entry of Table 3, $x=0.262321$ to the precision shown. At $q_*=10,20,40,80$ the slopes computed at fixed $C$ are $1.12535$, $1.12719$, $1.12829$, $1.12888$, approaching $1.12952$. In the transition region the fractional current deficit has order $1/c_*^2$, hence order $\gamma_*=1/n_*$. Keeping $C$ fixed in the differentiation matters, since the current derivative at fixed drop has the opposite sign.

In the uniform gas a phase slip requires a mechanism for exchanging momentum. The energy comparison alone specifies neither that mechanism nor a rate. Freire, Arovas and Levine \cite{FAL} study nucleation past an obstacle, and Cherny, Caux and Brand \cite{CCB} discuss current decay and drag in the Lieb gas. The identification just proved concerns the limiting energy curve. At finite coupling our object is defined directly by the exact dispersion.

\section{Readings on one side}

Suppose the probe can only access one side of the barrier. With both readings on the same branch the scale derivatives in Theorem \ref{inverse} have the same sign. The coefficient from Section 7 gives a way around this difficulty near the sonic point.

\begin{thm}\label{localinverse}
Fix a compact rectangle in the positive $(j,1/\sqrt S)$ quadrant. On either branch $i$ there is a $D_*>0$ such that for every pair of physical drops $0<D_1<D_2<D_*$ the $2$ readings $b_i(D_1),b_i(D_2)$ determine the gas within the rectangle. The inverse is Lipschitz uniformly in the drops when the data are given as
\[
 a_1,\qquad \sigma_i\,\frac{a_2-a_1}{\sqrt{D_2}-\sqrt{D_1}},
 \qquad a_l=\frac{b_i(D_l)}{D_l},
\]
with $\sigma_{\rm I}=-1$ and $\sigma_{\rm II}=1$.
\end{thm}

\begin{proof}
Put $r=1/\sqrt S$, $t_l=\sqrt{D_l}$. By Theorem \ref{join} the function giving each $a_l$ is analytic across $t=0$ and has expansion
\[
 A(j,r,t)=d_h(j)+\sigma_i r d_h(j)\kappa_h(j)t+O(t^2).
\]
Write the divided difference as the average of $A_t$ on $[t_1,t_2]$. Thus the data map converges in $C^1$ on the rectangle, uniformly in $0<t_1<t_2\to0$, to
\[
 (j,r)\longmapsto (d_h(j),r d_h(j)\kappa_h(j)).
\]
For this map the distance between $2$ images is at least a positive constant times the distance between their arguments. Indeed the derivative of $d_h(j)$ has a positive minimum and the multiplier of $r$ in the second coordinate is positive with bounded derivative and positive minimum. Recover $j$ first and divide to recover $r$. The error map has Lipschitz constant going to zero, by integration of its derivative on segments in the rectangle. Subtraction gives the claimed lower bound for all small $t_2$.
\end{proof}

This argument allows drops arbitrarily close to one another. The cost is explicit in the divided difference, which can greatly amplify measurement errors. With exact limiting data even the tangent and the first coefficient on just one side determine $j$ and $S$ globally.

The restriction on the parameters in Theorem \ref{localinverse} is substantial. We show this by going farther into the gas than in the crossover calculation. The required limit has $D$ comparable with $q^2$.

Indeed, fix the ratio $r=Q/q>1$ on the hole branch. The current is fixed during the change from $q$ to $Q$, so the limiting Mach number is
\[
 \frac{u}{c}=\frac{n(q)c(q)}{n(rq)c(rq)}\longrightarrow r^{-3}.
\]
It is convenient to use the angle whose cosine is this limit.

\begin{lem}\label{bulk}
Use dimensionless units, write $j(q)=n(q)c(q)$ and set
\[
 F(x,j)=B_{\rm II}(x,j)/x .
\]
For $d>0$ define $r>1$ by $d=L(r)=r^2/4+r^{-4}/8-3/8$ and let $\cos\theta=r^{-3}$, $0<\theta<\pi/2$. Then
\[
 \lim_{q\to\infty}\frac{F(q^2d,j(q))}{q}
   =f(d)=\frac{r^3}{d}\left(\frac{\sin^3\theta}{6}
          -\frac{\cos\theta}{4}(\theta-\sin\theta\cos\theta)\right).
\]
The same conclusion holds if the scaled drop tends to $d$ through positive values.
\end{lem}

\begin{proof}
As in Theorem \ref{profile}, $Q/q\to r$ by bracketing, since $L$ increases strictly for $r>1$. Thus $u/q\to1/(2r^2)$. The semicircle estimates of \cite[Section 3]{GT} give uniformly for $0\leq v\leq1$
\[
 Z(Qv)=Q\sqrt{1-v^2}+O(\sqrt Q),\qquad
 W(Qv)=\tfrac12Q^2v\sqrt{1-v^2}+O(Q^{3/2}).
\]
It follows that $U(Qv)/Q\to v/2$ in the interior, and monotonicity gives $s/Q\to r^{-3}$. Integrating from the edge to this point yields
\[
 \frac{P}{q^2}\to-\frac{r^2}{2}(\theta-\sin\theta\cos\theta),
 \qquad \frac{E}{q^3}\to-\frac{r^3}{6}\sin^3\theta .
\]
Use $B=uP-E$ and divide by the drop.
\end{proof}

The profile just obtained is the same classical phase slip curve as in Theorem \ref{LAshape}, in different variables. Indeed $C/q^2\to d+3/8$ and $j/J_*(C)\to(1+8d/3)^{-3/2}$, so
\[
 f(d)=\frac{4(d+3/8)^{3/2}}{3d}\,
 \Lambda\big((1+8d/3)^{-3/2}\big).
\]
The leading power of $f$ near zero agrees with Corollary \ref{overlap} after changing the normalization. For the inverse problem it is the next coefficient that matters.

\begin{thm}\label{triple}
For every pair of physical drops $0<D_1<D_2$ there is a nonempty open set of pairs of hole readings having at least $3$ distinct solutions $(g,J)$ in the positive quadrant. The first normalized reading can be taken arbitrarily large.
\end{thm}

\begin{proof}
Fix $\lambda=D_2/D_1>1$ and prescribe a first ratio $a>1$. For $0<j<j_a$ there is exactly one $x=x(a,j)>0$ with $F(x,j)=a$, by strict convexity and the hole asymptotic of Section 5. Here $x=D_1/S$. We must follow the second ratio along this curve. Put
\[
 R_a(j)=\frac{F(\lambda x(a,j),j)}{a}.
\]
It is continuous, tends to $1$ as $j\uparrow j_a$ since $x\to0$, and for any fixed $j$, say $j=1$, tends to $\sqrt\lambda$ as $a\to\infty$ since $F(x,j)\sim4\sqrt x/3$.

Expand the formula in Lemma \ref{bulk} at $\theta=0$. One gets
\[
 d=\theta^4/24+\theta^6/108+O(\theta^8),\qquad
 d f(d)=\theta^5/30+\theta^7/126+O(\theta^9).
\]
Inverting the first series and dividing gives
\[
 f(d)=\tfrac45(24d)^{1/4}\left(1-\tfrac5{126}\sqrt{24d}+O(d)\right).
\]
These are convergent series in $d^{1/4}$ near zero, since $d/\theta^4$ is analytic and positive there. Hence $f$ increases near zero whereas
\[
 \frac{f(\lambda d)}{f(d)}
 =\lambda^{1/4}\left(1-\tfrac5{126}(\sqrt\lambda-1)\sqrt{24d}+O(d)\right)
\]
decreases. Choose $0<d_1<d_2$ so small that the $2$ quotients are strictly between $1$ and $\sqrt\lambda$ and the first is larger.

Now take $q_i=a/f(d_i)$ and $j_i=j(q_i)$. For all sufficiently large $a$ we have $1<j_2<j_1<j_a$, since $d_h(j_i)=O(\sqrt a)$. Bracketing $d_i$ by nearby numbers on which $f$ is increasing and applying Lemma \ref{bulk} shows that $x(a,j_i)/q_i^2\to d_i$. Consequently
\[
 R_a(j_i)\longrightarrow f(\lambda d_i)/f(d_i).
\]
For large $a$ we have $R_a(1)>R_a(j_1)>R_a(j_2)>1$. Any value strictly between $R_a(j_2)$ and $R_a(j_1)$ is attained on each of
\[
 (1,j_2),\qquad (j_2,j_1),\qquad (j_1,j_a).
\]
The strict inequalities persist under small changes of the data by continuity. The physical parameters are recovered from $S=D_1/x$ and $j$ as in Section 6.
\end{proof}

For example, set $\lambda=3$ and prescribe the ratios $36$ and $46.39$. At $q=47,54,69,83$ the computed second ratios on the first level curve are respectively
\[
 46.42555,\qquad 46.38648,\qquad 46.39811,\qquad 46.38694.
\]
Table 4 gives a solution in each intervening interval. This is a numerical illustration of multiplicity. The proof of Theorem \ref{triple} uses no numerical tests.

\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$q$ & $j$ & $D_1/S$ & $Q_1$ & $Q_2$\\
\midrule
$52.09350$ & $18754.14$ & $61.01228$ & $59.12838$ & $65.14376$\\
$60.94832$ & $29814.49$ & $43.09925$ & $66.70287$ & $71.43442$\\
$81.44093$ & $70328.56$ & $22.76167$ & $85.49073$ & $88.65710$\\
\bottomrule
\end{tabular}

\smallskip
Table 4. The $3$ gases giving the same pair of hole ratios.
\end{center}

We used quadrature orders $1280$ and $1536$. The changes in $q$ were below $2\cdot10^{-6}$. The second ratios at the $4$ test points differ from the target by much more than the change with quadrature order. A proof for these precise decimal data would require error bounds.

\subsection*{A test for uniqueness}

The preceding example suggests following the second reading while keeping the first one fixed. There is a simple differential test involving only one state at a time. Write $x$ for dimensionless drop and $j$ for dimensionless current. On either branch set
\[
 F(x,j)=B(x,j)/x,\qquad
 N(x,j)=\frac{B_j}{xB_x-B}=\frac{\ell(j)z-\phi}{xz-B}.
\]
The denominator is strictly negative on I and strictly positive on II. In these formulas $\ell(j)=c_h/n_h$, and $\phi_z$ below is taken along a fixed current as in Section 4.

\begin{prop}\label{criterion}
On a given branch the following are equivalent.
\begin{enumerate}
\item For every $0<D_1<D_2$ the $2$ readings determine $g,J$ globally.
\item For every $j>0$, $N(\cdot,j)$ is strictly increasing on I, respectively strictly decreasing on II.
\end{enumerate}
For sufficiency it is enough to impose the indicated monotonicity on any interval of currents containing all the candidate gases.
\end{prop}

\begin{proof}
Fix $a=F(x,j)>1$ and $\lambda=D_2/D_1>1$. The first equation determines $x=x(a,j)$ analytically on $j>j_a$ on I and on $0<j<j_a$ on II, by Section 6. With $m=xF_x/F$ we have $\partial_j\log F=mN$. Consequently along the first level curve
\[
 \frac{d\log x}{dj}=-N(x,j),\qquad
 \frac{d}{dj}\log F(\lambda x,j)=m(\lambda x,j)
           \big(N(\lambda x,j)-N(x,j)\big).
\]
Since $m$ is negative on I and positive on II, the stated signs give strict decrease of the second reading in both cases. This proves sufficiency even on a restricted interval.

Conversely, injectivity forces strict monotonicity of the second reading. At the endpoint $j_a$ its limit is $a$, whereas the interior values are smaller on I and larger on II. Thus the reading must decrease on each of the respective intervals. The formula gives the required weak signs for every $x$ and $\lambda$. They imply strict monotonicity since $N$ is analytic and nonconstant in $x$. Indeed by Theorem \ref{join},
\[
 N(x,j)\sim\frac{2d_h'(j)}{\sigma_i d_h(j)\kappa_h(j)\sqrt x}
\]
as $x\downarrow0$, with $\sigma_{\rm I}=-1$ and $\sigma_{\rm II}=1$.
\end{proof}

Differentiating $N$ gives
\[
 N_x=-\frac{z_x}{(xz-B)^2}\,\mathcal P,\qquad
 \mathcal P=\ell(j)B-x\phi+(xz-B)\phi_z .
\]
Thus $\mathcal P>0$ works on both branches. For holes this is immediate whenever $F\geq d_h^2$, since $\phi<\pi$, $\ell=\pi/d_h^2$ and $\phi_z>0$ by Section 3. For particles the same test can be written
\[
 (\phi_z-\ell)(B-xz)<x(\ell z-\phi).
\]
Near zero it follows from the convergent expansion in $\sqrt x$. At the other end, the integral formulas in Theorem \ref{parttail} give
\[
 N(x,j)=-\frac{\ell}{C_h}\left[1+\sqrt{\frac{2}{x}}
                 \left(\frac{3j}{2C_h}-\frac1\ell\right)+O_j(x^{-1})\right].
\]
Indeed $z=1+2j/u^3+O_j(u^{-4})$ and $\phi=2/u+O_j(u^{-2})$ as $u\to\infty$, by the same kernel expansion. The series is differentiable in $1/\sqrt x$ at zero, as is also seen below. The coefficient in parentheses is positive by Proposition \ref{constant}, since $j\ell=c_h^2$. Thus the particle test holds at both ends for each fixed current.

\subsection*{Small currents at arbitrary drops}

The local reconstruction of Theorem \ref{localinverse} is uniform on compact parameter sets but restricts the drops. We now obtain a result without any restriction on the drops. The difficulty is that at $j=0$ the particle sheet disappears and both the numerator and denominator of the test can vanish at the sonic point.

\begin{thm}\label{smallinverse}
There exists $j_0>0$ such that for every $0<j<j_0$ and all $x>0$,
\[
 N_{{\rm I},x}(x,j)>0,\qquad N_{{\rm II},x}(x,j)<0 .
\]
Consequently any $2$ distinct positive drops on a single branch determine the gas among all gases with $\hbar J/S<j_0$.
\end{thm}

\begin{proof}
Write $q=Q_h$, $j=n(q)c(q)$. At fixed $q$ we move $Q$ away from $q$ on either side. It suffices to show that the following positive quantities increase strictly with nonzero derivative in the direction of increasing drop,
\[
 R_{\rm I}=\frac{B-xz}{j B_j}=-\frac1{jN},\qquad
 R_{\rm II}=\frac{xz-B}{B_j}=\frac1N .
\]
The factor $j$ is convenient because the particle numerator vanishes with the current even at a fixed positive drop.

First suppose $Q$ and $q$ are small. The rescaled integral equations are analytic at $Q=0$ and give
\[
 n(Q)=Q/\pi+O(Q^2),\quad c(Q)=Q+O(Q^2),\quad
 \ell(j)=\pi-4q+O(q^2).
\]
If $u=j/n(Q)$ is small too, the equation for $s$ gives an analytic function of $Q,u$ near $(0,0)$, since $U(k;0)=k$. In particular
\[
 z=1+2Q/\pi+O((Q+u)^2),\qquad
 \phi=\pi-2u+O((Q+u)^2).
\]
For the latter expansion one can use the regular formula
\[
 \phi=\frac1n\int_{-Q}^Q\big(T(s-t)Z(t)+K(s-t)W(t)\big)\,dt,
 \qquad T(v)=\tfrac12-\pi^{-1}\arctan v .
\]
This follows from Section 5 and holds on both branches. The substitution $t=Qy$ removes the apparent singularity at $n=0$.

For a fixed positive ratio $Q/q$, the first terms of $x$ and $xz-B$ as $q\to0$ are
\[
 x=\tfrac12(Q-q^2/Q)^2+O(q^3),\qquad
 xz-B=\frac{(Q-q)^3(Q+3q)}{3\pi Q}+O(q^4).
\]
Indeed $u\sim q^2/Q$, $\mu(Q)\sim Q^2/2$ and $C_h\sim q^2$. For the second formula integrate $d(xz-B)=x\,dz$ along the fixed current from $q$ to $Q$. The leading term is $\pi^{-1}\int_q^Q (t-q^2/t)^2\,dt$. These expansions at a fixed ratio will identify Taylor coefficients after we justify analyticity at the extreme ratios.

\emph{Holes.} Put $V=Q$, $b=q/Q$. Then $u=b^2 V$ times an analytic factor equal to $1$ at $V=0$. All expressions in the preceding expansions are analytic near $V=0$, $0\leq b\leq1$. We get
\[
 B_j=V(1-b)^2(2+O(V)),\qquad
 xz-B=V^3(1-b)^3\left(\frac{1+3b}{3\pi}+O(V)\right).
\]
Here and below the factored remainders are analytic, uniformly up to the endpoints. Indeed the coefficients for $0<b<1$ extend by analyticity. For fixed $V>0$ the factors at $b=1$ follow from $x=O((Q-q)^2)$, $B_j=O(x)$ and $xz-B=O(x^{3/2})$ by Theorem \ref{join}. Taylor division then gives the simultaneous factors at the corner.

It follows that
\[
 R_{\rm II}=V^2\left(\frac{(1-b)(1+3b)}{6\pi}+O(V)\right).
\]
At fixed $q$ the derivative in $\log Q$ is $V\partial_V-b\partial_b$. Applied to this expression it gives $V^2((1+b)/(3\pi)+O(V))>0$ for all sufficiently small $V$.

Choose such a small $V_0>0$. At $Q=V_0$ and $q\downarrow0$ we have $F\to H(\mu(V_0))/\mu(V_0)>1$, since $H'=Z_0>1$. As $d_h^2\to1$ and $F$ increases with $Q$ on II, the test $F\geq d_h^2$ applies on the entire remainder $Q\geq V_0$ for small $q$.

\emph{Particles.} Put $a=Q/q$, $v=q/a$, so $q=av$, $Q=a^2v$. In these coordinates
\[
 u=v\,\frac{\pi j(q)/q^2}{\pi n(Q)/Q}
\]
is analytic at $a=0$ for bounded $v$. The implicit equation for $s$ is regular there, since $U(k;0)=k$. In addition to $B_j$ we need analyticity of $(B-xz)/j$ even when $a$ vanishes. By the proof of Theorem \ref{parttail},
\[
 \frac{B-xz}{j}=\frac{C_h}{j}-\frac{(s-u)^2}{2j}
 -\int_{-1}^1 T(s-Qy)\frac{Q}{j}(uZ(Qy)-W(Qy))\,dy
 -\frac{x(z-1)}j .
\]
The weight in the integral is analytic since $Qu/j=Q/n$ and $W(Qy)=O(Q)$ with $Q^2/j$ analytic. Replacing $T$ by $K$ gives $(s-u)/j$ with the same weight. Finally $z-1$ is divisible by $Q$, and $x$ by $v^2$ near $v=0$. This proves the required extension.

At $v=0$ the earlier coefficients and division at $a=1$ give
\[
 B_j=v(1-a)^2(2+O(v)),\qquad
 \frac{B-xz}{j}=v(1-a)^3\left(\frac{3+a}{3}+O(v)\right).
\]
Hence $R_{\rm I}$ is analytic for small $v$ and $0\leq a\leq1$, with $R_{\rm I}(a,0)=(1-a)(3+a)/6$. On the other edge, $a=0$ and $v>0$, the integral gives
\[
 B_j\to2\arctan v,\qquad (B-x)/j\to2\arctan v,\qquad
 x(z-1)/j\to v/(1+v^2).
\]
Here the limiting weight is constant, equal to $\pi$, and $s\to v$. Thus
\[
 R_{\rm I}(0,v)=1-\frac{v}{2(1+v^2)\arctan v}.
\]
Its derivative is positive for $v>0$, by the strict decrease of $\sin t/t$ with negative derivative for $0<t<\pi$, taking $t=2\arctan v$.

At fixed $q$ the required derivative is now $v\partial_v-a\partial_a$. Near $v=0$ we have $\partial_a R_{\rm I}<-1/4$ uniformly. Also $\partial_v R_{\rm I}(a,v)\geq\partial_v R_{\rm I}(0,v)-Ca\geq-Ca$ by analyticity. Thus the directional derivative is positive for small $v$ and $a>0$. On a compact subinterval of $0<v<\infty$ the edge formula gives the result by continuity as $q\to0$.

It remains to check $v\to\infty$. Use $b=1/v$ and $q$ as independent variables, so $Q=q^2 b$ and $bu$ is analytic near $(q,b)=(0,0)$ with value $1$ there. Write $s=u+j\tau$. In the equation for $\tau=(s-u)/j$ above, the kernel becomes
\[
 K(s-Qy)=\frac{b^2}{\pi\big(b^2+(bu+bj\tau-bQy)^2\big)} .
\]
The weight is still analytic. The right hand side vanishes to order $b^2$, so the implicit function theorem gives an analytic $\tau$ there. The function $T(s-Qy)$ likewise extends using $\pi^{-1}\arctan(1/(s-Qy))$ on the positive side. Since $z-1$ is divisible by $Qb^2$, the term $x(z-1)/j$ is analytic as well. The denominator $B_j$ tends to $\pi$. Consequently $R_{\rm I}$ extends analytically and on $q=0$ equals $1-b/\pi+O(b^2)$ by the edge formula. Its $b$ derivative is strictly negative near this corner. This covers the remaining range and completes the proof.
\end{proof}

Here $j_0$ is an existence constant. The proof does not give a practical value for it. Nevertheless it has consequences even when the current is entirely unknown.

\begin{cor}\label{finiteinverse}
Fix $0<D_1<D_2$. Any pair of hole readings has only finitely many solutions. For a compatible pair, every sufficiently small positive third drop distinguishes these solutions. Moreover if the first ratio is below $d_h(j_0)$ the solution is already unique.
\end{cor}

\begin{proof}
For a first ratio $a>1$ the second ratio is analytic on $(0,j_a)$, strictly above $a$ and tending to $a$ at $j_a$. A level set cannot accumulate in the interior or at $j_a$. At zero use Theorem \ref{smallinverse}. The finitely many solutions have distinct currents $j$, since the first ratio then fixes the scale. Their limiting third ratios $d_h(j)$ are therefore distinct. Finally $a<d_h(j_0)$ implies $j<j_a<j_0$.
\end{proof}

There is also a region in the data plane giving uniqueness on either branch, without any restriction on the current. The relevant comparison is between the ratios, even if the drops are very far apart.

\begin{prop}\label{diagonalinverse}
Fix $\lambda=D_2/D_1>1$ and a first ratio $a>1$. All second ratios sufficiently close to $a$ from below on I and from above on II are realized by exactly one gas on the given branch.
\end{prop}

\begin{proof}
As $j\to j_a$ on the first level curve, the implicit function theorem in $\sqrt x$ applies by Theorem \ref{join}. Thus the second ratio $b$ is analytic up to this end and
\[
 b-a=(1-\sqrt\lambda)(d_h(j)-a)+O((d_h(j)-a)^2).
\]
Since $d_h'(j_a)>0$, this gives existence and uniqueness near that end. Strict curvature excludes convergence to $a$ on any compact subinterval. We check the other end.

For holes, at $j\downarrow0$, the limiting first equation is $H(x)/x=a$. Its left side increases strictly from $1$ to infinity since $H'=Z_0$ increases strictly. At fixed $x>0$ convergence follows from the solution at zero current. Bracketing the unique root shows that the second ratio tends to a number strictly above $a$.

For particles let $q\to\infty$ and fix $d>0$. At $x=q^2d$ we have $Q/q\to r\in(0,1)$ with $L(r)=d$ as in Section 8. Define $v>1$ by $2v-1/v=r^{-3}$, and $w=\sqrt{v^2-1}$. The exterior semicircle calculation of \cite[Section 11]{GT} gives
\[
 Z(Qv)\to v/w,\quad U(Qv)/Q\to v-1/(2v),\quad
 P(Qv)/Q\to w,\quad E(Qv)/Q^2\to vw/2 .
\]
These limits are locally uniform in $v>1$. Since $u/Q\to r^{-3}/2$, bracketing gives $s/Q\to v$. Hence
\[
 \frac{B_{\rm I}(q^2d,j(q))}{q^2}\longrightarrow A(d)=\frac{r^2 w^3}{2v},
 \qquad A'(d)=v/w .
\]
The derivative follows by integrating the locally uniform limit of $z$ on compact intervals of $d>0$. Now $A(0^+)=0$ and $A'$ decreases strictly from infinity to $1$, so $A(d)/d$ does too. If $d_a$ is its unique inverse value at $a$, bracketing gives $x(a,j)/q^2\to d_a$ and $b\to A(\lambda d_a)/(\lambda d_a)<a$. This concludes the proof.
\end{proof}

\subsection*{Where does the hole test fail?}

For numerical work it is useful to compute a logarithmic derivative. In terms of the $2$ derivatives along the current curve in Section 3 we obtain
\[
 W(x,j)=\frac{d\log |N|}{d\log x}
 =xz_x\left(\frac{\ell-\phi_z}{\ell z-\phi}-\frac{x}{xz-B}\right).
\]
Here $z_x=\dot z/(c(1-t^2))$ and $\phi_z=\dot\phi/\dot z$, with $t=u/c$. A negative value is the desired sign on either branch. The letter $W$ here is local to this test.

On II a numerical search near $x=59$ finds a local maximum passing through zero at approximately
\[
 q=48.623,\qquad \gamma_h=0.001619,\qquad x=58.87 .
\]
For example, at $x=59$ the values are about $-0.000294$ at $q=48$ and $0.000167$ at $q=49$. We used orders $1120$ and $1400$, evaluating the resolvent columns directly. To locate the stationary value we differenced the displayed derivative at a step of $0.001$ in $\log x$. The location is a numerical observation. Neither the global nature of this maximum nor the absence of earlier changes of sign has been proved.

\begin{question}
On II, can more than $3$ distinct gases give the same pair of readings at prescribed distinct drops?
\end{question}

\section{The sign test on the particle branch}

The behavior of the particles at the opposite end of the current axis is quite different from that of the holes. The limiting dispersion alone does not detect this. In the classical particle model $B$ has the form $j^{2/3}\beta(x/j^{2/3})$, so that $-jN=2/3$ identically. Even very accurate relative estimates on the energy can miss the sign of the test.

We first give an analytic proof that $N_x>0$ on I outside a compact subset of the open quadrant. Theorems \ref{largeinverse} and \ref{largeQlocal} explain how the first correction to the classical dispersion gives the strict sign. Their asymptotic arguments are independent of the interval computations in Sections 10 and 11. The global result in Theorem \ref{fullparticle} requires effective bounds. Throughout the proof the branch is I. Write
\[
 L=j^{1/3},\qquad \delta=x/L^2,\qquad X=\sqrt{2x/3}=\nu/2,\qquad
 a=1/(4\pi).
\]
Here $a$ denotes a constant in the sound law. We resume the notation for the first reading after Table 5. We will use the $2$ equivalent tests
\[
 \partial_x R_{\rm I}>0,\qquad
 \partial_x(-jN)<0,\qquad R_{\rm I}=-1/(jN).
\]
To isolate the first correction we use the identity
\[
 -jN-\frac23=\frac{(L\partial_L-2)B}{3(B-xz)} ,
 \qquad L\partial_L\ \text{taken at fixed }\delta .
\]
Indeed this derivative is $3j\partial_j+2x\partial_x$ in the original coordinates.

We use $O_*,o_*$ for estimates preserved by any fixed number of logarithmic derivatives in the indicated positive variables. In a joint limit the estimates hold along all sequences satisfying the stated conditions. Write $c$ as a function of $n$ and set $A(n)=c(n)^2/n$. By Section 4 and \cite[Section 6]{AL},
\[
 0<A(n)<1,\quad c(n)=\sqrt n-a+o_*(1),\qquad
 \mu(n)=n-4a\sqrt n+o_*(\sqrt n)
 \quad(n\to\infty).
\]
Indeed $A$ increases to $1$, and $\mu_n=A$. At zero $A$ is analytic and vanishes, so $A(n)-1=O_*(n^{-1/2})$ on the whole half-line.
The sonic condition gives
\[
 \frac{\sqrt{n_h}}L=1+\frac a{3L}+o_*(L^{-1}),\quad
 U_h:=\frac{C_h}{L^2}=\frac32-\frac{4a}L+o_*(L^{-1}),\quad
 V_h:=\frac{c_h^2}{L^2}=1-\frac{4a}{3L}+o_*(L^{-1}).
\]

\begin{lem}\label{boundedturn}
As $L\to\infty$, uniformly in $C^1$ on compact intervals of $\nu\geq0$,
\[
 R_{\rm I}\ \longrightarrow\ 6\left(1-\frac1{2e(\nu)}\right).
\]
In particular $N_x>0$ for large $L$ on each bounded interval of positive drops, all the way down to zero.
\end{lem}

\begin{proof}
We check that the limit in Section 8 can be differentiated in the current. With $q=Q_h$, $t=Q-q\leq0$ bounded, one has
\[
 \frac{u-c}{t}\to-\frac32,\qquad \frac{x}{t^2}\to\frac32 .
\]
These limits hold with any fixed number of $t$ derivatives and applying $q\partial_q$ at fixed $t$ gives limits zero. Indeed $u_Q=-u/c$, $c_Q\to1/2$ and $x_Q=(c-u)(1+u/c)$. Integrate first the derivative of $u-c$ and then that of $x$ from $t=0$, scaling the integration variables by $t$. The differentiated assertions follow from the sound law above and $(2\sqrt n)'=\sqrt n/c$, which also gives $2\sqrt n\sim Q$. Thus $t$ as a function of $\nu$ converges smoothly to $-\nu/2$ with $q\partial_q t\to0$, by taking the signed square root before inversion.

Next use the edge formula of Section 8 with $h=s-Q$,
\[
 (u-c) f(Q,h)=\tfrac12(1+c')T_f(Q,h)-c\,\partial_Q T_f(Q,h).
\]
On compact intervals of $h$ both sides converge in $C^1$ in $(t,h)$, with the $q\partial_q$ derivatives tending to zero in the same norm. For clarity, the needed bounds $\partial_Q^i\partial_h^k f=O(Q^{-1-i})$ for $i\geq1$ and bounded $h$ follow by differentiating the characteristic integral of \cite[Lemma 5.1]{GT}, recalled below. Induct first on $i$ for pure $Q$ derivatives, using that the potential and its $m$-th derivative are $O(Q^{-2-m})$. Each $h$ derivative either differentiates the upper endpoint or adds a $Q$ derivative in that integral. The pure $h$ derivatives are bounded by Lemma \ref{inputs}.

Since $U_k>1/2$, the same convergence holds after solving for $h$, whose limit is $w_0$. Consequently
\[
 \frac{z}{d_h}\to H(w_0),\qquad
 j\partial_j\left(\frac{z}{d_h}\right)\to0
\]
in $C^1$ in $\nu$, using $d(Q)/d(q)\to1$, $j\partial_j\log d_h\to1/6$ and $j\partial_j\log q\to1/3$. Integrating $B/x=2\int_0^1 b z(b\nu)\,db$ now gives $jB_j/B\to1/6$ in the same norm, with the quotients extended at zero. Use $xz/B=1/(2e_q)$ and Theorem \ref{mono}. The limiting derivative of $R_{\rm I}$ is strictly positive even at $\nu=0$.
\end{proof}

\subsection*{The exterior dispersion}

Set $\rho=n/L^2$, $y=k/L$ and $P/L=y+g(\rho,y)$. Lemma \ref{basic} gives $W=P-nP_n$ and $W_n=-(c^2/n)P_{kk}$, hence
\[
 g_{\rho\rho}=\frac{A(L^2\rho)}{\rho}g_{yy},\qquad
 g(0,y)=0,\qquad g_\rho(0,y)=f_L(y)=-2L\arctan\frac1{Ly}.
\]
For the last equality use the integral formula for $P$ in Theorem \ref{parttail}. At fixed $k>0$, $P-k=-2n\arctan(1/k)+o(n)$ by shrinking the filled interval to zero.
On $y>2\sqrt\rho$ we claim
\[
 g=\sum_{m\ge0}F_m(\rho)f_L^{(2m)}(y),\qquad F_0=\rho,\qquad
 F_m=\int_0^\rho(\rho-t)A(L^2t)F_{m-1}(t)\frac{dt}t .
\]
In fact $0\le F_m\le H_m=\rho^{m+1}/(m!(m+1)!)$, the value for $A=1$.
Writing $f_L$ as the negative integral of $(y+it/L)^{-1}$ over $-1<t<1$ gives, for $f_\infty=-2/y$,
\[
 |f_L^{(p)}|\le\frac{2p!}{y^{p+1}},\qquad
 |(f_L-f_\infty)^{(p)}|\le
 \frac{(p+2)!}{L^2 y^{p+3}}
\]
by Taylor's formula and symmetry. Thus the series converges locally normally, also in a small complex neighborhood of each point, including $\rho=0$. Indeed one can bound $|A|$ by $1+\varepsilon$ along nearby complex segments and use $(1+\varepsilon)^m H_m(|\rho|)$, taking $\varepsilon$ small. The series solves the equation, whose coefficients and data are analytic at zero for fixed $L$. Uniqueness there and analytic continuation prove the claim.

Here are details on uniformity as $L\to\infty$. For $m\ge1$ we have, with logarithmic derivatives in $L,\rho$,
\[
 F_m-H_m=O_*\left(\frac{(m+1)^C H_m}{L\sqrt\rho}\right)
\]
where $C$ may depend on the derivative order. Expand the iterated integral by telescoping the product of $m$ factors $A$ against $1$. A single difference at level $i$ (counted from the inside) costs $O(1/(L\sqrt t))$ there. After integration its multiplier relative to $H_m/(L\sqrt\rho)$ is bounded by a constant times
\[
 \prod_{l=i}^m\frac{l(l+1)}{(l-1/2)(l+1/2)},
\]
of polynomial growth. Scale all integration variables by $\rho$ before differentiating. Only a fixed number of the other factors are differentiated, each bounded, and the number of terms is polynomial. The same majorants prove convergence of $L(F_m-H_m)$ with these derivatives by dominated convergence, using $L(A(L^2t)-1)\to-2a/\sqrt t$. Logarithmic derivatives in $y$ applied to the bounds for $f_L$ and $f_L-f_\infty$ likewise cost only powers of $p+1$. The same holds for logarithmic $L$ derivatives by homogeneity in $Ly$ after factoring out $L$.

Denote the model $A=1$, $f=f_\infty$ by a superscript $0$, taking $\mu^0=n$. Its solution is $P^0=\sqrt{k^2-4n}$, $E^0=kP^0/2$, by substitution. For $r=\sqrt\rho$, $v=k/(2\sqrt n)>1$, $w=\sqrt{v^2-1}$, the series estimates give on compact subsets in $(r,v)$
\[
 P=2\sqrt n\,w+p(v)+o_*(1).
\]
Indeed the limit of each term of $L(g-g^0)$ is a constant times $v^{-2m-1}$ by homogeneity, starting at $m=1$. Thus $p=O(v^{-3})$ at infinity. Equating the next terms in $P_{nn}=(c^2/n^2)P_{kk}$ gives
\[
 (w^3p')'=\frac{4a}{w^2},\qquad
 p(v)=4a\,\frac{v\lambda-1}{w},\qquad
 \lambda=\frac12\log\frac{v+1}{v-1}.
\]
The condition at infinity fixes both constants. We obtain
\[
 W=W^0+p+\tfrac12vp'+o_*(1),\qquad
 E=2nvw+\sqrt n\,(vp+4aw\lambda)+o_*(\sqrt n).
\]
To see this, integrate $W-k$ from infinity using $E-k^2/2\to-\mu$ by Theorem \ref{parttail}. The $m=0$ term cancels in $W=P-nP_n$, so $W-W^0=O_*(v^{-3})$ for large $v$, uniformly on compact $r$ intervals. Integration and differentiation commute by these bounds. The stated primitive has derivative $p+vp'/2$ in $k$ and limit $4a\sqrt n$ at infinity.

\medskip
\noindent\emph{Drops comparable with $L^2$.}
For $\delta$ in a compact subinterval of $(0,\infty)$ use $r,v,w$ henceforth for the leading values, determined by
\[
 \delta=r^2+\tfrac12 r^{-4}-\tfrac32,\qquad
 2v-1/v=r^{-3},\qquad 0<r<1<v,\qquad w=\sqrt{v^2-1}.
\]
The $2$ equations are regular there. We claim, with derivatives in $L,\delta$,
\[
 B=L^2\beta(\delta)-4aL\,\frac{v^2-r}{vw}+o_*(L),
 \qquad \beta(\delta)=\frac{2r^2w^3}{v},\qquad \beta'(\delta)=\frac vw .
\]
Indeed at density $n=L^2r^2$ the leading maximum of $uP-E$ is $L^2\beta$, attained at $k=2Lrv$ since $W^0/Z^0=Lr(2v-1/v)$. The maximum is nondegenerate in $y$, after division by $L^2$, so the $O_*(1/L)$ shift in $y$ does not contribute to first order. The correction at this density is
\[
 Lr\big((v-1/v)p-4aw\lambda\big)=-4aLr w/v.
\]
But the actual scaled drop at this density is $\delta+4a(1-r)/L+o_*(1/L)$. To keep the drop fixed, subtract another $4aL(1-r)\beta'(\delta)$, where $\beta'=Z^0=v/w$ by the model response formula or differentiation. This proves the claim, including the derivatives by implicit differentiation of the $2$ regular equations.

Direct substitution gives
\[
 \beta-\delta\beta'=\frac{3(v-1/r)}{2w}.
\]
The dilation identity therefore gives
\[
 -jN=\frac23+\frac{8a}{9L}\frac{1-r/v^2}{1-1/(rv)}+o_*(L^{-1}).
\]
Put $b=1/(rv)$. Then $b^3=2/v^2-1/v^4$ decreases with strictly negative derivative in $\delta$, and
\[
 \frac r{v^2}=H_1(b)=b^{7/2}\big(1+\sqrt{1-b^3}\big)^{-3/2}.
\]
Both factors are positive, increasing and strictly convex on $(0,1)$, so $H_1$ is strictly convex. Thus $(H_1(1)-H_1(b))/(1-b)$ has positive derivative in $b$, which proves $N_x>0$ in this range.

\medskip
\noindent\emph{Drops large compared with $L^2$.}
Now $\rho=n/L^2\to0$, since
\[
 \delta=\frac1{2\rho^2}+M-U_h,\qquad M=\frac{\mu(L^2\rho)}{L^2},
\]
and $\rho$ is bounded on the particle branch. The local density itself need not be large. For $Y=\rho y\ge1/2$ the same series bounds give, with logarithmic derivatives in $\rho,Y,L$,
\[
 g-g^0=O_*(\rho^4Y^{-3}/L),\qquad
 Z-Z^0=O_*(\rho^5Y^{-4}/L),\qquad
 (W-W^0)/L=O_*(\rho^4Y^{-3}/L).
\]
In fact the $m=0$ error in $g$ is $O_*(\rho^4Y^{-3}/L^2)$ and the sum from $m=1$ is $O_*(\rho^{9/2}Y^{-3}/L)$ since the geometric ratio is $4\rho^3/Y^2$. Integrating the last estimate in $y$ gives
\[
 (E-E^0)/L^2=-(M-\rho)+O_*(\rho^3Y^{-2}/L).
\]
The turn solves $\rho W/L-Z=0$, whose model left side is $Y-1+O_*(\rho^3)$ near $1$. Thus its $Y$ differs from the model root by $O_*(\rho^5/L)$, also with derivatives. Comparing the $2$ models at their respective turns at the \emph{same density}, we get
\[
 z-z^0=O_*(\rho^5/L),\quad
 \Phi-\Phi^0=O_*(\rho^3/L),\quad
 (B-B^0)/L^2=M-\rho+O_*(\rho^3/L),
\]
where $\Phi=j\phi/L^2=-g_\rho$, with $g_\rho$ taken at fixed $y$. The root displacement costs at most $O_*(\rho^3/L)$ even in $B/L^2$, where the $2$ terms are of order $\rho^{-2}$. Also $z=1+O_*(\rho^3)$ and $\Phi/z=2\rho+O_*(\rho^3)$ by the first series term.

By homogeneity $B^0/L^2-\delta^0z^0=\tfrac32(z^0-\Phi^0)$ with $\delta^0=1/(2\rho^2)+\rho-3/2$. Subtract this identity from the exact expression, using $M-\rho=O_*(\sqrt\rho/L)$ globally and $jB_j/L^2=V_hz-\Phi$. The terms containing $M-\rho$ combine into $(M-\rho)(1-z)$, and we find
\[
 R_{\rm I}-\frac32=
 \frac{U_h-3V_h/2+O_*(\rho^3/L)}{V_h-\Phi/z}.
\]
As $U_h-3V_h/2=(-2a+o(1))/L$, we obtain $\partial_\rho R_{\rm I}=(-4a+o(1))/L$ in the joint limit. Increasing $x$ decreases $\rho$, giving $N_x>0$ here too.

\subsection*{Matching the edge to the exterior}

It remains to consider $1\ll X\ll L$. Neither the compact edge expansion nor the series on $v>1$ has supplied a remainder estimate for this whole interval. We will compare the primitives at a slightly displaced rapidity. The displacement contains a logarithm. It disappears from the first correction to the value of the maximum.

Use $R=2\sqrt{n(Q)}$, $h=k-Q>0$ and the functions
\[
 d_0=\sqrt{\pi R/2},\qquad
 T_0(R,h)=\frac{\sqrt{h(2R+h)}}{d_0},\qquad
 I_0(R,h)=\int_0^h T_0(R,y)\,dy .
\]
Thus $d_0T_0$ is the classical momentum at $k=R+h$. In this comparison $d=d(Q)$ denotes the edge value of $Z$ as in Section 8. We have
\[
 R'=\frac{R}{2c}=1+O_*(R^{-1}),\qquad
 d=d_0(1+O_*(R^{-1})),\qquad
 \mathcal V=(d'/d)^2-(d'/d)'=\frac{3}{4R^2}+O_*(R^{-3}).
\]
Here primes are $Q$ derivatives. These estimates follow from $d^2=\pi n/c$ and the differentiated sound law. In particular it is useful to express the leading potential in terms of $R$.

\begin{lem}\label{match}
For $h\to\infty$ and $h/R\to0$, put $\Delta=h+S(h)$ where $S(h)=-2a(1+\log(8\pi h))$. With logarithmic derivatives in $(R,h)$ one has
\[
 \begin{aligned}
 T_f(Q,h)&=T_0(R,\Delta)+o_*(h^{-1/2}),\\
 I_f(Q,h)&=I_0(R,\Delta)+4aT_0(R,\Delta)+o_*(\sqrt h).
 \end{aligned}
\]
In particular the same displacement works for both primitives.
\end{lem}

\begin{proof}
First consider the edge profile alone. Write $H_0(h)=1/\sqrt{\pi h}$ and let $T_e,I_e$ be its successive primitives from zero, so $T_e=2hH_0$. We claim that
\[
 T-T_e=S H_0+o_*(H_0),\qquad I-I_e=(S+4a)T_e+o_*(T_e).
\]
Indeed by \cite[Section 6]{GT}, with $b=t/(2\pi)$,
\[
 \begin{split}
 \mathcal B(t)&=\log\Gamma(b)-(b-1/2)\log b+b-\tfrac12\log(2\pi),\\
 H(h)&=\frac1\pi\int_0^\infty e^{-ht+\mathcal B(t)}\frac{\sin t}{t}\,dt,
 \qquad \widehat H(t)=e^{-\mathcal B(t)}/t ,
 \end{split}
\]
where the hat denotes the one-sided Laplace transform. At zero,
\[
 \mathcal B(t)=-\tfrac12\log t+2at(1-\gamma_{\rm E}+\log(2\pi)-\log t)+O(t^2)
\]
with Euler's constant $\gamma_{\rm E}$. Substitution gives
\[
 H=H_0\left(1+\frac{a(\log(8\pi h)-1)}h+
               O_*\left(\frac{1+\log^2 h}{h^2}\right)\right).
\]
For example, integrate $t^{1/2}\log t$ using $\Gamma'(3/2)/\Gamma(3/2)=2-\gamma_{\rm E}-2\log 2$. The error follows by putting $t=y/h$ after each differentiation of the exponential. The part $t\geq1$ is exponentially small. Thus $H-H_0$ is integrable and its integral is zero since $\widehat H(t)-t^{-1/2}\to0$ at zero. Integrate the difference from infinity for $T$, then from zero for $I$, using $S'=-2a/h$. This proves the claim, including the absence of an additive constant in the first primitive.

We next show how to transport these estimates to finite $Q$. By \cite[Lemma 5.1]{GT},
\[
 f_Q(Q,h)=-\frac12\int_0^h
 \mathcal V\left(Q+\frac{h-y}2\right) f\left(Q+\frac{h-y}2,y\right)\,dy.
\]
Integrate in $Q$ up to infinity, where the boundary value is $H(h)$. With convolution in the second variable from $0$ to $h$, this gives
\[
 f=H+\mathcal K*H,\qquad
 \mathcal K(Q,h)=\frac12\int_{Q+h/2}^\infty\mathcal V(t)\,dt+
 \frac12\int_0^h\int_{Q+(h-y)/2}^\infty\mathcal V(t)\mathcal K(t,y)\,dt\,dy .
\]
Indeed substitution and interchange of the $2$ displacement integrals give exactly the integrated equation. Use a subscript $0$ for the equation with $Q$ replaced by $R$ and potential $3/(4R^2)$. We have
\[
 \partial_h T_0=H_0+\mathcal K_0*H_0 .
\]
To check this, $f_0=\partial_h T_0$ satisfies $(\partial_R^2-2\partial_R\partial_h)f_0=3f_0/(4R^2)$, with $\partial_R f_0(R,0^+)=0$ and limit $H_0$ as $R\to\infty$. Integrate first along the characteristic and then to infinity as above. Both integrated equations for $f$ are unique on $0<h\leq\eta R$, $R$ large and $\eta>0$ small. The integral operator has norm $O(\eta)$ in the supremum norm weighted by $\sqrt h$, by integrating $y^{-1/2}$ in $y$. Both functions have finite weighted norm by the estimates of \cite[Section 5]{GT} and the explicit formula.

We record the bounds for the kernels on this same region,
\[
 \mathcal K(Q,h)=O_*(R^{-1}),\qquad
 \mathcal K(Q,h)-\mathcal K_0(R,h)=O_*(R^{-2}).
\]
Here are details concerning derivatives. Fix an order $m$ and use the supremum of $R^p$ times the absolute values of all logarithmic derivatives through order $m$, for $p=1,2$. In the double integral put $y=hb$ and change the inner variable to
\[
 R(t)=\chi(R,h(1-b)/2)\,\tau,\qquad
 \chi(R,v)=R(Q+v),\qquad \tau\geq1 .
\]
The lower endpoint satisfies $\chi(R,v)=R+v+O_*(v/R)$ by integrating $R'-1$ on $[Q,Q+v]$ and differentiating the rescaled integral. In the new variable $T=R(t)$ the density is
\[
 \mathcal V(t)\,dt=\left(\frac{3}{4T^2}+O_*(T^{-3})\right)dT .
\]
The integral operator on kernels thus has norm at most $C_m h/R$ pointwise after weighting and taking derivatives of the output, with the input norm factored out. Indeed differentiating the arguments introduces bounded logarithmic derivatives, and the remaining majorant in $\tau$ is a constant times $\tau^{-2-p}$. Taking $\eta$ small gives convergence by iteration for $p=1$. The initial terms of the $2$ kernel equations differ by $O_*(R^{-2})$. Acting on $\mathcal K_0$, the difference of the integral operators is $O_*(h/R^3)$, by the density estimate and the relative $O_*(1/R)$ change of argument. Here one may use the preceding bound for $\mathcal K_0$ with one extra derivative. Subtract the equations and use the norm for $p=2$. This proves both estimates.

Convolution commutes with taking primitives from zero. For $T_f-T_0$ the difference of kernels contributes $O_*(h^{3/2}/R^2)$, and for $I_f-I_0$ it contributes $O_*(h^{5/2}/R^2)$. In the remaining terms replace $S(y)$ under the convolution with $\mathcal K_0$ by $S(h)$. The errors are respectively $O_*(\sqrt h/R)$ and $O_*(h^{3/2}/R)$, since $S(hb)-S(h)=-2a\log b$ and $b^{-1/2}|\log b|$ is integrable. The same change of variables handles the little $o$ remainders by dominated convergence. On $0<y\leq1$ they and their logarithmic derivatives are bounded by a constant times $(1+|\log y|)H_0(y)$ and $(1+|\log y|)T_e(y)$ respectively. We obtain
\[
 \begin{aligned}
 T_f-T_0&=S(h)\partial_h T_0+o_*(h^{-1/2}),\\
 I_f-I_0&=(S(h)+4a)T_0+o_*(\sqrt h).
 \end{aligned}
\]
Taylor expansion at $h$ proves the assertion. For example, the quadratic error for $T_0$ is $O_*(h^{-3/2}\log^2 h)$.
\end{proof}

The change of rapidity in the lemma accounts for the distortion of the edge. There is also a change of density because the physical control variable is the drop.

\begin{lem}\label{overlaptest}
In the joint limit $X\to\infty$, $X/L\to0$, with logarithmic derivatives in $(L,X)$,
\[
 B=L^2\beta(\delta)-6a\sqrt{LX}+o_*(\sqrt{LX}),\qquad
 -jN=\frac23+\frac{4a}{X}+o_*(1/X).
\]
In particular $N_x>0$ in this limit.
\end{lem}

\begin{proof}
First work at fixed local density. Put $r=\sqrt n/L$ and restrict $(1-r)L/X$ to a small fixed neighborhood of $1/2$. For $h\asymp X$, write $P_0=d_0 T_0(R,\Delta)$. The function to be maximized is
\[
 uP-E=d\left((u-c)T_f-\tfrac12(1+c') I_f+c\,\partial_Q I_f\right).
\]
Insert Lemma \ref{match}. Since $c=R/2-a+o_*(1)$, $c'=1/2+O_*(1/R)$ and $c\,\partial_Q=(R/2)\partial_R$ at fixed $h$, this gives
\[
 uP-E=\left(u-\frac{R+\Delta}{2}\right)P_0-2a P_0+o_*(\sqrt{LX}).
\]
Indeed the classical expression follows by substituting $T_0,I_0$ and differentiating in $\Delta$, with zero constant at $\Delta=0$. The $2$ corrections are $aP_0$ from the sound speed and $-3aP_0$ from the second primitive. The derivative of the added term $4aT_0$ costs only $O_*(X/R)$ relative to $P_0$, since $R\partial_R T_0/T_0=O_*(\Delta/R)$. Replacing $d$ by $d_0$ also costs $O_*(X/R)$ in these units. All bounds hold with logarithmic derivatives in $L,X,(1-r)L/X,h/X$.

To pass to fixed drop put $\delta_0(r)=r^2+r^{-4}/2-3/2$. Denote by $r_0$ the solution of $\delta_0(r_0)=\delta$ below $1$. Thus $1-r_0\sim X/(2L)$. At density $L^2r^2$ the actual drop satisfies
\[
 x(r,L)=L^2\delta_0(r)+4aL(1-r)+o_*(X).
\]
For uniformity near $1$, the drop at $r=1$ is $O_*(1)$ by stationarity at $\sqrt{n_h}/L=1+O_*(1/L)$ and the bound $O_*(L^2)$ for the second derivative. Integrate the difference of the first derivatives from $1$ to $r$, using $\mu_n=c^2/n$. This gives the formula including derivatives, since one can scale the interval of integration to $[0,1]$.

Write $b=(1-r)L/X$, $y=\Delta/X$. The leading equation for the drop divided by $X^2$ tends smoothly to $6b^2=3/2$. The leading objective divided by $\sqrt L X^{3/2}$ tends to $(6b-y)\sqrt y$. In fact the $2$ leading expressions are smooth in $X/L$ down to zero in these coordinates. Their limiting root $b=1/2$ and maximum $y=1$ are nondegenerate. The exact particle turn is in these neighborhoods by Theorem \ref{profile}, and the change $h\mapsto\Delta$ is invertible there. Both perturbations have size $O_*(1/X)$ in the rescaled equations. The implicit function theorem, or differentiation of the $2$ equations with the indicated nonzero derivatives, thus gives shifts of order $O_*(1/X)$ in $b,y$. In particular the shift of $y$ at fixed $b$ contributes only $O_*(1/X^2)$ to the normalized maximum.

The correction at fixed density is therefore $-2aP_0\sim-4a\sqrt{LX}$. Since the derivative of the classical maximum with respect to the drop is $\beta'(\delta)$, the correction for keeping the drop fixed is
\[
 -4aL(1-r_0)\beta'(\delta)\sim-2a\sqrt{LX},
 \qquad \beta'(\delta)\sim\sqrt{L/X}.
\]
Taylor expansion in $b$ justifies this multiplication, with quadratic error again $O_*(1/X^2)$ in the normalized maximum. This gives the asserted formula for $B$.

Finally $B-xz\sim\sqrt L X^{3/2}/2$ with differentiated remainders by the same expansion. The derivative at fixed $\delta$ is $L\partial_L+X\partial_X$ in $(L,X)$. It gives degree $2$ on the classical term and degree $1$ on $\sqrt{LX}$. The dilation identity gives the second formula and its strict derivative sign.
\end{proof}

We can now assemble the different ranges of the proof.

\begin{thm}\label{largeinverse}
On I we have $N_x>0$ outside a compact subset of the open quadrant in $(x,j)$. In particular there exists $j_1<\infty$ such that at any $2$ distinct positive drops, the particle readings determine the gas among all gases with $\hbar J/S>j_1$.
\end{thm}

\begin{proof}
Suppose there were points with $N_x\leq0$ and $j\to\infty$. Pass to a subsequence on which $\delta$ has a limit in $[0,\infty]$. A positive limit, finite or infinite, is excluded by the exterior estimates. For limit zero pass again to a subsequence with $X$ bounded or tending to infinity. These alternatives are excluded by Lemmas \ref{boundedturn} and \ref{overlaptest}. This proves the existence of $j_1$. Proposition \ref{criterion} gives the assertion on recovery.

At the other end use Theorem \ref{smallinverse}. On the remaining closed current interval $[j_0,j_1]$ the strict signs at zero and at infinity following Proposition \ref{criterion} are uniform. At zero this follows by analyticity in $\sqrt x$. At infinity take $b=1/u$, $n=jb$ and $s=u+j\tau$ as in the proof of Theorem \ref{smallinverse}. The same analytic implicit equation gives $\tau$ at $b=0$, locally uniformly in $j>0$. Also $x^{-1/2}=\sqrt2\,b(1+2b^2(\mu-C_h))^{-1/2}$ is an analytic coordinate there. Thus $N$ extends analytically in $x^{-1/2}$, since $B-xz\to C_h>0$. Compactness gives the result.
\end{proof}

To check the cancellation numerically, let $q=Q_h$, and form the following $3$ quotients. The first $2$ use $X=\sqrt L$, whereas the last one uses $\delta=\delta_0(0.7)$ with $v$ determined by $2v-1/v=(0.7)^{-3}$. They are
\[
 \frac{L^2\beta(\delta)-B}{6a\sqrt{LX}},\qquad
 \frac{X(-jN-2/3)}{4a},\qquad
 \frac{9L(-jN-2/3)}{8a}\,\frac{1-1/(0.7v)}{1-0.7/v^2}.
\]
All $3$ tend to $1$. Table 5 illustrates the different rates of convergence.
\begin{center}
\begin{tabular}{rccc}
\toprule
$q$ & Energy in the overlap & Test in the overlap & Test at fixed $\delta$\\
\midrule
$10$ & $0.733127$ & $0.915587$ & $1.052751$\\
$20$ & $0.796561$ & $0.925220$ & $1.027254$\\
$40$ & $0.848114$ & $0.939170$ & $1.013892$\\
$80$ & $0.888367$ & $0.952923$ & $1.007023$\\
\bottomrule
\end{tabular}

\smallskip
Table 5. Direct evaluation of the first corrections by the integral equations.
\end{center}
For each row we solved for the actual local interval and turning rapidity, with no asymptotic substitutions in $B$ or $N$. The entries changed by less than $5\cdot10^{-9}$ between orders $18q$ and $22q$. This checks the coefficients at finite $q$. The uniform sign comes from the differentiated estimates.

\subsection*{A local test for uniqueness}

The original sign test requires the sonic state in addition to the local state. Here is a stronger test involving only $Q,s$ with $0<Q<s$. In the following formulas derivatives in $x$ are at fixed $j$. Set
\[
 T=\frac Bz,\qquad V=\frac{j\phi}z,\qquad G=j\phi_z,\qquad
 K_1=\frac{G-V}{T},\qquad M_1=G_x .
\]
Since $x=C-C_h(j)$ these derivatives can also be taken in $C$. In particular no sonic state enters $K_1,M_1$.

\begin{prop}\label{localtest}
If $K_1>M_1$ at every particle state on a fixed current, then $N_x>0$ at every particle drop on that current. In fact $K_1=j(\partial_j\log B)_z$, and the hypothesis says precisely that $K_1$ has negative $x$ derivative along the current.
\end{prop}

\begin{proof}
Put $D=T-x$, $Y=c_h^2-V$. Direct differentiation gives
\[
 D_x=-Tz_x/z>0,\qquad Y_x=K_1 D_x,\qquad
 -jN=Y/D,\qquad (K_1)_x=(M_1-K_1)/T .
\]
Both $Y$ and $D$ vanish at zero. If $K_1$ decreases with negative derivative, $Y/D$ is the average of $K_1$ with weight $D_x$ from zero to $x$ and exceeds its endpoint value. Thus $(Y/D)_x<0$. These integrals can be taken from a positive lower endpoint and then passed to the limit. Finally $z_j=\ell z_x-\phi_x$, so at fixed $z$ we have $x_j=\phi_z-\ell$. Hence $j(\partial_j\log B)_z=j(z\phi_z-\phi)/B=K_1$.
\end{proof}

For the numerical test use $t=u/c$, $p_\pm$ as in Section 3, and put
\[
 A=p_++p_--2p_+p_-,\qquad \Delta=p_+-p_-,\qquad
 f=\frac{\Delta+tA}{A+t\Delta}.
\]
Then $G=ucf$ by the formulas for $\dot\phi,\dot z$, so that
\[
 K_1=\frac{u(P+z(cf-u))}{B},\qquad
 M_1=\frac{u((c'-1)f+c\dot f)}{c(1-t^2)} .
\]
Here the dot follows $Q$ at fixed $j$. For instance,
\[
 \dot R_\pm=2rR_\mp+(\dot s\mp1)\partial_s R_\pm,\qquad r=R(Q,-Q),
\]
by differentiation of the resolvent equation, or by moving the $2$ ends of the interval separately and using translation invariance.

We evaluated the rescaled difference
\[
 \frac{(s^2-Q^2)(K_1-M_1)}{Qs/(1+s)+h^4/(1+h^2)^2},\qquad h=s-Q,
\]
on a geometric mesh of $121$ values of $Q$ from $0.005$ to $50$ and $151$ values of $h/(1+Q)$ from $0.001$ to $30$, including the endpoints. The positive factor reduces the variation of the quantity sampled. At orders $2\lceil b\max(64,9Q)\rceil$ with $b=1,1.5$ the minimum was $0.27415204$ to the digits shown, at $Q=50$ and $h/(1+Q)\simeq0.261605$. The largest relative change was below $1.1\cdot10^{-8}$. This is evidence for the stronger inequality. We next give a separate verification over a continuous range, including the limits left out of the mesh.

\subsection*{A finite interval with unrestricted exterior rapidity}

We now give a computer assisted proof over a continuous range. There are $2$ difficulties in passing from the sample to an inequality. At $Q=0$ both resolvent columns become equal, and at infinity the $2$ quantities in the test have the same limit. We first remove the vanishing factors analytically.

Set $h=s-Q>0$. In the following calculation write
\[
 b=W(Q)=cd,\quad w=W(s)=uz,\quad R=R_+(s),\quad S=R_-(s),
 \quad r=R(Q,-Q).
\]
Here $S$ denotes the second column only. Define the polynomials
\[
 \begin{aligned}
 C_0&=bz,\qquad U_0=dw,\qquad Z_0=z^2+(U_0-C_0)R-(U_0+C_0)S,\\
 V&=C_0(R+S)-4b^2RS+U_0(R-S),\\
 T&=C_0 z(R-S)+U_0\big(z(R+S)-4bRS\big).
 \end{aligned}
\]
In particular $Z_0=z^2 U_k>0$ and $V>0$ by the formula for $\dot z$. In this notation $G=u b T/(dzV)$. Use the derivation $\mathcal D=bZ_0\,d/dQ$ at fixed current. To avoid any division, compute it on generators by
\[
 \begin{aligned}
 \mathcal D R_\pm&=2brZ_0 R_\mp\mp(C_0\pm U_0)(z-2b R_\mp)\partial_s R_\pm,\\
 \mathcal D b&=(d-2br)bZ_0,\qquad \mathcal D z=dzV,\\
 \mathcal D U_0&=U_0(2rbZ_0+dV-dZ_0),\qquad \mathcal D C_0=z\mathcal D b+b\mathcal D z .
 \end{aligned}
\]
These are the preceding formulas for the column derivatives and Lemma \ref{basic}. Put
\[
 \begin{aligned}
 Y={}&(U_0^2-C_0^2)\big(d(P-w)V+bT\big)VZ_0\\
     &-bd(wP-zE)\big((4brZ_0+dV)TV-V\mathcal D T+T\mathcal D V\big),\\
 F_*(Q,h)={}&\frac{(1+h)^5}{Q^2h^2}Y .
 \end{aligned}
\]
The computation will concern $F_*$ and one divided difference of it.

\begin{lem}\label{normalize}
We have the factorization
\[
 Y=(K_1-M_1)(u^2-c^2)B d^3 z^2 V^2 Z_0/u .
\]
The function $F_*$ extends analytically through $Q=0$, $h=0$ and $h=\infty$ in the coordinate $1/h$. On $Q=0$ it equals
\[
 F_*(0,h)=\frac{8h^3(1+h)^5}{\pi^2(1+h^2)^4}
\]
with the limiting values at the $2$ ends.
\end{lem}

\begin{proof}
Put $g=G/u=bT/(dzV)$. Then $K_1=u(P+z(g-u))/B$ and $M_1=u(g-c\dot g)/(u^2-c^2)$. Clearing denominators gives $Y$. At $h=0$ we have $u=c$, $g=c$, $P=0$ and $B$ has a double zero. Thus $Y$ is divisible by $h^2$. At $Q=0$ we have $R=S$, $b=0$, $V=0$ and $\mathcal D V=0$ by the column formulas. This gives divisibility by $Q^2$, also at the corner by analytic division in the $2$ variables.

For $Q\to0$ at fixed $h>0$ we have $b\sim Q$, $z,d\to1$, $u\to h$, $B\to h^2/2$. The column difference is $-2QK'(h)+O(Q^2)$ by its integral equation, so
\[
 V/Q\to 2(K(h)-hK'(h)),\qquad g\to g_0(h)=\frac{h(1+h^2)}{1+3h^2}.
\]
The last convergence is analytic across $Q=0$, and $c\dot h\to-h$ by the velocity equation. Thus $K_1\to2g_0/h$ and $M_1\to(g_0+hg_0')/h$. Substitution gives the stated trace.

For $Q>0$ fixed and $s\to\infty$ use the convergent expansions of the integrals in Theorem \ref{parttail}. We have $u=s+O(1/s)$, $P=s+O(1/s)$ and $B=s^2/2+O(1)$. Moreover $R,S$ have equal leading term $d/(\pi s^2)$, with the next terms opposite by reflection. Thus $V=O(s^{-2})$. From
\[
 z=1+2n/s^2+O(s^{-4}),\qquad \phi=2/s+O(s^{-3})
\]
and $\dot s=-s/c+O(1/s)$ we get $G=j\dot\phi/\dot z=s^2/3+O(1)$. Consequently $K_1=2/3+O(s^{-2})$ and $M_1=\dot G/\dot C=2/3+O(s^{-2})$. The factorization gives $Y=O(s^{-3})$. All these cancellations in the Laurent coefficients of the polynomial $Y$ continue analytically in $Q$, giving the extension also at $Q=0$, $1/h=0$.
\end{proof}

We give the verification details so the strict inequality can be reproduced without rounding any of the thermodynamic functions to a prescribed number of decimal places.

\begin{thm}\label{certificate}
For every $0<Q\leq16$ and $s>Q$ we have $K_1>M_1$. Consequently any $2$ particle readings at distinct positive drops determine the gas among all gases with
\[
 0<j\leq n(16)c(16),\qquad 599.0976<n(16)c(16)<599.0977 ,
\]
where $n(16),c(16)$ are the density and sound speed at $Q=16$.
\end{thm}

\begin{proof}
Use the following closed intervals with disjoint interiors. For $Q$ take $[0,1/8]$ and $[2^i,2^{i+1}]$ for $-3\leq i\leq3$. For $h$ take $[0,1/4]$ and $[2^i,2^{i+1}]$ for $-2\leq i\leq6$, then the interval $[0,1]$ in $t=128/h$. There are $88$ rectangles. On the first rectangle at the origin we verify positivity of
\[
 \frac{F_*(Q,h)-F_*(0,h)}{Q}.
\]
On all other rectangles we verify positivity of $F_*$ itself. The trace in Lemma \ref{normalize} shows that this suffices.

\medskip
\noindent\emph{Bounds for interpolation.}
In either variable separately use the Bernstein ellipse of parameter $4$ after scaling to $[-1,1]$, keeping the other variable real in its interval. The inputs are
\[
 d,b,r,\quad z,w,P,E,R,S,\partial_s R,\partial_s S.
\]
For $t=128/h$ replace the last $8$ inputs by
\[
 z,\ tw,\ tP,\ t^2E,\ R/t^2,\ S/t^2,\ (\partial_s R)/t^3,\ (\partial_s S)/t^3.
\]
We will use bounds $10^{10}$ for these analytic inputs and $10^{116}$ for the scalar being tested. We detail the generous bounds since cancellations near a corner can amplify errors.

The ellipse lies in the disk about the midpoint of radius $17/8$ times the half-length. For a dyadic interval its points have argument of absolute value below $\pi/3$. For $Q$ in these disks $|Q|<21$. After scaling to $[-1,1]$, the norm of the inverse integral operator $(1-\mathcal K)^{-1}$ on $L^2$ is below $100$. Indeed the kernel $QK(Q(x-y))$ is the compression of the multiplier $\exp(-|\xi|/Q)$. By Cauchy-Schwarz in Fourier space its norm is at most that of the compression for positive length $1/\mathop{\rm Re}(1/Q)\leq42$, whose row sums are at most $2\arctan(42)/\pi$. This is the estimate of \cite[Section 2]{AL}. In the first $Q$ disk $|Q|\leq25/128$ and the kernel has absolute row sums below $1/2$ directly.

For the finite $h$ panels the arguments of the kernels are sums of the form $h+Qy$, $0\leq y\leq2$, or real multiples of $Q$ with multiplier at most $2$ in absolute value. They are in the indicated sectors up to reflection, or have imaginary part at most $25/64$ for a first disk. Thus $|K|\leq1$, $|K'|\leq4$ by $|1+v^2|\geq(1+|v|^2)\cos(\arg v)$ in the positive sector and the strip estimate elsewhere. The same holds along the segment from $0$ to $h$ for computing the primitives. For the last panel one may use the circle $|t|=2$ and its interior. Here $|h|\geq64$, so $|h+Qy|>21$ and the exterior expansions converge. Use the integral formulas of Theorem \ref{parttail}, with the arctangent expanded at infinity, for the regularized primitives.

More explicitly, a source of supremum norm $M$ gives a solution of $L^1$ norm at most $200M$ on the scaled interval. Substituting once in the equations with $M=1,21,1$ for $Z,W,R_\pm$ gives
\[
 |d|,|z|,|R|,|S|,|r|\leq10^4,\qquad
 |b|,|w|,|\partial_s R|,|\partial_s S|\leq10^5,\qquad |P|,|E|\leq10^9
\]
for the finite panels and on $|t|=2$. This gives the input bound by the maximum principle. For the scalar we may also use these estimates on circles of radius $1/100$ in $Q$ or $h$ when either is smaller in modulus, by the removable factors proved above. The kernel bounds still hold there. Indeed adding a complex number of modulus at most $1/50$ to the positive sector with $\cos(\arg v)\geq\sqrt{1-(17/24)^2}$ keeps $|1+v^2|$ above $(1+|v|^2)/2$ in the perturbed variable. Direct multiplication gives
\[
 \begin{array}{c|rrrrrr}
 &Z_0&V&T&\mathcal D R_\pm&\mathcal D V&\mathcal D T\\ \hline
 \text{upper bound}&10^{14}&10^{19}&10^{24}&10^{28}&10^{44}&10^{49}
 \end{array}
\]
in absolute value. Thus $|Y|\leq10^{96}$, and the normalization and the divided difference give the stated scalar bound, using $1/100\leq |h|\leq210$ on the bounding contours. This proves separate holomorphy with the required bounds.

For reference, the tensor product interpolant on the zeros of $T_m$ in each variable has error at most
\[
 (1+2m)^2\,\frac{2M}{3\cdot4^{m-1}}
\]
for either of our bounds $M$. Indeed the degree $m-1$ Chebyshev truncation in one variable has error at most $2M/(3\cdot4^{m-1})$ by the Laurent series on the ellipse. The interpolation norm is at most $2m$ by the discrete cosine formula. Apply the one dimensional error bound first in one variable and then in the other, taking account of the interpolation norm in the first. Separate bounds suffice.

\medskip
\noindent\emph{The input samples.}
Use $m=100$. For each of the resulting $800$ values of $Q$ solve the equations for $Z,W,R_++R_-,R_+-R_-$ by Gauss-Legendre quadrature of even order $n_g$ on $[-Q,Q]$, using parity. We check the following bound before using the rule,
\[
 \frac{8Q\cdot10^{10}}{(\rho-1)\rho^{2n_g-1}}<10^{-57},
 \qquad \rho=\exp(\mathop{\rm arsinh}(7/(8Q))) .
\]
We take $n_g=2\lceil48(1+Q)\rceil$, using a floating point approximation to choose the order and checking the bound at that order. This bounds the errors of the quadratures on the exact solutions. In fact the ellipse in the integration variable has imaginary part at most $7/8$. The real inverse has supremum norm below $26$ by the row sums for $Q\leq16$. One substitution then bounds all $4$ solutions on the ellipse by $10^6$, using $|K|\leq 1/(\pi(1-7/8)^2)$ there. The kernels, their first derivatives and the integrated kernels for $P,E$ have moduli below $10^4$ there. For the last ones integrate the bound $1/(\pi(y^2+(1/8)^2))$ in the real direction $y$. This proves the integrand bound $10^{10}$. Apply the one dimensional truncation bound with parameter $\rho$ and degree $2n_g-1$, using exactness and positivity of the quadrature.

The program checks that the discrete absolute kernel row sums are below $0.995$, and verifies residuals below $10^{-57}$ in maximum norm for the linear systems. The even kernel dominates the absolute kernel entries of the odd one. Hence the errors at the nodes are at most $4\cdot10^{-55}$, by summing the geometric series and including the quadrature errors. We evaluate the exterior functions, primitives and derivatives by substitution, integrating the bare kernel by an arctangent difference. We enlarge each enclosure by $10^{-49}$, which covers both quadrature and nodal errors since the real kernels in this step are bounded by $10$ and the weights sum to $2Q$.

The $100$ by $100$ tensor grids of inputs are then interpolated to the zeros for $m=224$. For storage we use integers in units $10^{-47}$, or $10^{-49}$ on the first $Q$ panel, checking an error below $10$ of the respective units for each entry. On the last $h$ panel the positive powers of $t$ are applied before this check. For division by powers of $t$, include the storage radii explicitly before division. We enlarge all interpolated inputs by $10^{-40}$. This covers the interpolation error for $m=100$, $M=10^{10}$ and any storage error still to be included, at most $200^2\cdot10^{-46}$. The scalar is now evaluated by the polynomial formulas with ball arithmetic. For clarity, if $A_m$ denotes the orthonormal cosine matrix with entries $\sqrt{(2-\delta_{i0})/m}\cos(\pi i(k+1/2)/m)$, interpolation from $100$ to $224$ nodes uses $\sqrt{224/100}$ times the first $100$ columns of $A_{224}^t$ multiplied by $A_{100}$. We apply this matrix in both directions.

\medskip
\noindent\emph{Positivity between nodes.}
On each rectangle let $L$ be the least of the lower bounds for the scalar on the new grid and $a_{ij}$ its interpolating coefficients in the basis $T_i T_j$, $0\le i,j<m=224$. For the interpolating polynomial we have the lower bound
\[
 L-\frac{\pi^2}{8m^2}\sum_{i,j}(i^2+j^2)|a_{ij}|.
\]
Indeed pass to the $2$ angles in $[0,\pi]$. In each variable the nearest grid angle is at distance at most $\pi/(2m)$. At a minimum the first derivative vanishes even at an endpoint by the cosine expansion. Thus in one variable the loss is bounded by the second derivative bound times $\pi^2/(8m^2)$. Apply this estimate successively to the $2$ minima. The code bounds each coefficient by $2/m$ times the modulus of the corresponding entry of the orthonormal $2$-dimensional cosine transform. The interpolation error of the scalar itself is below $10^{-10}$ by the estimate above with $M=10^{116}$.

Here are strict lower bounds after both losses. Each entry uses all $11$ panels in the other variable. The first entry includes the divided difference in place of the scalar at the corner.
\begin{center}
\begin{tabular}{c|rrrr}
\toprule
$Q$ & $[0,1/8]$ & $[1/8,1/4]$ & $[1/4,1/2]$ & $[1/2,1]$\\
Lower bound & $0.030$ & $0.085$ & $0.278$ & $1.39$\\
\midrule
$Q$ & $[1,2]$ & $[2,4]$ & $[4,8]$ & $[8,16]$\\
Lower bound & $12.6$ & $132$ & $1066$ & $11217$\\
\bottomrule
\end{tabular}
\end{center}
The complete verification is in \texttt{certificate.py}. It uses the ball arithmetic of Johansson \cite{Joh} at $232$ bits of precision. The floating point solves supply trial vectors only. The same residual check at $Q=16$ encloses $b^2/\pi=n(16)c(16)$ in the stated interval. This proves the local test throughout the range. If $j\le n(16)c(16)$, every particle state on that current has $Q<Q_h\leq16$. Propositions \ref{localtest} and \ref{criterion} finish the proof.
\end{proof}

\subsection*{The local test at weak coupling}

We give first a purely analytic argument for the stronger test of Proposition \ref{localtest} at all sufficiently large $Q$, uniformly in the position of the turn. At bounded distance from the edge we need a second monotonicity property of the crossover in Section 8. The argument uses both halves of the rapidity profile, even though we are only interested in particles.

\begin{lem}\label{edgeconvex}
On $v\geq0$ both $H^{-2}$ and $\Psi=T/H$ have strictly positive second derivative. Here $T$ is the first primitive of $H$ from Section 8.
\end{lem}

\begin{proof}
We first establish a differential inequality on the opposite half-line. Put $J(t)=H(-t)$ and $D=t\,d/dt$. We claim that
\[
 D^2J<J/4 .
\]
Indeed $DJ=k*J$ by the proof of Theorem \ref{mono}, with $k=\chi'$ positive and decreasing. A second differentiation gives $D^2J=(k*k+(tk)')*J$. The primitive of this kernel satisfies
\[
 (k*\chi)(t)+tk(t)\leq\chi(t)^2-k(t)\int_0^t yk(y)\,dy+tk(t)<1/4 .
\]
The first bound uses $\chi(t-y)\leq\chi(t)-yk(t)$. The second, once proved, gives the claim by integration by parts since $J$ is positive and increasing.

For the scalar inequality write $x=\pi t$ and $m=x^2/\sinh^2 x$. When $0\leq x\leq6/5$ use $\chi(t),tk(t)\leq x/6$. Otherwise multiply the difference between $1/4$ and the middle expression by $4x^2$. The result is
\[
 2x(\coth x-1)+(2x-1)m-1+
 (1-m)\big(x\coth x-1-\log(\sinh x/x)\big).
\]
The last summand is $\geq0$. On $[6/5,2]$ the function $(2x-1)m$ is log concave, by $2$ differentiations, and exceeds $0.88$ at both ends. Also $2x(\coth x-1)\geq4(\coth 2-1)>0.14$. For $x\geq2$ replace the parentheses in the last summand by the lower bound $\log(2x)-1$. We are left to show
\[
 \log(2x)-2+m\big(2x-\log(2x)\big)>0 .
\]
This is immediate for $x\geq4$. On $[2,4]$ concavity gives $\log(2x)\geq2-(4-x)/3$, and we have $2x-\log(2x)\geq5x/4$, $m\geq4x^2e^{-2x}$. It thus suffices that $e^{2x}(4-x)/x^3<15$. Its maximum on this interval is $e^6/27<15$.

To transfer the inequality to particles put $g(t)=\sqrt t\,(J/2-DJ)$. Then $g(0^+)=0$ and $Dg=\sqrt t\,(J/4-D^2J)>0$. Integrate $(J/\sqrt t)'=-g(t)/t^2$ from $t$ to infinity, using Lemma \ref{inputs}, and interchange the $2$ integrals. We get a positive superposition
\[
 J(t)=2\sqrt{t/\pi}+\int_0^\infty\frac{\sqrt t}{\max(t,b)}\,dg(b).
\]
By the same lemma, $\pi H(v)=\int_0^\infty f(v,t)J(t)\,dt$ with $f=1/(1+(v+t)^2)$. Put $R=\sqrt{1+v^2}$ and $a_1=v/R$. We will show that
\[
 \mathcal L H<0,\qquad
 \mathcal L=\partial_v^2+\frac3R\partial_v+\frac{3}{4R^2} .
\]
The interchange with the superposition is justified by $|\mathcal L f|\leq C f$. At the $2$ powers we have
\[
 I_\pm=\int_0^\infty f(v,t)t^{\pm1/2}\,dt,\qquad
 I_+=\frac{\pi}{\sqrt{2(R+v)}},\qquad I_-=I_+/R,
\]
by putting $t=y^2$ and using partial fractions. Thus
\[
 \frac{R^2\mathcal L I_+}{I_+}=\frac{a_1-1}{2},\qquad
 \frac{R^2\mathcal L I_-}{I_-}=\frac32(2a_1+1)(a_1-1),
\]
both strictly negative.

For the other terms set
\[
 A(b)=\int_0^b(\mathcal L f)\sqrt t\,dt,\qquad
 V(b)=\int_0^\infty(\mathcal L f)\frac{\sqrt t}{\max(t,b)}\,dt .
\]
We have $V'=-A/b^2$, $V(0^+)=\mathcal L I_-<0$, $V(\infty)=0$ and $A(\infty)=\mathcal L I_+<0$. As $t$ increases, $\mathcal L f$ has signs $-,+$ or $+,-,+$. Indeed set $r=(v+t)/R$ and $d=1-a_1^2$. The sign is that of
\[
 P(r)=\tfrac34(r^2+d)^2-6r(r^2+d)+6r^2-2d .
\]
On $a_1\leq r\leq1$ use $d\geq1-r^2$ to obtain
\[
 P'(r)/3=r^3-6r^2+4r+(r-2)d\leq-4r^2+5r-2<0 .
\]
For $r=1+y$, $P'(r)/3=y^3-3y^2+(d-5)y-1-d$ has just one positive root. Thus $P$ first decreases and then increases, and the negative integral $A(\infty)$ excludes a constant sign. It follows that $A$ stays negative or changes sign just once from positive to negative. Hence $V$ has no interior maximum and $V<0$. This proves $\mathcal L H<0$. Completing the square gives
\[
 3(H'/H)^2-H''/H>3\left(H'/H+1/(2R)\right)^2\geq0 ,
\]
which proves the first assertion.

Finally put $b=\Psi'-1=-TH'/H^2$. We have $b(0)=0$ and for $v>0$,
\[
 b'=(-H'/H)\left(1+2b-b\frac{HH''}{(H')^2}\right)>
 (-H'/H)(1-b).
\]
By the expansions of $T,H$ in the proof of Lemma \ref{match},
\[
 \Psi(v)=2v-4a\log(8\pi v)+o_*(1),\qquad a=1/(4\pi).
\]
Thus $b<1$ for large $v$. It cannot cross $1$ downwards, so $b<1$ everywhere and $b'>0$. At zero $b'(0)=-H'(0)>0$ as well.
\end{proof}

We use the new convexity to control turns at bounded distance from the edge. For more distant particles the logarithmic terms in the fixed charge expansion cancel.

\begin{thm}\label{largeQlocal}
There exists $Q_0<\infty$ such that $K_1>M_1$ for every $s>Q>Q_0$.
\end{thm}

\begin{proof}
We show that $(K_1)_x<0$ at fixed $j$, using Proposition \ref{localtest}. Consider a sequence with $Q\to\infty$. Since $j>nc$, also $L=j^{1/3}\to\infty$. Pass to a subsequence on which $h/Q=(s-Q)/Q$ tends to zero or stays bounded away from zero.

First let $h=o(Q)$. The velocity formula in Section 8 gives $u-c\sim3\Psi(h)/4=o(Q)$, by the relative estimates on $f,T_f$ and $c\,\partial_Q T_f$. Hence $Q\sim q$ and $x=o(L^2)$. Put $X=\sqrt{2x/3}=\nu/2$ as before.

For $X$ bounded, set $\Lambda=-Bz_x/z^2$. The chain rule gives
\[
 K_1=j(\partial_j\log B)_x+\frac{j(\partial_j\log z)_x}{\Lambda},
 \qquad
 \Lambda=-e_q(\nu)\nu\,\frac{z_\nu}{z}.
\]
On each compact interval of $\nu\geq0$, both logarithmic derivatives in $j$ tend to $1/6$ in $C^1$ by Lemma \ref{boundedturn} and its proof. We also have, in $C^1$,
\[
 \Lambda\longrightarrow\Lambda_0=e(\nu)\left(1-\frac1{\Psi'(w_0)}\right),
 \qquad w_0=\Psi^{-1}(\nu).
\]
Indeed the proof of that lemma gives $z/d_h\to H(w_0)$ with $2$ derivatives in $\nu$, by differentiating the same implicit equation once more using the bounds there. Use $\Psi'=1-\Psi H'/H$. Now $\Lambda_0'$ is strictly positive even at zero by Theorem \ref{mono} and Lemma \ref{edgeconvex}. Thus $1/K_1$ extends to zero and converges in $C^1$ to $6\Lambda_0/(1+\Lambda_0)$, giving the required sign.

In the other case pass to a subsequence with $X\to\infty$, $X/L\to0$. Write $\mathcal A=(L\partial_L-2)B$ at fixed $\delta=x/L^2$. Since $\mathcal A=3jB_j+2xz-2B$, differentiation in $x$ gives $\mathcal A_x=3jz_j+2xz_x$. Consequently
\[
 3B(K_1-2/3)=\mathcal A-z\mathcal A_x/z_x .
\]
By Lemma \ref{overlaptest}, $\mathcal A\sim6a\sqrt{LX}$, $B\sim2\sqrt L X^{3/2}$ and $z\sim\sqrt{L/X}$, with logarithmic derivatives. We obtain $K_1=2/3+2a/X+o_*(X^{-1})$, again with the required sign.

It remains to treat $h/Q$ bounded away from zero. We use the local scale $l=\sqrt n$ and distinguish the actual rapidity parameter $\xi=s/(2l)$ from the one determined by $z$. We have $\xi\geq1+\varepsilon$ for some $\varepsilon>0$, since $2l\sim Q$. Write $w_\xi=\sqrt{\xi^2-1}$, $\lambda_\xi=\frac12\log((\xi+1)/(\xi-1))$ and $p(\xi)=4a(\xi\lambda_\xi-1)/w_\xi$. The exterior series of Section 10 gives, uniformly up to $\xi=\infty$ with logarithmic derivatives in $l,\xi$,
\[
 \begin{aligned}
 P&=2l w_\xi+p(\xi)+o_*(\xi^{-3}),\\
 z&=\xi/w_\xi+p'(\xi)/(2l)+o_*(\xi^{-4}/l),\\
 W&=l(2\xi^2-1)/w_\xi+p(\xi)+\tfrac12\xi p'(\xi)+o_*(\xi^{-3}),\\
 E&=2l^2\xi w_\xi+l\big(\xi p(\xi)+4a w_\xi\lambda_\xi\big)+o_*(l).
 \end{aligned}
\]
To see the uniformity, use $l$ in place of the scaling parameter $L$ in that series and take $\rho=1$, $y=2\xi$. After multiplication by $\xi^3$, the terms in the correction to $P$ starting at $m=1$ are bounded by $C(m+1)^C(1+\varepsilon)^{-2m+2}$, also after logarithmic differentiation. For each fixed $m$ the coefficient converges by the integral formula for $F_m$, and the error from $f_l-f_\infty$ tends uniformly to zero by the derivative bounds above, including the $m=0$ term. The same argument applies before setting $\rho=1$ for its logarithmic derivative. This gives the first $3$ expansions. Integration from infinity and the sound law give the last.

Define $v>1$ by $z=v/w$, $w=\sqrt{v^2-1}$. Inverting the second expansion yields
\[
 \xi=v+\frac{w^3p'(v)}{2l}+o_*\big(1/(lv)\big).
\]
Indeed $(\xi/w_\xi)'=-w_\xi^{-3}$, and the logarithmic derivative of $\xi/w_\xi-1$ is bounded away from zero. Dividing by this latter function before inversion keeps the relative perturbation of order $1/(l\xi^2)$ even at infinity. In the new coordinates $l,v$ substitute in $j= l^2 W/z$ and $B=uP-E$. Since $p'(v)=-4a\lambda_v/w^3$, the logarithms cancel and we get
\[
 \frac j{l^3}=2v-\frac1v-\frac{4a}{lv}+o_*\big(1/(lv)\big),
 \qquad
 \frac B{l^2}=\frac{2w^3}{v}-\frac{12aw}{lv}+o_*(1/l).
\]
Taking the ratio of logarithmic derivatives in $l$ at fixed $v$ gives
\[
 K_1=\frac23+\frac{2a}{9l}\frac{14v^2-5}{(v^2-1)(2v^2-1)}
       +o_*\big(1/(lv^2)\big).
\]
At fixed $j$ we may replace $1/l$ in this correction by $(2v-1/v)^{1/3}/L$ with the same differentiated error, since the logarithmic derivative of $j$ in $l$ tends uniformly to $3$. Thus the dependence on $v$ in the leading correction is
\[
 \left(14+\frac9{v^2-1}\right)v^{-1/3}(2v^2-1)^{-2/3}.
\]
Its logarithmic derivative is less than $-5/3$. As $x$ increases at fixed $j$, $z$ decreases with negative derivative and $v$ increases with positive derivative. This proves the sign also in this range. The subsequence argument excludes any sequence of failures with $Q\to\infty$.
\end{proof}

\section{Two readings on the particle branch}

The limit at weak coupling gives a boundary of the set of possible readings. We will show that every point between this boundary and the diagonal occurs exactly once. We begin with the estimates required to join the $2$ ranges of the preceding section. All numerical inequalities in this section are proved with outward error bounds. The variables in the intermediate calculations are local to the indicated estimates.

For $Q\geq16$ we use $2$ expansions. From the edge $s=Q$ we move out by a distance at most $Q$, keeping the entire half-line profile in the leading term. From infinity we move in as far as $s=2Q$, keeping the moments of the gas. Both calculations need precise information about $c$ and its derivative. This is where the resolvent between the $2$ ends of the interval comes in.

\subsection*{Effective estimates at opposite endpoints}

Throughout this estimate put $L=2Q$, $\lambda=1/\pi$ and $R=2\sqrt n$.
We use $D,E$ locally for the following functions of $L$, and primes
on these functions mean $L$ derivatives. As before $\alpha=dc/dQ$.
\[
 A=2r,\qquad D=1/A,\qquad E=D-4c-\lambda,\qquad
 \delta=D'-1-\lambda/D .
\]
The term of order $(\log L)/L^2$ in $A$ gives a correction to $D'$
with no logarithm. We need some control of the much smaller terms left over.

\begin{lem}\label{effectived}
For $L\ge32$ we have $L\le D\le1.058L$, $D>33$, $1<D'<1.01$ and
\[
 -\frac{.32}{D^3}-\frac{10^{-7}}{D^2}<\delta
 <-\frac{.16}{D^3}+\frac{10^{-7}}{D^2},\qquad
 |\delta'|<\frac{.045}{D^3},\qquad |D''|<\frac{.324}{D^2}.
\]
Putting $\epsilon=10^{-7}\log(D/33)$, we have
\[
 \begin{split}
 .199-2\epsilon&<DE<.2075+2\epsilon,\\
 .074-\epsilon&<D(D/2-R)<.082+\epsilon,\\
 -.015-\epsilon&<D(c-R/2+\lambda/4)<-.008+\epsilon,\\
 .197-3\epsilon&<2D^2(\alpha-1/2-\lambda/(4R))<.208+3\epsilon .
 \end{split}
\]
The derivatives of $D$ are with respect to the full length $L$.
\end{lem}

\begin{proof}
We first estimate
\[
 T=-A'-A^2-\lambda A^3,\qquad \delta=D^2T .
\]
By \cite[Section 10]{GT}, $LA$ increases to $1$, so bounds for
$D/L$ follow from a single value at $32$. We give the details for $T$,
including the interval computation in \texttt{endpoint.py}.

\medskip
\noindent\emph{The integral.}
By \cite[Sections 3--5]{AL} and \cite[Section 10]{GT},
$A$ is twice the sum of the odd powers at $(0,0)$ of the kernel
$\phi(L+x+y)$ on $x,y\ge0$. Replace $\phi$ by
\[
 \phi_0(s)=\frac1\pi\int_0^2 e^{-su}w(u)\,du,\qquad
 w(u)=\tfrac12 e^{-2\mathcal B(u)}\cot(u/2),
\]
where $\mathcal B$ is the Binet remainder in \cite[Section 6]{GT}.
Denote the corresponding sum including the factor $2$ by $A_0$.

For $\sigma=\mathop{\rm Re}s\ge31$, $|\mathop{\rm Im}s|\le1$,
the $2$ rays starting at $-5i$ in \cite[Section 10]{GT} contribute
at most $3.12e^{-5\sigma}/(\sigma-1)$ to $\pi\phi(s)$, by the
same estimate with $e^{-(\sigma-1)v}$ along the rays.
The weight has modulus at most $1$ on $[0,5]$, and is at most
$1-u^2/12$ on $[0,1]$ by the cotangent bound there.
The saving on $[0,1/\sigma]$ exceeds the ray error. Thus both kernels
are bounded by $1/(\pi\sigma)$, and their difference is at most
$.32e^{-2\sigma}/\sigma$. As in the comparison lemma of \cite[Section 5]{AL},
telescope each power, using the factors $e^{-2x},e^{-2y}$ at the
error. For $s=L+x+y$ and $l=\mathop{\rm Re}L$ this gives
\[
 |A-A_0|\le .64(1+3/(8l))^2e^{-2l}/l< e^{-2l}/l .
\]
Indeed the sum of all positive powers of $1/(\pi(l+x+y))$ at $(0,x)$
is at most $3/(4l)$. Cauchy's estimate on the unit disk now gives
$|(A-A_0)^{(j)}|\le 8 j!\,e^{-2L}/L$ for real $L\ge32$, $0\le j\le2$.

Extend the truncated weight by zero past $2$.
The simplex formula of \cite[Section 5]{AL} gives
\[
 A_0(L)=\int_0^\infty e^{-Lu}F(u)\,du,\qquad
 F(u)=\mathbf E\prod_i w(us_i),\qquad 0\le F\le1 .
\]
Here the probability on the disjoint union of the odd simplices
$\sum_{i=1}^n s_i=1$ is twice the measure of that formula. The mass
at $n$ is $4 f^{*n}(0)/n$, with
$f^{*n}(0)=\pi^{-2}\int_0^\infty(\cosh t)^{-n}\,dt$.
Thus the mass is at most $2/(\pi n^{3/2})$, by the recurrence
with ratio $n/(n+1)$ for the integrals of orders $n+2,n$.

\medskip
\noindent\emph{Removing the logarithms.}
Let $a=6/5$ and
\[
 \omega(u)=\lambda u\log u+d_1u,\qquad
 d_1=\lambda(\gamma_{\rm E}-1-\log(2\pi)).
\]
For $0<u\le a$ the gamma function expansion gives
\[
 \log w(u)=\omega(u)+W(u),\qquad
 W(u)=\log((u/2)\cot(u/2))
       -2\sum_{k\ge2}\frac{(-1)^k\zeta(k)}{k}(u/(2\pi))^k .
\]
Write $F^{*m}(u)=u^{m-1}e^{\omega(u)}C_m(u)$, $m=1,2,3$.
We claim that $C_m$ has a power series with
\[
 |[u^k]C_m|\le\frac{1.5\sqrt m}{(m-1)!}(2\lambda)^k .
\]
Indeed integrate over the ordinary simplex of $m$ proportions $x_i$
of total volume $1/(m-1)!$, using independent copies $s^{(i)}$
of the above random simplex. Put $H(s)=-\sum s_j\log s_j$.
After removal of $e^{\omega(u)}$ the integrand is the expectation of
\[
 \exp\left(-\lambda u\left(H(x)+\sum_i x_i H(s^{(i)})\right)
              +\sum_{i,j}W(ux_i s_j^{(i)})\right).
\]
Since $H(s)\le\log n$, we have $\mathbf P(H\ge t)\le e^{-t/2}$ for
$t>0$. In fact if $N$ is the first odd integer at least $e^t$,
summing the mass bound gives $(2/\pi)(N^{-3/2}+N^{-1/2})$
and $N\ge3$. Thus $\mathbf E H^k\le2^k k!$, also for the weighted
average by convexity. In absolute coefficients this part of the
exponential is majorized after expectation by $(1-2\lambda u)^{-1}$.
The term $H(x)\le\log m$ costs a factor $\sqrt m$ at $u=\pi/2$.
The sum of absolute coefficients of $W$, weighted by $(\pi/2)^k$,
is at most
\[
 \log(4/\pi)+2\zeta(2)(\log(4/3)-1/4)<\log(1.5)
\]
by the sine and cosine products. This bound also works for the sum
of $W$'s, since $\sum_{i,j}(x_i s_j^{(i)})^k\le1$. Multiplication of
the majorants proves the claim and justifies termwise integration.

It follows that
\[
 M=C_1-C_2-\lambda u C_3=\sum_{k\ge2}m_k u^k,\qquad
 |m_k|\le4.5(2\lambda)^k .
\]
The constant terms cancel and $C_2'(0)=C_1'(0)-\lambda/2$, since
$\int_0^1 H(x,1-x)\,dx=1/2$. This gives the linear cancellation too.
For $j=0,1$ put
\[
 I_{L,k}=\int_0^a e^{-Lu+\omega(u)}u^{k+1}\,du,\qquad
 b_L=(100 e^{-2L}+6e^{-aL})/L .
\]
Convolution and the estimate on $A-A_0$ give
\[
 \left|(-1)^j T^{(j)}-\sum_{k\ge2}m_k I_{L,k+j}\right|\le b_L .
\]
Here $|A_0^{(j)}|\le j!/L^{j+1}$, and the part beyond $a$ is
bounded by integrating $e^{-Lu}u^j(2u+\lambda u^2/2)$.

\medskip
\noindent\emph{Determination of the small coefficients.}
Use the $9$ lengths
\[
 32,\ 36,\ 40,\ 44,\ 48,\ 56,\ 64,\ 72,\ 80 .
\]
The calculation gives
\[
 \begin{split}
 33.8319<D(32)<33.8320,&\qquad .2074<(DE)(32)<.2075,\\
 |m_2|<8\cdot10^{-9},&\qquad -.009286<m_3<-.009283 .
 \end{split}
\]
We describe how to reproduce and verify the enclosures.
In the equation on $[0,L]$ differentiate the resolvent from $0$
to $L$ at its moving endpoint. In centered coordinates this gives
\[
 A'=2(\partial_s R_-(Q)+rR_+(Q)).
\]
For $d,b,r,R_+(Q),\partial_sR_-(Q)$ use the parity quadrature for
the finite interval with $n_g=60(1+Q)$ Gauss nodes. The ellipse
of height $7/8$ has parameter $\rho=\exp(\mathop{\rm arsinh}(7/(8Q)))$.
The real inverse has norm below $63$ by the row sum. Substitution
bounds the $4$ solutions there by $10^7$, since the kernel and
its first derivative have modulus below $21$ by partial fractions.
Hence the integrands have modulus below $10^{10}$ and the quadrature
error is bounded by
\[
 \frac{8Q\,10^{10}}{(\rho-1)\rho^{2n_g-1}}<10^{-30}
\]
by truncating the Chebyshev series at degree $2n_g-1$. The code
checks this inequality, a discrete residual below $10^{-30}$ and
row sums below $.995$ for the even kernel, which also dominates the
odd one in modulus. The inverse norm is then below $200$.
Even after the final quadrature at the endpoint an enlargement by
$10^{-22}$ suffices for each of the $5$ values.

Form the matrices $X=(I_{L,k})_{2\le k\le10}$ and
$Y=(I_{L,k})_{11\le k\le36}$ with rows indexed by these lengths.
The code uses Arb integration from $10^{-12}$ to $a$ and adds the
bound $10^{-12(k+2)}$ at zero. Enlarge the column of $T$ values
entrywise by
\[
 b_L+N_{37} I_{L,37},\qquad
 N_k=4.5(2\lambda)^k\quad (11\le k\le36),\qquad
 N_{37}=\frac{4.5(2\lambda)^{37}}{1-2\lambda a}.
\]
Apply $X^{-1}$ to this column and add the radii
$\sum_{k=11}^{36}|(X^{-1}Y)_{ik}|N_k$ to the result.
The use of the product $X^{-1}Y$ preserves the fact that each
unknown coefficient is the same at all $9$ lengths. This gives
the stated bounds and upper bounds $N_k$ on $|m_k|$ for $4\le k\le10$.
The $2$ final checks are
\[
 32^{5+j}b_{32}+\sum_{k=4}^{37}N_k(k+1+j)!\,32^{3-k}
 <\begin{cases}.011&j=0,\\ .086&j=1.\end{cases}
\]
Since $\omega\le0$ on $[0,a]$, these bound
$L^{5+j}|(-1)^j T^{(j)}-m_2 I_{L,2+j}-m_3 I_{L,3+j}|$ for all $L\ge32$.

\medskip
\noindent\emph{Passage to the sound speed.}
The tangent at $1/8$ gives $\omega(u)\ge-.04-1.07u$.
Consequently $24\cdot.81<L^5 I_{L,3}\le24$ and
$120\cdot.78<L^6 I_{L,4}\le120$ by elementary integration.
Using $1\le D/L\le1.058$ now gives the bounds on $\delta$ and $D'$.
In particular $D\ge D(32)>33$. The same estimates give
\[
 -3\cdot10^{-7}/D^5<T'<1.69/D^6+3\cdot10^{-7}/D^5 .
\]
Insert this in $\delta'=D^2 T'+2D'\delta/D$. The $2$ main terms
have opposite signs and $D>33$, giving the asserted derivative
estimates.

Since $\alpha=1/2+(\lambda+E)/(2D)$, we have $E'=\delta-E/D$.
For $U=DE$ this gives
\[
 \frac{dU}{dD}=\frac{D\delta}{D'}+
             \frac{D'-1}{D'D}\,U .
\]
With $D_0=D(32)$ a lower and an upper solution are respectively
\[
 .2074-.27(1/D_0-1/D)-2\epsilon,\qquad .2075+2\epsilon .
\]
This follows by substitution using $.314<D(D'-1)/D'<.32$
and $\log(D/33)/D\le1/(33e)$. Comparison gives the bounds for $DE$.

Finally $(\log R)'=1/(4c)$ and $2R/D\to1$ by \cite[Section 6]{AL}.
Direct differentiation gives
\[
 D^3\frac{d}{dD}\log(2R/D)=
 \frac{DE+(\lambda+E)^2/(1-(\lambda+E)/D)-D^2\delta}{D'} .
\]
The right hand side lies between $.297-2\epsilon$ and
$.324+2\epsilon$, using $-10^{-8}<E<.0063$. Integration from $D$
to infinity yields
\[
 .1484-\epsilon<D^2\log(D/(2R))<.1621+\epsilon .
\]
Put $z=\log(D/(2R))$. We have $D|z|<.005$, so that
$D^2|1-e^{-z}-z|<.000013$ and $\lambda D|e^z-1|<.0016$.
Use $4c=D-\lambda-E$ and $2\alpha=1+(\lambda+E)/D$. For the last upper bound in particular,
\[
 2D^2(\alpha-1/2-\lambda/(4R))=DE-\lambda D(e^z-1)
 \leq DE+\lambda\epsilon/D .
\]
This completes the proof.
\end{proof}

\subsection*{Transport from the edge}

Retain $D=1/(2r)$, $L=2Q$, $\lambda=1/\pi$ from Lemma \ref{effectived}. A subscript $L$ holds $h=s-Q$ fixed. All convolutions are on the positive half-line in $h$. Write $\tau=1/D$ and $\xi=h/D$.

\begin{lem}\label{transportedge}
For $L\geq32$, $0\leq \xi\leq1/2$ we have
\[
 f=H+(O+P_*)*H,\qquad -D f_Q=(O+P_*-2D O_h)*H ,
\]
where $f_Q$ is at fixed $h$. The kernels are determined by
\[
 (P_*)_L=-rO,\qquad O_L-O_h=-rP_*,
 \qquad O(L,0)=r,\qquad P_*(\infty,h)=0
\]
in the class of functions bounded by a constant times $1/D$.
\end{lem}

\begin{proof}
Integrate the equations in the form
\[
 P_*(L,h)=\int_L^\infty r(v)O(v,h)\,dv,\qquad
 O(L,h)=r(L+h)+\int_0^h r(L+w)P_*(L+w,h-w)\,dw .
\]
In the norm $\sup D|O|$ the first map has norm at most $1/2$, and the linear part of the second at most $1/2$, by $D'\geq1$. This gives existence and uniqueness. Smoothness through order $2$ in $h$ follows by iteration. Indeed each differentiated equation has the same $2$ integral operators, with the additional boundary terms obtained at $w=h$. For the first derivative these are $r'(L+h)+(rP_*)(L+h,0)$ and for the second they are
\[
 r''+(rP_*)_L+r(P_*)_h
\]
at $(L+h,0)$. These terms converge geometrically, allowing a polynomial factor in the iteration index, by the preceding order and $(P_*)_L=-rO$ applied with the corresponding iterates. With the weight $D^{1+j}$ for derivative $j$ the operator norms are at most $1/(2+2j)$, and the boundary terms are bounded in this norm by Lemma \ref{effectived}. This also justifies the differential equations.

For the actual resolvent columns at $Q+h$, translation of the endpoints gives
\[
 (R_+)_L=rR_-,\qquad (R_-)_L-(R_-)_h=rR_+ .
\]
The boundary values are $R_-(L,0)=r$ and $R_+(\infty,h)=-H'(h)$, the latter by $f_h=R_--R_+$, $2R_-=f_Q+2rf$ and Lemma \ref{inputs}. The same equations and data hold for
\[
 R_-=\partial_h(O*H),\qquad R_+=-H'-\partial_h(P_* *H).
\]
To see uniqueness, first restrict to $h$ in any fixed bounded interval. The difference of the $2$ candidates for $R_+$ is bounded. Integrating the equation for $R_-$ as above bounds its difference by $h/(2D)$ times that supremum. Integration to infinity then bounds the difference for $R_+$ by $h/(4D)$ times the same supremum. All integrations stay in the restricted region. Thus the differences vanish. Integration of $f_h$ now gives the first identity. The second follows from $2R_-=f_Q+2rf$ and $O(L,0)=r$.
\end{proof}

We give the coefficients and error bounds explicitly. Let $F,G$ below stand for approximations to $DO,DP_*$, respectively. Expand each in $\tau^i\xi^n$, $0\leq i\leq2$, $n\geq0$. Put $F_{00}=1/2$, $F_{10}=F_{20}=0$, and use zero for negative first indices. The recursion is
\[
 \begin{aligned}
 (1+i+n)G_{in}&= F_{in}/2-\lambda(i+n)G_{i-1,n},\\
 (n+1)F_{i,n+1}&=-(1+i+n)F_{in}-\lambda(i+n)F_{i-1,n}+G_{in}/2 .
 \end{aligned}
\]
Indeed $D\partial_D$ at fixed $h$ multiplies $\tau^{1+i}\xi^n$ by $-(1+i+n)$. The recursion makes both equations exact through the indicated orders for $D'=1+\lambda\tau$.

\begin{lem}\label{twoerrors}
In the region of Lemma \ref{transportedge}, the errors divided by $\tau^2$ satisfy the following bounds, with the derivatives taken at fixed $D$.
\[
\begin{array}{c|ccc}
 j&0&1&2\\ \hline
 |\partial_\xi^j(DO-F)|/\tau^2 & .0023&.0065&.055\\
 |\partial_\xi^j(DP_*-G)|/\tau^2 & .0015&.0015&.0065
\end{array}
\]
Each entry is an upper bound.
\end{lem}

\begin{proof}
The coefficients $|F_{in}|,|G_{in}|$ are at most $(n+1)^{2i}$. For $i=0$ substitute the first recursion into the second to get a multiplier of modulus at most one. For $i=1,2$ the same substitution bounds $|F_{i,n+1}|$ by
\[
 (1+i/(n+1))(n+1)^{2i}
 +\lambda\frac{n+i}{n+1}\left(1+\frac1{2(n+i+1)}\right)(n+1)^{2i-2}
 \leq(n+2)^{2i}.
\]
The first recursion gives the bound on $G$ directly. Thus these series and all the derivatives used below converge absolutely.

Write $\rho_O,\rho_P$ for the residuals of the differential equations, left side minus right side, on substituting $\tau F,\tau G$. The following bounds hold for $|\partial_h^j\rho|/\tau^{4+j}$,
\[
 \begin{array}{c|ccc}
 j&0&1&2\\ \hline
 \rho_O&.0055&.009&.031\\
 \rho_P&.003&.0022&.0042
 \end{array}
\]
Indeed, for either series put $V_i(\xi)=\sum_n(1+i+n)F_{in}\xi^n$ or use $G$ in place of $F$. The residual is
\[
 -\tau^2\left(\delta\sum_{i=0}^2\tau^i V_i+\lambda\tau^3 V_2\right).
\]
Use $|\delta|<.010\tau^2$ and $\tau<1/33$. In \texttt{kernel.py} we bound the derivatives of $V_i$ by their Bernstein coefficients on $[0,1/2]$ through index $112$, adding $10^{-14}$ for the tail. This covers $4\sum_{n>112}(n+3)^7 2^{-n}$. For a polynomial $\sum a_i x^i$ of degree $m$ on $[0,1]$ the coefficients used here are $\sum_{i\le j} a_i\binom ji/\binom mi$.

Let $o=O-\tau F$, $e=P_*-\tau G$. Write $u_j,v_j$ for the proposed bounds in the statement, and $a_j,b_j$ for the residual bounds. Integration of the error equations shows that it suffices to check
\[
 v_j\geq (u_j/2+b_j)/(3+j),\qquad
 u_j\geq\max\left\{d_j,(v_j/2+a_j)/(3+j)\right\},
\]
where $d_j$ bounds $D^{3+j}|\partial_h^j o|$ at $h=0$. In the second inequality the $2$ bounds enter with weights $(D(L)/D(L+h))^{3+j}$ and its complement. Iterating from zero gives the bounds for the unique solution, order by order.

We can take $d_0=0$ and $d_1=v_0/2+a_0$ since $o_h=o_L+re+\rho_O$. At zero,
\[
 o_{hh}=r'e-r\rho_P+(\rho_O)_L+re_h+(\rho_O)_h .
\]
Here $\rho_O(L,0)=-\tau^2\delta/2$, so $D^5|(\rho_O)_L|\leq.0101+.045/2$. Consequently $d_2=.505v_0+b_0/2+.0101+.045/2+v_1/2+a_1$ suffices. Substitution verifies the inequalities.
\end{proof}

\subsection*{The normalized difference}

We record a form of the local test in which the first cancellations at
the edge have been made exactly. In the following calculation write
$f=Z(Q+h;Q)/d$, with $Q$ derivatives at fixed $h$, and use $T_f,I_f$
as in Section 8. Put
\[
 m=\frac{T_f}{f},\quad \eta=\frac mc,\quad
 p=\frac{cd'}d,\quad \alpha=1-2p,\quad
 b=-\frac{mf_h}f,\quad y=\frac{m^2 f_{hh}}f,\quad R=\frac{I_f}{m^2 f}.
\]
Introduce the $4$ normalized derivatives
\[
 (B_0,F_0,J_0,L_0)=-\frac{c^2}f
 \left(\frac{f_Q}m,\frac{\partial_Q T_f}{m^2},
       \frac{\partial_Q I_f}{m^3},f_{Qh}\right).
\]
Since $f_Q=2R_--pf/c$, and by the velocity and energy formulas of
Section 8, we have
\[
 \begin{aligned}
 \pi_-&=p_-=p-\eta B_0,\qquad p_+=\pi_-+2b/\eta,\\
 \nu&=(u-c)/m=1-p+\eta F_0,\qquad t=u/c=1+\eta\nu,\\
 \beta&=B/(zm^2)=\nu-(1-p)R-\eta J_0.
 \end{aligned}
\]
Set
\[
 \rho=\frac{\pi_-(1-\pi_-)}{2b},\quad
 D_*=1-\pi_-+\eta(\rho+\nu/2),\quad
 H_*=\frac{(1+t)(1-\pi_-)}{1-\pi_-+b\nu}.
\]
With $\partial_\ell$ denoting differentiation in $\log u$ at fixed $j$,
the desired formula is
\[
\begin{aligned}
 \frac{D_*}t(K_1-M_1)
  ={}&\frac{B_0+\rho-F_0+\nu(1-\nu)/2}{\beta}
  -\frac{\alpha\nu+2t(B_0+\rho)}{\nu(t+1)}\\
  &+\frac{1+\alpha}2-\frac{\partial_\ell D_*}{2D_*},\\
 \partial_\ell D_*
  ={}&\left(-1+\frac{\eta(1-2\pi_-)}{2b}\right)\partial_\ell\pi_-
       +\frac{t(1+\alpha)}2\\
   &+\rho\left[H_*(y/b-b)+\eta\alpha+
       \frac{\eta^2(L_0+bB_0)}b\right],\\
 \partial_\ell\pi_-={}&(2-H_*)(L_0+bB_0)-\pi_-(1-\pi_-)-2bB_0 .
\end{aligned}
\]
Indeed $\partial_\ell Q=-c$, $\partial_\ell t=t(1+\alpha)$,
$\partial_\ell x=u^2-c^2$ and $\partial_\ell h=cH_*$ by
$U_s=1-\pi_-+b\nu$ and the derivative identities of Lemma \ref{basic}.
For the resolvent column we have
$\partial_Q R_-=2rR_++2\partial_sR_-$ at fixed $h$.
Consequently
\[
 c\partial_h\pi_-=-L_0-bB_0,\qquad
 c\partial_Q\pi_-=\pi_-(1-\pi_-)+2bB_0+2c\partial_h\pi_-,
\]
giving the last line. Using $m_h=1+b$ and
$b=-mf_h/f$ gives
\[
 \partial_\ell\log(\eta/b)=\alpha
   +H_*(y/b-b)/\eta-\eta c(\partial_h\pi_-)/b .
\]
This gives the second formula upon writing
$D_*=1-\pi_-+\eta\rho+(t-1)/2$.
Finally $(A+t\Delta)/(2\Delta)=D_*$ with the notation of the local test,
and so
\[
 G=u^2-(u^2-c^2)\frac{t}{2D_*}.
\]
Substitute this into $K_1=(G-V)/T$ and
$M_1=(\partial_\ell G)/(u^2-c^2)$, using
$V=u(u-m)$, $T=m^2\beta$, and
$2tD_*-t^2-\alpha=\eta[\alpha\nu+2t(B_0+\rho)]$.
This proves the formula.

\subsection*{Enclosing the edge profile on a finite interval}

Here are details for the auxiliary file \texttt{hdata.py}.
Write $H_k$ for the $k$-fold primitive of $H$ from zero and
$U_k(h)=k!H_k(h)/h^k$, with $U_0=H$. We need
$H'',H',U_0,\ldots,U_{84}$ on $0\leq h\leq128$. For $x\geq0$ let
$s=\max(1,x)$. Factoring the $2$ poles of the kernel in the representation
of $H$ as an integral against $H(-t)\,dt$ gives
\[
 |H^{(n)}(x)|/n!\leq (n+1)H(x)(1+x^2)^{-n/2}.
\]
In fact the $2$ simple factors each give a geometric series of radius
$\sqrt{1+(x+t)^2}$ for integration variable $t\geq0$.
As $H(0)=1$ and $H$ decreases, the Taylor coefficients in $(h-x)/s$
of $H$ are bounded by $n+1$. The same holds for $U_k$ by
\[
 U_k(x)=k\int_0^1(1-v)^{k-1}H(vx)\,dv,\qquad
 vs\leq\sqrt{1+(vx)^2}.
\]
The bounds for $H',H''$ are $(n+2)^2,(n+3)^3$. Use centers starting
at $0$ with increment $s/8$. Evaluation is through degree $27$.
For $q=|(h-x)/s|\leq1/4$ the tail is bounded by twice the first
omitted majorant term, or $4$ times for $q\leq1/2$.

To initialize, let $c_j=s^j H^{(j)}(x)/j!$, $0\leq j\leq44$.
For $x<1/2$ we use the expansion at zero from $hH'=-\chi'*H$.
With $a_i=H^{(i)}(0)$,
\[
 a_0=1,\qquad ia_i=-\sum_{j=0}^{i-1}\chi^{(j+1)}(0)a_{i-1-j},
 \qquad \chi^{(l)}(0)=(2\pi)^l B_{l+1}/(l+1)\quad(l\geq1),
\]
where $B_{l+1}$ are Bernoulli numbers. On translating the polynomial
of degree $380$ to $x\leq3/8$, the absolute tail for $c_j$ is at most
$2\cdot382\binom{381}{j}x^{381-j}$ by the coefficient bound and the
ratio test.

For $1/2\leq x\leq256$ use the sine integral in the proof of Lemma \ref{match},
\[
 c_j=\frac1\pi\int_0^\infty
 e^{-xt}\frac{(-st)^j}{j!}\, e^{\mathcal B(t)}\frac{\sin t}{t}\,dt,
 \qquad
 e^{\mathcal B(t)}=\frac{\Gamma(1+b)}{\sqrt t}
      \exp\big(b(1-\log b)\big),\quad b=t/(2\pi).
\]
We give explicit error estimates for the $84$-point Gauss-Legendre
rule used on each panel. On a panel of length $l$ with an analytic
bound $M$ on the concentric disk of radius $l/(2\theta)$, the error is
at most $2lM\theta^{168}/(1-\theta)$. This follows by truncating the
Taylor series at degree $167$ and using positivity and exactness of
the quadrature rule.

For $0<t<1/256$ use $t=z^4$. On each dyadic panel $[a,2a]$ from
$2^{-72}$ to $1/4$ take $\theta=1/2$. In the disk,
$|z|\leq5/16$, $|t|<1/100$, $|\arg z|<\pi/2$. The new factor in place
of $dt/\sqrt{t}$ is $4z\,dz$, and $\log b=4\log z-\log(2\pi)$.
We may use $M=2^{12}$ since
$|\Gamma(1+b)|\leq\Gamma(1+\mathop{\rm Re} b)<2$,
$|b(1-\log b)|<1/2$, and the product of the exponential and the
divided power is bounded by $\exp(2\cdot256/100)$.
The omitted integral at zero has absolute value below $2^{-140}$,
by bounding the integrand by $8z$ on that short interval.

Above $1/256$ use successive panels $[a,9a/8]$ up to the first
endpoint $T\geq1024$. Take $\theta=1/4$, so $\mathop{\rm Re} t\geq13a/16$,
$|\mathop{\rm Im} t|\leq a/4$ and $|t|\leq21a/16$. The positive Laplace
representation of $\mathcal B$ gives
$|e^{\mathcal B(t)}|\leq e^{\mathcal B(\mathop{\rm Re} t)}<64$ by evaluating at
$13/(16\cdot256)$. Also
\[
 x\mathop{\rm Re} t-|\mathop{\rm Im} t|\geq5xa/16,\qquad s|t|\leq42xa/16.
\]
Thus $M=64\cdot9^{44}$ suffices, using
$|\sin t/t|\leq e^{|\mathop{\rm Im} t|}$. On $t>T$ the absolute integral is
at most $4\cdot64\cdot4^{44}e^{-T/4}$, by retaining half the exponential
for integration. The sum of both tail bounds and both quadrature
bounds is less than $2^{-134}$, the padding applied to each $c_j$.

For completeness, values of $U_k$ are passed from $x$ to $x+a$,
$a=s/8$, by splitting their integrals at $x$. With $p=a/(x+a)$,
\[
 U_k(x+a)=p^k\left(\sum_{i=0}^{44}\frac{c_i8^{-i}}{\binom{k+i}{i}}
        +\epsilon_k\right)
   +\sum_{j=1}^k\binom{k}j p^{k-j}(1-p)^j U_j(x),
 \qquad |\epsilon_k|\leq92\cdot8^{-45}/\binom{45+k}k.
\]
The initial values are $U_k(0)=1$.
At $x>0$ the Taylor coefficients follow from $xU_k'=k(U_{k-1}-U_k)$,
and at zero they are $c_i/\binom{k+i}{i}$. All these steps use
real ball arithmetic.

\subsection*{Removing a logarithm at infinity}

For the unbounded part we change the unit of length \emph{before} estimating the profile. Write $\sigma=1/(2\pi)$ and use $l$ defined by
\[
 h=l+\sigma(\log(l/\sigma)+1-\gamma_{\rm E}),\qquad \varepsilon=1/l ,
\]
where $\gamma_{\rm E}$ is Euler's constant. This increasing change covers $h\geq128$ with $l\geq125$ and $l<h<1.02l$. For $k=-1,-2$ let $H_k$ denote the corresponding derivatives, and write $g_k=\sqrt\pi\,\max(k,0)!$. We need
\[
 W_k=g_k l^{1/2-k} H_k(h),\qquad
 W_k^0=\frac{g_k}{\Gamma(k+1/2)} .
\]
Our aim is to bound $(W_k-W_k^0)/\varepsilon$ on an interval including $\varepsilon=0$. Using $h$ itself as unit would leave a logarithmic divergence in these quotients.

By the transform in the proof of Lemma \ref{match}, Laplace inversion with $w$ equal to $l$ times the transform variable gives
\[
 W_k=\frac{g_k}{2\pi i}\int_{\mathcal H}
 e^w w^{-k-1/2} A(\sigma\varepsilon w,w)\,dw,\qquad
 A(z,w)=\frac{\exp(z\log w-\gamma_{\rm E}z)}{\Gamma(1+z)} .
\]
Here $\mathcal H$ goes along the lower bank of the negative axis, around the origin counterclockwise at radius $r=\max(1,k)$, then back on the upper bank. Indeed $\widehat H(s)=s^{-1/2}\exp(\sigma s(\log(\sigma s)-1))/\Gamma(1+\sigma s)$. The displacement cancels the entire term in $w\log l$. One may first deform for $k\geq1$ and then differentiate in $h$ before rescaling to obtain the other cases. For the deformation, Stirling's formula bounds the transform by $O(1/|s|)$ away from the negative axis. In the sector $|\arg(-s)|\leq\pi/4$ use the reflection formula first. The exponential from $\sin(\pi\sigma s)$ is canceled by that from $\log(\sigma s)-\log(-\sigma s)$. Thus the same bound suffices there.

Here are explicit details for \texttt{hankel.py}. For $-2\leq k\leq84$ expand $A$ through degree $11$ in $z$. If
\[
 b_j=[z^j]\frac{e^{-\gamma_{\rm E}z}}{\Gamma(1+z)}
\]
then the coefficient of $\varepsilon^j$ in the resulting expression is
\[
 g_k\sigma^j\sum_{i=0}^j b_{j-i}
 [z^i]\frac1{\Gamma(k+1/2-j-z)} .
\]
This follows from the Hankel integral for the reciprocal gamma function. On $1\leq |w|\leq128$, $|z|=1/2$ we have $|A|<100$, by the logarithmic series for $\Gamma(1+z)$ and $|\arg w|\leq\pi$. Since $2\sigma\varepsilon |w|<.33$, the remainder is at most $150(2\sigma\varepsilon |w|)^{12}$. After removing the constant term and dividing by $\varepsilon$, we evaluate the polynomial by Horner's rule. We then add the full error bound
\[
 250g_k(2\sigma)^{12}\varepsilon^{11}
 \left(e^r r^{12.5-k}+
 \begin{cases}
 14!& k\leq12,\\
 e^{-r}r^{11.5-k}& k>12
 \end{cases}\right)+10^{-36}.
\]
Indeed the first term inside the parentheses bounds the contribution of the circle, and the other bounds $\int_r^\infty e^{-v}v^{11.5-k}\,dv$.

For clarity, the last $10^{-36}$ covers both tails beyond $128$. Put $a=\sigma\varepsilon$. On the cut $w=-v$, $v\geq1$, we have
\[
 |A(-av,w)-1|\leq 100av^2e^{.02v}.
\]
For $av\leq1/4$ use the same Cauchy estimate, now with bound $10\sqrt v$ on the circle. Otherwise reflection and $\Gamma(x)\leq10x^xe^{-x}$ for $x\geq1/4$ give a bound for $|A|$ of $10\exp(av(\log(1/a)+\gamma_{\rm E}-1))$. The gamma inequality follows from Stirling's upper bound with remainder $1/(12x)$. For the polynomial minus $1$ the bound for $v\geq128$ is $10^4av(v/128)^{10}$ by the coefficient estimates. Use $g_k v^{-k}\leq 2v^2$ there and integrate against $e^{-v}v^{-1/2}$. These bounds apply down to zero by taking limits.

For the tail only crude bounds are needed. For $k\geq80$ we use
\[
 |W_k|\leq3k(1.02)^k,\qquad
 |W_k-W_k^0|/\varepsilon\leq 10^4(k+1)^3(1.02)^k .
\]
The first follows from $W_1<3$ and positivity, by bounding $(h-x)^{k-1}$ by $h^{k-1}$. The second then follows for $l<2k$, since $W_k^0\leq 2k$. For $l\geq2k$ use the contour of radius $k$. On the circle the bound $10\sqrt k$ on $|z|=1/2$ gives $|A-1|\leq100ak^2$, and $g_ke^k k^{1/2-k}<6k$. On the rays use the preceding cut estimate, with $v^{-k}\le k^{-k}$. This proves the claimed bound.

\subsection*{The interval check from the edge}

We now have all the ingredients. We detail how they are combined, since straightforward interval substitution in the original test would lose the sign at each end.

\begin{prop}\label{effectivenear}
For $Q\geq16$ and $0<h=s-Q\leq Q$ we have $K_1>M_1$.
\end{prop}

\begin{proof}
Use the formula above for $\mathcal P=bD_*(K_1-M_1)/t$. Here $b,D_*,t$ are positive. Multiply out the factor $b$ first, using $b\rho=\pi_-(1-\pi_-)/2$. The only other divisions by $b$ are in the ratios $\eta/b,y/b$, for which we cancel $m$ directly.

For $h\leq128$ take $l=h$, $W_k=U_k$ for $k\geq0$, $W_{-1}=hH'$, $W_{-2}=h^2H''$. For $h\geq128$ take $l,W_k$ from the logarithmic change above. In either case put $Y=l/D$, so $0\leq Y\leq1/2$. The common normalization is $W_k=M\max(k,0)!\,l^{-k} H_k$, with $M=1$ or $\sqrt{\pi l}$. Set
\[
 C=F+G,\qquad J_*=C-2F_\xi .
\]
These approximate $D(O+P_*)$ and $D(O+P_*-2DO_h)$, respectively. By Lemma \ref{twoerrors} the errors and their indicated $\xi$ derivatives are bounded by $\tau^2$ times
\[
 (e_0,e_1,e_2)=(.0038,.008,.062),\qquad (e_3,e_4)=(.0168,.118).
\]

For either polynomial series $U=C,J_*$, let $U_n$ denote its coefficient of $\xi^n$, retaining its dependence on $\tau$. Compute
\[
 \begin{aligned}
 S_i(U)&=\sum_{n\geq0} U_nY^n\frac{n!}{(n+1+i)!}W_{n+1+i}
                    &&(-1\leq i\leq2),\\
 S_{-2}(C)&=\sum_{n\geq0}(n+1)C_{n+1}Y^n W_n .
 \end{aligned}
\]
The following formulas give $M l^{-i}$ times the successive primitives of $f$ for $i=0,1,2$ and the corresponding derivatives for $i=-1,-2$, up to the stated errors,
\[
 \begin{aligned}
 A_i&=W_i/i!+Y S_i(C) &&(0\leq i\leq2),\\
 A_{-1}&=W_{-1}+Y S_{-1}(C),\\
 A_{-2}&=W_{-2}+YC_0W_{-1}+Y^2 S_{-2}(C).
 \end{aligned}
\]
Indeed the convolution with $h^n$ gives $n!H_{n+1}$. On differentiating a convolution we include the boundary value of its kernel. The formula for $-Df_Q$ in Lemma \ref{transportedge} gives the remaining $4$ entries. Explicitly we use
\[
\begin{aligned}
 p&=(1-\tau(\lambda+E))/4,\quad
 \eta=\frac{Y A_1}{p A_0},\quad
 b=-\frac{A_1 A_{-1}}{A_0^2},\quad R=\frac{A_2 A_0}{A_1^2},\\
 \frac\eta b&=-\frac{Y A_0}{p A_{-1}},\qquad
 \frac yb=-\frac{A_1 A_{-2}}{A_0 A_{-1}},\\
 (B_0,F_0,J_0,L_0)&=p^2\left(
 \frac{S_0(J_*)}{A_1},\frac{S_1(J_*) A_0}{A_1^2},
 \frac{S_2(J_*) A_0^2}{A_1^3},\frac{S_{-1}(J_*)}{A_0}\right).
\end{aligned}
\]
For $l=h$ form $A_{-1}/h,A_{-2}/h^2$ from the start and cancel the factors $h$ in the $2$ ratios. For $E=D-4c-\lambda$ use $[.198,.208]\tau+3\cdot10^{-9}[-1,1]$ by Lemma \ref{effectived}. For $l\geq125$ in the second calculation $\tau\leq.004$, so $-10^{-8}<E<.00085$.

For $S_i(C)$ with $i\geq0$ add the error $\tau^2 e_0 W_{i+1}/(i+1)!$. For $S_{-1}(C),S_{-2}(C)$ add
\[
 \tau^2(e_0 W_0+Ye_1 W_1),\qquad \tau^2(e_1 W_0+Ye_2 W_1)
\]
respectively, and allow $\tau^2 e_0$ for the separate $C_0$. These follow by positivity of $H$ and its primitives. For $J_*$ use the same rules with $e_3,e_4$.

\medskip
\noindent\emph{The bounded interval.}
Use terms $0\leq n<80$ in every sum. For $l=h$ the truncation error per sum is below $10^{-14}$. Indeed $W_k\leq1$ for $k\geq0$ and for $n\geq80$ each multiplier before $Y^n W_k$ is at most
\[
 4(n+4)\left(1+(n+4)^2/33+(n+4)^4/33^2\right).
\]
Here and below the resulting geometric tails can be bounded by the first term divided by one minus the largest successive ratio.

In \texttt{middle.py} we use a centered enclosure $a+uX+vZ$, with interval coefficients and $|X|,|Z|\leq1$. For a product take the center product and multiply the $2$ increments by the full range of the other factor and the center of the first factor, respectively. For a quotient $f/g$ use the center quotient $q$ and divide the increment of $f$ minus $q$ times that of $g$ by the full range of $g$. For polynomials in $Y$ the increment in $Y$ uses the interval derivative. These rules follow from exact subtraction.

The first coordinate is $h$, centered at $x$ with half-width $a$. Put $s_0=\sqrt{1+x^2}$ and $r=a/s_0<.1$. For $U_k$ use the derivative at $x$ and allow $5r^2 U_k(x)$ in the increment. For $H',H''$ use $25r^2 H(x)/s_0$ and $100r^2 H(x)/s_0^2$. These follow by summing the Taylor bounds above, now keeping the factor $H(x)$ or $U_k(x)$ and using $v s_0\leq\sqrt{1+(vx)^2}$. The forward difference for $H'''$ at step $s_0/10^6$ has error at most $100H(x)/(10^6s_0^3)$ by the fourth derivative bound.

On $[0,1]$ and $[2^i,2^{i+1}]$, $i=0,\ldots,6$, start with respectively $16,16,24,32,64,160,256,320$ equal intervals. Through $h=8$ the second coordinate is $\tau$ on $[0,1/33]$, thereafter $Y$ on $[0,\min(1/2,(x+a)/33)]$. Bisect the second interval until the lower bound is positive. If depth $8+j$ is reached without success, bisect the first interval and restart, where $j$ counts the previous bisections of that interval. The numbers of accepted rectangles are
\[
 17,\quad49,\quad497,\quad916,\quad4373,\quad12323,\quad31189,\quad60731 .
\]
On each the lower bound for $\mathcal P$ exceeds $5\cdot10^{-9}$.

\medskip
\noindent\emph{The unbounded interval.}
Here the constant term of $\mathcal P$ at $\varepsilon=0$, with $Y$ fixed, is exactly zero. To verify this, take the terms $i=0$ of the kernel recursion, $p=1/4$ and $W_k=W_k^0$. We have
\[
 F_{0n}=\frac{(-1)^n(1/2)_n(3/2)_n}{2(n!)^2},\quad
 G_{0n}=\frac{F_{0n}}{2(n+1)},\quad
 (J_*)_{0n}=2(n+1)C_{0n},
\]
with rising factorials. Thus $A_0=(1+2Y)/\sqrt{1+Y}$, $A_1=2\sqrt{1+Y}$ by the binomial series, and the $J_*$ terms are exactly those obtained by $2\partial_D$ at fixed $l$ for the $Q$ derivative of the classical profile. In particular with $v=1+2Y$ we obtain the classical gas
\[
 c=D/4,\quad n=c^2,\quad z=v/\sqrt{v^2-1},\quad
 u/c=2v-1/v,\qquad B=2c^2(v^2-1)^{3/2}/v .
\]
These formulas follow by integration with $d=\sqrt{\pi c}$ and $h$ replaced by $l$. At fixed $z$ this gives $K_1=2/3$, hence $M_1=K_1$ by Proposition \ref{localtest}. Continuity gives the same cancellation in the scaled expression at $Y=0$.

Compute the value at zero and the divided difference of every quantity, with $\tau=Y\varepsilon$. For example, for $a=a_0+\varepsilon a_1$ and $b=b_0+\varepsilon b_1$ the second entries for product and quotient are $a_1 b+a_0 b_1$ and $(a_1-(a_0/b_0)b_1)/b$. The kernel errors proportional to $\tau^2$ thus enter the quotient with factor $Y^2\varepsilon$. Each sum uses $80$ terms with error $10^{-5}$ allowed in both entries. Indeed the bounds for $W_k$ above apply already for $k\geq80$ by the same proof. For $n\geq80$ the constant multiplier is at most $4(n+4)$, and its divided difference is bounded by $4(n+4)^5$. Thus both tails are covered by
\[
 \sum_{n\geq80} 10^5(n+4)^6(.51)^n<10^{-5}.
\]
It is the exact sum at zero which cancels, even when its enclosure has positive width.

Divide $[0,.008]$ into $4$ equal intervals for $\varepsilon$. In each bisect $[0,1/2]$ in $Y$ until the lower bound on $\mathcal P/\varepsilon$ is positive. The calculation in \texttt{joint.py} with \texttt{hankel.py} gives $142$ accepted intervals in each case and lower bounds exceeding $.00009$. This finishes the proof.
\end{proof}

\subsection*{An effective exterior estimate}

The Volterra series admits a quantitative comparison in which the
zeroth order local test vanishes identically. This allows one calculation
to include both $Q=\infty$ and $s/Q=\infty$ as limiting faces.

\begin{prop}\label{effectivefar}
For $Q\ge16$ put $t=n/s^2$ and $\delta=1/(2\pi\sqrt n)$.
If $t\le .09$, then
\[
 \frac{3B(K_1-M_1)}{2zs^2t\delta}>.05 .
\]
In particular the test holds for $s\ge1.77Q$.
\end{prop}

\begin{proof}
We detail the interval calculation in \texttt{far.py}.
Use $A=c^2/n$, $S=\mu/n$ and $P_*=(2/n^2)\int_0^n\mu(v)\,dv$.
The bounds needed at $Q\ge16$ are
\[
 \delta<.019,\qquad
 \frac{1-A}{\delta}\in[.997,1.003],\qquad
 \frac{1-S}{\delta}\in[1.965,2.002],\qquad
 \frac{(2\alpha-1)A}{\delta}\in[.48,.52].
\]
Inside the Volterra integral we use the following bounds for all $n>0$,
where $I=[-1,1]$.
\[
 \begin{split}
 0\le (1-A)/\delta&\le1.05,\qquad
 (1-A)/\delta\in 1+10^{-5}I+.32\delta I,\\
 (1-S)/\delta&\in 2+.002I+[-1.7,0]\delta,\\
 (1-P_*)/\delta&\in 8/3+.004I+[-3.4,0]\delta.
 \end{split}                                                    \tag{*}
\]
To check these, put
\[
 H=(1-A-\delta)/\delta^2,\quad U=(1-S-2\delta)/\delta^2,\quad
 V=(1-P_*-8\delta/3)/\delta^2 .
\]
In $\log n$ we have $U'=H$, $V'=2U-V$.
At $Q=1/16$ we have $\delta>1$ and $A<.2$. For smaller $Q$, use
$0<P_*<S<A$ by averaging. This gives $|H|\le.32$, $-1.7<U<0$ and
$-3.4<V<0$ there, since $(\delta-.8)/\delta^2\le 1/3.2$.

From $1/16$ to $16$ we verify $|H|<.32$, $(1-A)/\delta<1.05$
and $-1.7<U<0$, which also implies $-3.4<V<0$ by the equation for $V$.
Use the quadrature of Lemma \ref{effectived}, with
$2\lceil30(1+Q)\rceil$ nodes and the same error tests, at
\[
 1/16,\ 1/8,\ 1/4,\ 1/2,\ 3/4,\ 1,\ 3/2,\ 2,\ 3,\ 4,\ 5,\ 6,\ 7,\ 8,\
 10,\ 12,\ 14,\ 16 .
\]
Here $n=Z(Q)W(Q)/\pi$. Between consecutive points $\log A$ as
a function of $\log n$ is bounded below by the chord and above by
both tangents, since its derivative $2\alpha-1$ decreases.
Use $200$ equal subdivisions in $\log n$ per interval, computing $H$
from these bounds and enclosing the increment of $U$ by the step times
the interval for $H$. Start with $U\in [.8,1]/\delta^2-2/\delta$.

For $Q\ge16$ write $y=\log(n/n(16))$ and use $D,R,\lambda$ from
Lemma \ref{effectived}. We have $.999<2R/D<1.001$,
$\log(D/33)<.04+y/2$ and $\delta<.019e^{-y/2}$. In
$\sqrt A=1-\delta/2+\rho\delta^2$ we have
\[
 \rho=\frac{2R}{D}\frac{D(c-R/2+\lambda/4)}{\lambda^2}
       \in[-.15,-.078]+10^{-6}yI .
\]
Squaring gives $|H|\le .13+10^{-5}y$. This proves the claimed bounds
for $A$, and the one for $\alpha$ follows at once from that lemma.
Integration gives
\[
 U\in[-1.7,0]+(.13y+5\cdot10^{-6}y^2)I,
 \qquad V\in[-3.4,0]+2(.13y+5\cdot10^{-6}y^2)I.
\]
Multiplying by $\delta$ proves the remaining bounds.
Also $2\sqrt n=R\le1.001\cdot1.058Q$, giving the last assertion
of the proposition once the test has been verified.

\medskip
\noindent\emph{The local expression.}
We work with dimensionless data at the test point.
\[
 \begin{split}
 a&=tA,\quad \nu=(2\alpha-1)a,\quad p=P/s,\quad e=E/s^2,\quad Y=nP_n/s,\\
 q&=nP_{ns}/t,\quad R=sP_{ss}/t,\quad
 L=nsP_{nss}/t,\quad U=s^2P_{sss}/t.
 \end{split}
\]
Here $R,L,U$ are local variables. Define
\[
 \begin{split}
 v&=(p-Y)/z=u/s,\qquad T=(vp-e)/z,\qquad D=v^2-a,\\
 F&=tR/z,\qquad J=-q/R,\qquad l=L/R,\qquad k=U/R,\\
 \eta&=\frac{v+(vJ-a)F}{1+(J-v)F},\qquad b=J+(J^2-a)F,\\
 J_1&=J+(\eta-J)l+(\eta J-a)k,\\
 b_1&=(1+2JF)J_1+J+F\big((J^2-a)(1+l-\eta k+(J+\eta)F)-a-\nu\big).
 \end{split}
\]
The function evaluated in the code is
\[
 \begin{split}
 \mathcal H=\tfrac32 T(K_1-M_1)
  ={}&-D+\frac{3vp}{2z}-T+\frac{\nu T}{D}\\
 &+\left(D-\frac{(2v^2+a+\nu)T}{D}\right)\frac{b-v/2}{v+b}
       +\frac{3vT b_1}{2(v+b)^2}.
 \end{split}
\]
Indeed for $\mathcal D=n\partial_n$ at fixed $j$, the identities
$W=P-nP_n$ and $n^2P_{nn}=c^2 P_{ss}$ give
$\mathcal D s=-s\eta$, $\mathcal D(sJ)=sJ_1$ and
$\mathcal D(sb)+sb=sb_1$. Also
\[
 \frac G{s^2}=\frac{v(a+\eta J)}{\eta+J}
 =\frac{v(a+vb)}{v+b}
 =\frac{v^2+2a}3+\frac{2D}3\frac{b-v/2}{v+b}.
\]
Use $M_1=-\mathcal D G/(s^2D)$ and $j\phi/(s^2z)=v(v-p/z)$
to obtain the formula.

\medskip
\noindent\emph{Series for the data.}
Use the Volterra coefficients $F_m,H_m$ of Section 10 with scale
$\sqrt n$, evaluated at $\rho=1$. Put $f_m=F_m/H_m$ and
$g_m=F'_m/H'_m$, using $\rho$ derivatives. For $m=0$ both are $1$.
For $m=1$ they are $P_*,S$. To enclose
$(1-f_m)/\delta$ and $(1-g_m)/\delta$ respectively, use
$C_m+\delta E_m$ and $\widetilde C_m+\delta\widetilde E_m$,
starting with zero intervals at $m=0$ and $(*)$ at $m=1$.
For $m\ge2$ set
\[
 \begin{split}
 c_m&=C_{m-1}+1+10^{-5}I,\qquad
 e_m=E_{m-1}+.32I-[0,1.05^2]C_{m-1},\\
 \widetilde C_m&=\frac{m c_m}{m-1/2},\qquad
 \widetilde E_m=\frac{m e_m}{m-1},\qquad
 C_m=\frac{(m+1)\widetilde C_m}{m+1/2},\qquad
 E_m=\frac{(m+1)\widetilde E_m}{m}.
 \end{split}
\]
Indeed $f_m,g_m$ average $A(nx)f_{m-1}(nx)$ with weights
$m(m+1)(1-x)x^{m-1}$ and $mx^{m-1}$ on $(0,1)$, with $\delta$
replaced by $\delta/\sqrt x$ in the integrand.
By induction $0\le (1-f_m)/\delta\le1.05 C_m^0$, and similarly for
$g_m$, where the superscript denotes the central recurrence with
$I$ replaced by $0$. This follows by adding the $2$ defects at each
step. Subtracting their product explains the last term of $e_m$.

For the arctangent correction put
\[
 \widehat f_m=\sum_{i=0}^m
 \frac{(-4\pi^2\delta^2)^i m!(m+1)!}
 {(2i+1)!(m-i)!(m+1-i)!}\,f_{m-i} .
\]
Use the same sum for $\widehat g_m$ with $g_{m-i}$ and the extra
factor $(m+1-i)/(m+1)$. These formulas follow by expanding
$f_{\sqrt n}$ of Section 10 in inverse powers of its argument.

Our comparison uses the \emph{constant} profile with value $A=A(n)$,
and $f_\infty$ in place of the arctangent. Its coefficients are
$\widehat f_m=\widehat g_m=A^m$. Writing $w=\sqrt{1-4tA}$, the
comparison data, denoted by a subscript $0$, are
\[
 \begin{split}
 \nu_0&=0,\quad p_0=1+(w-1)/A,\quad z_0=1+(1/w-1)/A,\\
 e_0&=p_0/2+t(1-A),\quad Y_0=-2t/w,\quad q_0=2/w^3,\quad R_0=-2q_0,\\
 L_0&=-4(1+2tA)/w^5,\qquad U_0=-2L_0-R_0 .
 \end{split}
\]
By substitution $\mathcal H_0=0$ for every $A$.
Set $h_m=(A^m-\widehat f_m)/\delta$ and
$j_m=(A^m-\widehat g_m)/\delta$, computing $(1-A^m)/\delta$
by the geometric sum. For $X=(p,z,e,Y,q,R,L,U)$ the vector
$(X-X_0)/(t\delta)$ has constant contribution $(A-S)/\delta$
in the $e$ coordinate and is otherwise the sum over $m\ge1$ of
\[
 \frac{2\binom{2m}m}{m+1}t^{m-1}
 \left(
 \begin{array}{c}
 th_m\\ -it h_m\\ -t(h_m-b_m)/(2m)\\ tb_m\\
 -ib_m\\ i(i+1)h_m\\ i(i+1)b_m\\ -i(i+1)(i+2)h_m
 \end{array}\right)^{\!t},
 \qquad i=2m+1,\qquad b_m=(m+1)j_m .
\]
This follows by differentiation of the series for $P$ and integration
of $W-s$ from infinity for $E$. In particular the $m=0$ term cancels
in $W-s$.

These series are absolutely convergent including the arctangent
expansion. Indeed $C_m^0\le4m^2$ for $m\ge1$ by induction.
The correction from $i\ge1$ in either hatted sum, divided by $\delta$,
is bounded by $e^{2\pi(.019)(m+1)}/.019$, using $f_m,g_m\le1$.
Thus $|h_m|,|j_m|\le100(m+1)^2(1.13)^{m+1}$.
After $64$ terms each coordinate has error below $10^{-10}$, since
\[
 16000(1.13)^2\sum_{m\ge65}(m+1)^5(.407)^{m-1}<10^{-10}.
\]

\medskip
\noindent\emph{The interval check.}
For each scalar operation compute a row $c$ expressing its change
as a linear form in the changes of $(\nu,X)$, starting with the
coordinate rows. For products and quotients the rules are
\[
 c_{uv}=u_0c_v+v c_u,\qquad c_{u/v}=(c_u-(u_0/v_0)c_v)/v .
\]
These are exact differences. Evaluate the row of $\mathcal H$
on the series above, collecting the coefficients of $h_m,j_m$
before applying their intervals, and include the tail error times the
sum of the absolute row entries for $X$. The remaining coordinate
$\nu/(t\delta)$ is bounded directly. In this way the division by
$t\delta$ involves no interval denominator containing zero.

The initial grid for $(t,\delta)$ covers $[0,.09]\times[0,.019]$
with steps $.001$. Bisect in $t$ until the lower bound exceeds $.05$,
bisecting also in $\delta$ when the old $t$ width is at most $1/8000$.
With $128$ bit Arb arithmetic this gives $6061$ accepted rectangles.
\end{proof}

\subsection*{The range of the readings}

We return to physical units and to the notation of Proposition \ref{diagonalinverse}. Recall the classical particle curve, parametrized by $0<r<1$,
\[
 d=\frac{(1-r^2)^2(1+2r^2)}{8r^4},\qquad 2v-1/v=r^{-3},\qquad
 A(d)=\frac{r^2(v^2-1)^{3/2}}{2v}.
\]
The ratio $A(d)/d$ decreases strictly from infinity to $1$. Thus we can define
\[
 A(d_a)/d_a=a,\qquad b_\lambda(a)=A(\lambda d_a)/(\lambda d_a)
\]
for every $a>1$, $\lambda>1$.

\begin{thm}\label{fullparticle}
Fix the atomic mass and $0<D_1<D_2$. With $\lambda=D_2/D_1$, the map
\[
 (g,J)\longmapsto(a,b)=
 \left(\frac{B_{\rm I}(D_1)}{D_1},\frac{B_{\rm I}(D_2)}{D_2}\right)
\]
is a real analytic diffeomorphism of the positive quadrant onto the region
$a>1$, $b_\lambda(a)<b<a$.
\end{thm}

\begin{proof}
At every particle state $K_1>M_1$. Indeed for $Q\leq16$ this is Theorem \ref{certificate}. For $Q\geq16$ use Proposition \ref{effectivenear} through $s=2Q$ and Proposition \ref{effectivefar} from there on. Hence $N_x>0$ by Proposition \ref{localtest}.

Change variables from $g,J$ to $x=D_1/S,j=\hbar J/S$. This is an analytic diffeomorphism. The next change from $x,j$ to $a,j$ has nonzero Jacobian since $F_x<0$, and takes the quadrant onto $a>1$, $j>j_a$. On each such half-line the second reading $F(\lambda x(a,j),j)$ has strictly negative derivative by the formula in Proposition \ref{criterion}. Its limits at $j_a$ and infinity are $a$ and $b_\lambda(a)$ by the proof of Proposition \ref{diagonalinverse}. This proves the assertion, including analyticity of the inverse.
\end{proof}

This gives a reconstruction using only equations in one variable. Check the $2$ inequalities on $b$ first. For a trial $j>j_a$ find $x$ from $F(x,j)=a$, then vary $j$ until $F(\lambda x,j)=b$. Finally $S=D_1/x$ gives $g=\hbar\sqrt{S/m}$ and $J=jS/\hbar$.

One can see directly where the inversion loses precision. Write $m_i=x_i F_x(x_i,j)/F(x_i,j)$, $N_i=N(x_i,j)$ at $x_i=D_i/S$. The logarithmic Jacobian is
\[
 \det\frac{\partial(\log a,\log b)}{\partial(\log g,\log J)}
 =-2j m_1m_2(N_2-N_1)<0 .
\]
Indeed the $2$ rows in $(\log x,\log j)$ are $m_i(1,jN_i)$, and the change from the physical parameters has determinant $-2$. As the drops approach one another at any fixed gas the determinant tends to zero. It also tends to zero as $j$ decreases to $j_a$ on a level of the first reading, since $m_i=O(\sqrt{x_i})$ and $N_i=O(1/\sqrt{x_i})$ by Theorem \ref{join}.

\begin{center}
\definecolor{sea}{RGB}{0,113,125}
\definecolor{air}{RGB}{147,62,107}
\begin{tikzpicture}[x=2.55cm,y=1.12cm,>=stealth,font=\small]
\draw[gray!25,step=1] (1,1) grid (5,5);
\fill[sea!13] (1,1)--(5,5)--(5,3.5399951)--plot coordinates {(5.00,3.5399951) (4.96,3.5118193) (4.92,3.4836471) (4.88,3.4554786) (4.84,3.4273139) (4.80,3.3991532) (4.76,3.3709967) (4.72,3.3428445) (4.68,3.3146969) (4.64,3.2865540) (4.60,3.2584160) (4.56,3.2302831) (4.52,3.2021556) (4.48,3.1740338) (4.44,3.1459178) (4.40,3.1178079) (4.36,3.0897045) (4.32,3.0616077) (4.28,3.0335180) (4.24,3.0054356) (4.20,2.9773609) (4.16,2.9492943) (4.12,2.9212361) (4.08,2.8931868) (4.04,2.8651468) (4.00,2.8371166) (3.96,2.8090966) (3.92,2.7810874) (3.88,2.7530895) (3.84,2.7251036) (3.80,2.6971301) (3.76,2.6691699) (3.72,2.6412235) (3.68,2.6132917) (3.64,2.5853754) (3.60,2.5574754) (3.56,2.5295925) (3.52,2.5017278) (3.48,2.4738822) (3.44,2.4460569) (3.40,2.4182529) (3.36,2.3904717) (3.32,2.3627144) (3.28,2.3349825) (3.24,2.3072776) (3.20,2.2796013) (3.16,2.2519553) (3.12,2.2243415) (3.08,2.1967620) (3.04,2.1692189) (3.00,2.1417145) (2.96,2.1142514) (2.92,2.0868322) (2.88,2.0594598) (2.84,2.0321375) (2.80,2.0048685) (2.76,1.9776565) (2.72,1.9505054) (2.68,1.9234194) (2.64,1.8964033) (2.60,1.8694618) (2.56,1.8426004) (2.52,1.8158248) (2.48,1.7891414) (2.44,1.7625569) (2.40,1.7360786) (2.36,1.7097145) (2.32,1.6834733) (2.28,1.6573642) (2.24,1.6313973) (2.20,1.6055836) (2.16,1.5799349) (2.12,1.5544639) (2.08,1.5291845) (2.04,1.5041115) (2.00,1.4792609) (1.96,1.4546499) (1.92,1.4302970) (1.88,1.4062221) (1.84,1.3824462) (1.80,1.3589918) (1.76,1.3358828) (1.72,1.3131442) (1.68,1.2908025) (1.64,1.2688852) (1.60,1.2474210) (1.56,1.2264392) (1.52,1.2059700) (1.48,1.1860437) (1.44,1.1666908) (1.40,1.1479415) (1.36,1.1298252) (1.32,1.1123705) (1.28,1.0956047) (1.24,1.0795538) (1.20,1.0642429) (1.16,1.0496966) (1.12,1.0359418) (1.08,1.0230130) (1.04,1.0109695) (1.00,1.0000000)}--cycle;
\draw[sea,very thick] (1,1)--(5,5);
\draw[air,very thick] plot coordinates {(1.00,1.0000000) (1.04,1.0109695) (1.08,1.0230130) (1.12,1.0359418) (1.16,1.0496966) (1.20,1.0642429) (1.24,1.0795538) (1.28,1.0956047) (1.32,1.1123705) (1.36,1.1298252) (1.40,1.1479415) (1.44,1.1666908) (1.48,1.1860437) (1.52,1.2059700) (1.56,1.2264392) (1.60,1.2474210) (1.64,1.2688852) (1.68,1.2908025) (1.72,1.3131442) (1.76,1.3358828) (1.80,1.3589918) (1.84,1.3824462) (1.88,1.4062221) (1.92,1.4302970) (1.96,1.4546499) (2.00,1.4792609) (2.04,1.5041115) (2.08,1.5291845) (2.12,1.5544639) (2.16,1.5799349) (2.20,1.6055836) (2.24,1.6313973) (2.28,1.6573642) (2.32,1.6834733) (2.36,1.7097145) (2.40,1.7360786) (2.44,1.7625569) (2.48,1.7891414) (2.52,1.8158248) (2.56,1.8426004) (2.60,1.8694618) (2.64,1.8964033) (2.68,1.9234194) (2.72,1.9505054) (2.76,1.9776565) (2.80,2.0048685) (2.84,2.0321375) (2.88,2.0594598) (2.92,2.0868322) (2.96,2.1142514) (3.00,2.1417145) (3.04,2.1692189) (3.08,2.1967620) (3.12,2.2243415) (3.16,2.2519553) (3.20,2.2796013) (3.24,2.3072776) (3.28,2.3349825) (3.32,2.3627144) (3.36,2.3904717) (3.40,2.4182529) (3.44,2.4460569) (3.48,2.4738822) (3.52,2.5017278) (3.56,2.5295925) (3.60,2.5574754) (3.64,2.5853754) (3.68,2.6132917) (3.72,2.6412235) (3.76,2.6691699) (3.80,2.6971301) (3.84,2.7251036) (3.88,2.7530895) (3.92,2.7810874) (3.96,2.8090966) (4.00,2.8371166) (4.04,2.8651468) (4.08,2.8931868) (4.12,2.9212361) (4.16,2.9492943) (4.20,2.9773609) (4.24,3.0054356) (4.28,3.0335180) (4.32,3.0616077) (4.36,3.0897045) (4.40,3.1178079) (4.44,3.1459178) (4.48,3.1740338) (4.52,3.2021556) (4.56,3.2302831) (4.60,3.2584160) (4.64,3.2865540) (4.68,3.3146969) (4.72,3.3428445) (4.76,3.3709967) (4.80,3.3991532) (4.84,3.4273139) (4.88,3.4554786) (4.92,3.4836471) (4.96,3.5118193) (5.00,3.5399951)};
\foreach \x in {1,2,3,4,5}{
\draw (\x,1)--++(0,-.055) node[below] {$\x$};
}
\foreach \y in {2,3,4,5}{
\draw (1,\y)--++(-.025,0) node[left] {$\y$};
}
\draw[->] (1,1)--(5.28,1) node[right] {$a$};
\draw[->] (1,1)--(1,5.25) node[above] {$b$};
\node[sea,fill=white,inner sep=2pt] at (3.4,4.14) {$b=a$};
\node[air,fill=white,inner sep=2pt] at (4.22,2.38) {$b=b_4(a)$};
\draw[->,thick] (4.5,4.46)--(4.5,3.26) node[midway,left] {$j$};
\end{tikzpicture}

\small Figure 5. The particle data for $D_2=4D_1$. The shaded region excludes both edges.
\end{center}

As $a$ decreases to $1$ the lower boundary has slope $1/\lambda$. Indeed $A(d)=d+3/8+o(1)$ as $d\to\infty$ by expansion at $r=0$. At the other end $v-1\sim1-r$ and $d\sim3(1-r)^2/2$, so $A(d)$ is asymptotic to a positive constant times $d^{3/4}$. It follows that
\[
 \lim_{a\to\infty} b_\lambda(a)/a=\lambda^{-1/4}.
\]
For instance, at $a=3$ in Figure 5 the lower boundary is about $2.142$. A second ratio of $2.5$ identifies one gas, whereas a second ratio of $2$ is impossible. Both examples satisfy the elementary condition $1<b<a$ from strict concavity and the limiting slope.

\section{The driven rubidium gas}

We finish with a comparison for which a frequency and a wave number can be calculated without knowing the detailed shape of the barrier. Steinhauer \cite[Fig.~3]{S} drove the horizon and measured the dispersion on its $2$ sides. There are $2$ distinct uses of the velocity data. We can compute the particle turn from the inside pair alone. We can also ask whether the $2$ pairs are compatible with a single stationary gas on a line.

\subsection*{The particle minimum}

In the frame of the moving step, the values in Steinhauer \cite{S}, in $\mathrm{mm/s}$, are
\[
 (u_i,c_i)=(1.02,0.25),\qquad (u_o,c_o)=(0.24,0.57)
\]
inside and outside respectively. They are parameters of Doppler shifted Bogoliubov fits. The step moves at $0.18$ $\mathrm{mm/s}$, a speed already accounted for by the choice of frame. We read the peak label $100$ Hz in the driven measurement as ordinary frequency. We use $h=2\pi\hbar$ and report $B/h$ in Hz throughout this section, with the energy in physical units.

To set a nominal scale take $m=1.44316\cdot10^{-25}$ kg, $f_\perp=140$ Hz and $a_s=5.3$ nm, using the transverse frequency of Steinhauer \cite{S} and the scattering length used by Fang, Johnson, Roscilde and Bouchoule \cite{Fang}. In the frozen transverse ground state, to leading order in confined scattering, this gives
\[
 v_0=\frac{g_0}{\hbar}=4\pi f_\perp a_s=9.32425\cdot10^{-6}\ {\rm m/s},
 \qquad S_0/h=mv_0^2/h=0.0189359\ {\rm Hz}.
\]
See Olshanii \cite{O} and the discussion of transverse deformation in \cite[Section 9]{AL}. We keep this coupling fixed for the first comparison.

For the Bogoliubov calculation let $w$ be the phase velocity at the turn. Differentiating $p\sqrt{c_i^2+p^2/(4m^2)}$ gives $u_i=2w-c_i^2/w$, so
\[
 w=\frac{u_i+\sqrt{u_i^2+8c_i^2}}4,\qquad
 k=\frac{2m}{\hbar}\sqrt{w^2-c_i^2},\qquad
 B/h=(u_i-w)k/(2\pi).
\]
Here $k$ denotes the magnitude of the physical wave number. For Lieb I, solve $c(Q_i)=c_i/v_0$ and $U(s;Q_i)=u_i/v_0$ in the units of Section 1. This gives $Q_i=52.68473$ and $\gamma_i=0.001383$. With $P,E$ evaluated at this turn use
\[
 k=mv_0P/\hbar,\qquad B/h=(S_0/h)\big((u_i/v_0)P-E\big).
\]
This choice matches the long wavelength speed in the $2$ dispersions. Taking the same density in both models would answer a different question.

\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
 & & \multicolumn{2}{c}{Bogoliubov} & \multicolumn{2}{c}{Lieb I}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
$u_i$ & $c_i$ & $B/h$ & $k$ & $B/h$ & $k$\\
\midrule
$1.020$ & $0.250$ & $100.423$ & $1.38762$ & $100.206$ & $1.38735$\\
$1.015$ & $0.255$ & $98.830$ & $1.38005$ & $98.610$ & $1.37976$\\
$1.025$ & $0.245$ & $102.015$ & $1.39515$ & $101.802$ & $1.39489$\\
\bottomrule
\end{tabular}

\smallskip
Table 6. Speeds in $\mathrm{mm/s}$, frequencies in Hz and wave numbers in $\mu{\rm m}^{-1}$.
\end{center}

The extra digits show the size of the difference between the calculations. Already at fixed $c_i$ the envelope identity $\partial_{u_i}(B/h)=k/(2\pi)$ gives about $1.10$ Hz for a change of $0.005$ $\mathrm{mm/s}$ in $u_i$. The last $2$ rows illustrate changes of half a unit in the last printed decimal of each speed. They have no statistical interpretation. In particular the horizontal bars in Steinhauer \cite[Fig.~3]{S} describe wave packet widths.

Thus the $100$ Hz scale is reproduced by both calculations. Agreement to this accuracy is to be expected since the input speeds were themselves fitted to the dispersion. A comparison of the $2$ models would require the original spectral data, the sampling regions and the joint uncertainties of the fits. Also, the negative particle minimum is represented by its positive frequency magnitude on the conjugate branch. The other turning energy in this paper comes from a many-body hole excitation. Identifying that hole with the conjugate Bogoliubov mode would count the wrong state.

\subsection*{Can the fitted speeds come from one gas?}

Michel, Coupechoux and Parentani \cite[note 2]{M} already observed a discrepancy of order $20\%$ in $c^2u$ for the quoted speeds and estimated that transverse effects in their model could account for at most about $10\%$ under those conditions. The quantity $c^2u$ is proportional to the conserved current for a fixed one-dimensional mean field coupling. We can do the consistency test for the full Lieb equation of state and allow even the coupling to be unknown.

\begin{prop}\label{fourspeeds}
Let $u_i,u_o,c_i,c_o>0$ with $r=u_i/u_o>1$. The prescribed speeds can be realized by $2$ homogeneous states of a repulsive Lieb-Liniger gas at zero temperature with common positive coupling and current if and only if
\[
                 \sqrt r<c_o/c_i<r .
\]
When they exist, the coupling, the current and the $2$ densities are unique.
\end{prop}

\begin{proof}
Write $C(N)$ for the dimensionless sound speed at dimensionless density $N$. A common current forces the outer density to be $r$ times the inner one. With $v=g/\hbar$ the speed equations become
\[
 c_i=v C(N),\qquad c_o=v C(rN).
\]
The ratio $C(rN)/C(N)$ has strictly negative logarithmic derivative $\alpha(rN)-\alpha(N)$ by \cite[Theorem A]{AL}, writing $\alpha$ as a function of density. Its limits at zero and infinity are $r$ and $\sqrt r$ by Section 1. This gives $N$ and then $v$. Finally the physical densities and current are $n_i=mvN/\hbar$, $n_o=rn_i$ and $J=u_i n_i$.
\end{proof}

The criterion imposes no Bernoulli condition on a prescribed potential difference. If that difference is also known, it must be tested separately. The sensitivity of the recovered coupling follows by eliminating $d\log N$ between the $2$ speed equations. With $\alpha_i=\alpha(N)$ and $\alpha_o=\alpha(rN)$,
\[
 (\alpha_i-\alpha_o)d\log g
 =\alpha_i\,d\log c_o-\alpha_o\,d\log c_i
    -\alpha_i\alpha_o\,d\log r.
\]
Thus the inverse becomes ill-conditioned as the $2$ logarithmic slopes become close. The signs in this identity also give exact locations of the extrema of $g$ on a rectangular range of speeds contained in the admissible region.

With $g_0$ fixed, matching the $2$ sound speeds separately gives
\[
 \begin{array}{c|rrr}
 & Q & n\ (\mu{\rm m}^{-1}) & J\ ({\rm s}^{-1})\\ \hline
 \text{inside}&52.685&9.227&9412\\
 \text{outside}&121.192&47.808&11474
 \end{array}
\]
and the currents disagree. In contrast $r=4.25$ and $c_o/c_i=2.28$ satisfy Proposition \ref{fourspeeds}. When the common coupling is left free the solution is
\[
 \frac{g}{g_0}\simeq61.19,\qquad
 n_i\simeq0.215\ \mu{\rm m}^{-1},\qquad n_o\simeq0.914\ \mu{\rm m}^{-1},
 \qquad J\simeq219\ {\rm s}^{-1}.
\]
The corresponding particle frequency is about $89.31$ Hz. Varying all $4$ speeds independently by at most $0.005$ $\mathrm{mm/s}$ keeps the box admissible. In the order $(u_i,c_i,u_o,c_o)$ the minimum occurs at $(1.025,0.255,0.235,0.565)$ and the maximum at $(1.015,0.245,0.245,0.575)$. The resulting range of $g/g_0$ is about $37.26$ to $83.55$.

Interpreting these numbers as a measurement of a large coupling would be misleading. For instance the inferred outer density is far below the tens of atoms per micrometer in the profile discussed in \cite[Section 9]{AL}. The calculation tests the simultaneous interpretation of $4$ fitted parameters as exact local speeds of $2$ uniform states of one stationary gas with a fixed transverse mode. Spatial averaging, transverse response and departures from stationarity all matter for that interpretation.

\subsection*{A smooth guide at the inside current}

Finally keep just the inside pair and the nominal coupling. Ask what would happen if this current passed over a smooth barrier with a sonic point. Solving $n_hc_h=J_i$ gives $q=84.736$, $n_h=23.54$ atoms per micrometer and $c_h=0.3998$ $\mathrm{mm/s}$. The tangent is $d_h=11.6274$ and the crossover frequency unit $S_0d_h/h$ is about $0.2202$ Hz. The separation is substantial already at small drops. 

\begin{center}
\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$D/h$ & $b_{\rm I}/h$ & $d_hD/h$ & $b_{\rm II}/h$\\
\midrule
$0.01$ & $0.08332$ & $0.11627$ & $0.17144$\\
$0.10$ & $0.56925$ & $1.16274$ & $2.65359$\\
$1.00$ & $3.46315$ & $11.62738$ & $44.59057$\\
\bottomrule
\end{tabular}

\smallskip
Table 7. A hypothetical smooth guide, with all entries in Hz.
\end{center}

The calculations in Tables 6 and 7 use orders $1500$ and $1800$ on the full rapidity interval. For the common coupling fit the intervals are much shorter and orders $160$ and $240$ suffice. All calculations here use floating point arithmetic.

At this $q$ the logarithmic derivative tested in Section 9 is about $+0.00128$ on II at $x=59$. In the nominal guide this corresponds to $D/h\simeq1.12$ Hz. This is a local sign check, insufficient to infer multiple solutions for any particular pair of measurements. Can the ambiguity of Section 9 occur here? Take $D_1=59S_0$, $D_2=118S_0$, corresponding to $D_1/h=1.11722$ Hz and $D_2/h=2.23444$ Hz. The calculated hole frequencies are $51.11646$ and $120.14696$ Hz. Keep just these synthetic data, with unrounded values, and allow the coupling and current to vary. We find the following solutions.

\begin{center}
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$q$ & $D_1/S$ & $g/g_0$ & $J$ ($\mathrm{s}^{-1}$) & $b_{\rm II}(D_3)/h$ (Hz)\\
\midrule
$55.47962$ & $150.02568$ & $0.62711$ & $1056.73$ & $0.16326$\\
$84.73588$ & $59.00000$ & $1.00000$ & $9412.02$ & $0.17144$\\
$112.65320$ & $31.74270$ & $1.36334$ & $40758.26$ & $0.18046$\\
\bottomrule
\end{tabular}

\smallskip
Table 8. A third drop $D_3/h=0.01$ Hz separates the $3$ candidates.
\end{center}

Indeed, fixing the first ratio at $45.75333$ to the precision shown, we find second ratios $53.85773$, $53.74037$, $53.77907$, $53.76773$ at $q=50,65,100,115$. They alternate about the target $53.77059$. The rows were computed at orders $1800$ and $2160$. In Table 8 only the middle gas has the nominal coupling. Independent information on the transverse confinement could therefore be as useful as a third energy measurement. The last column also illustrates the precision required of the third reading. The consecutive differences in frequency are only about $8$ and $9$ mHz.

Steinhauer \cite{S} distinguishes the narrow applied step, thinner than a healing length, from the density transition extending over several healing lengths. Tables 7 and 8 concern a different potential. The local calculation of Table 6 requires no interpolation across that step. To go from a turning energy to a measured intensity, even in a smooth guide, one would have to compute the spectral weight and the response to the drive. The spontaneous correlation measurement raises a further question, which the stationary dispersions alone cannot answer.

\phantomsection
\end{document}